\documentclass[11pt,a4paper]{article}

\usepackage{amssymb,amsmath,amsthm, booktabs}
\usepackage{mathrsfs}

\numberwithin{equation}{section}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}

\begin{document}

\title{Regularity criteria and an effective bound for irregular extensions of Euler triples}

\date{November 19, 2026}

\author{A. Dujella and S. Slijep\v{c}evi\'{c}}

\maketitle

\begin{abstract}
An Euler triple is a Diophantine triple $\{a,b,c\}$ with $a<b<c=a+b+2\sqrt{ab+1}$. It extends to the regular Diophantine quadruple $\{a,b,c,d_+\}$, and it is conjectured that it has no other extension $d>c$. We prove that an irregular extension forces $c<4\cdot10^{48}$, against $c<10^{98}$ in recent work of He and Togb\'e. The proof squeezes the index $m$ of the extension, which locates a common term of two Pell sequences, between a floor from congruences, $c<8m^4$, valid for every irregular extension, and ceilings from linear forms in logarithms. The same squeeze, with other bounds, gives three regularity criteria: by the size of $b/a$, which confines irregular extensions to $1+\frac1{1538}<b/a<3355^2$; by pair coordinates, through the hypergeometric method; and by coprime divisors of the index combinations, which settles every Euler triple with two elements in a ratio $j:k$ with $jk\le300$. As applications, the three-parameter family of Cipu, Fujita and Mignotte extends only regularly when $\nu A\ge2$ and $K\ge643$, and when $K=1$, $A\in\{2,3\}$ and $\nu\ge2$; the latter contains the Hoggatt--Bergum triples, for which this recovers Dujella's theorem for extensions $d>c$.
\end{abstract}

\tableofcontents

\newpage

\section{Introduction} \label{sec:intro}

A set of positive integers is a \emph{Diophantine tuple} if the product of any two of its elements, increased by $1$, is a perfect square. Every Diophantine triple $\{a,b,c\}$ with $a<b<c$, where $ab+1=r^2$, $ac+1=s^2$ and $bc+1=t^2$, extends to the Diophantine quadruple $\{a,b,c,d_+\}$, where
\[
d_+=d_+(a,b,c)=a+b+c+2abc+2rst,
\]
as observed by Arkin, Hoggatt and Straus \cite{locbib:ArkinHoggattStraus1979} and, independently, by Gibbs (see \cite{locbib:Dujella2024Book}). An integer $d>c$ such that $\{a,b,c,d\}$ is a Diophantine quadruple is an \emph{extension} of the triple; it is \emph{regular} if $d=d_+(a,b,c)$ and \emph{irregular} otherwise. The regularity conjecture, which goes back to the same authors, asserts that every Diophantine quadruple is regular, that is, that every extension of a Diophantine triple is regular (see \cite{locbib:FujitaMiyazaki2018}). It implies that there is no Diophantine quintuple: Dujella proved that there are only finitely many \cite{locbib:Dujella2004Quintuples}, and He, Togb\'e and Ziegler that there are none \cite{bib:he2016h}. For a fixed triple, Fujita and Miyazaki \cite{locbib:FujitaMiyazaki2018} showed that there are at most eleven extensions, and Cipu, Fujita and Miyazaki \cite{locbib:CipuFujitaMiyazaki2018} that there are at most eight. In a recent preprint He and Togb\'e \cite{locbib:HeTogbe2026Finite} give a proof that there are only finitely many irregular Diophantine quadruples. The conjecture itself is open.

This paper is about the extensions of \emph{Euler triples}, the Diophantine triples $\{a,b,c\}$ with $a<b<c$ and
\[
c=a+b+2r,\qquad r=\sqrt{ab+1}
\]
(Definition~\ref{def:eul_tri_its}). The name is that of He, Togb\'e and Ziegler \cite{bib:he2016h}; Cipu, Fujita and Mignotte \cite{bib:cipu2016} and Dujella \cite{locbib:Dujella2024Book} call these triples regular, a word that in this paper qualifies only extensions. By a lemma of Jones \cite{locbib:Jones1978Second} (see \cite{bib:he2016h}), a Diophantine triple with $a<b<c$ either is an Euler triple or satisfies $c>4ab$. So each Diophantine pair $\{a,b\}$ with $a<b$ lies in exactly one Euler triple with third element larger than $b$, and among the Diophantine triples that contain the pair as their two smallest elements it has the least third element. For an Euler triple, $s=a+r$, $t=b+r$ and $d_+(a,b,c)=4rst$ (Lemma~\ref{lem:ide_eul_tri}), and we write
\[
\alpha=r+\sqrt{ab},\qquad\beta=s+\sqrt{ac},\qquad\gamma=t+\sqrt{bc}
\]
for its units. Cipu, Fujita and Miyazaki \cite{locbib:CipuFujitaMiyazaki2018} showed that an Euler triple has at most three extensions $d>d_+(a,b,c)$.

\subsection{Index systems and the main results} \label{subsec:results}

Let $d$ be an \emph{irregular extension} of an Euler triple $\{a,b,c\}$, that is, an integer $d>c$ with $d\ne d_+(a,b,c)$ such that $\{a,b,c,d\}$ is a Diophantine quadruple, and write $ad+1=x^2$, $bd+1=y^2$ and $cd+1=z^2$ with $x,y,z>0$. An \emph{index system} of $d$ (Definition~\ref{def:ind_sys_ext}) is a quadruple $(\lambda,l,m,n)$, with $\lambda\in\{-1,1\}$ and integers $l,m,n\ge0$, such that
\[
\begin{gathered}
y\sqrt a+x\sqrt b=(\sqrt a+\sqrt b)\,\alpha^{2l},\qquad z\sqrt a+x\sqrt c=(\lambda\sqrt a+\sqrt c)\,\beta^{2m},\\
z\sqrt b+y\sqrt c=(\lambda\sqrt b+\sqrt c)\,\gamma^{2n}.
\end{gathered}
\]
By Proposition~\ref{prop:exi_and_uni:1}, every extension has exactly one index system, and by Lemma~\ref{lem:ind_ord_for:2} the index system of an irregular extension satisfies $3\le n<m<l<2n$; we call $m$ the \emph{index} of the extension. It locates $z$ as a common term of the Pell sequences of the pairs $\{a,c\}$ and $\{b,c\}$, at the positions $m$ and $n$ (Lemma~\ref{lem:mat_for_and:1}). Each of our results compares a lower bound for the index, coming from the arithmetic of the three representations, with an upper bound coming from Diophantine approximation. The first result is a universal lower bound.

\medskip\noindent\textbf{Index floor} (Theorem~\ref{thm:qua_ind_flo:2}). \emph{Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$. Then $c<4m^2(m+\lambda)^2<8m^4$.}

\medskip
In particular, $m>(c/8)^{1/4}$: the index grows at least like the fourth root of $c$. The previous lower bound for the index of an Euler triple, $32m^5>c\log c$ for $c\ge10^7$ \cite{locbib:HeTogbe2026Finite}, gives $m>(c\log c/32)^{1/5}$, a fifth root; Theorem~\ref{thm:qua_ind_flo:2} raises the exponent of $c$ from $1/5$ to $1/4$ and needs no condition on $c$. We do not know whether the exponent $1/4$ is optimal. The index floor is the heart of the paper: it is the lower bound behind the pair-coordinate criterion, the effective bound and the three-parameter family below.

The first criterion concerns close units: two of the units $\alpha,\beta,\gamma$ are close when $b/a$ is large, and when $b-a$ is small compared with $\sqrt{ac}$. In both cases the three representations force regularity.

\medskip\noindent\textbf{Close Pell units} (Theorem~\ref{thm:clo_pel_uni:2}). \emph{Let $\{a,b,c\}$ be an Euler triple with $b\ge3355^2a$ or $\sqrt{ac}\ge3075\,(b-a)$. Then $\{a,b,c\}$ has no irregular extension.}

\medskip
Consequently an Euler triple with an irregular extension satisfies $1+\frac1{1538}<b/a<3355^2$ (Corollary~\ref{cor:rat_win_for:2}). The second condition holds whenever $b-a\le a/1538$; for Euler triples with $a>3.8\cdot10^7$ this range contains the range $b<a+4\sqrt a$ of the close-pair theorem of Filipin, Fujita and Togb\'e \cite{locbib:FilipinFujitaTogbe2014Examples}. The constants come from one numerical inequality in Laurent's bound for linear forms in two logarithms \cite{locbib:Laurent2008}, which they satisfy with a margin below one half of one percent. In their concluding remarks Cipu, Fujita and Mignotte \cite{bib:cipu2016} explain that their two-parameter families became tractable through sharp bounds for the difference of the integer coefficients of the logarithms, and write that ``it remains for future works to obtain similar bounds for general triples, not necessarily given parametrically''. For Euler triples such bounds are the gap inequalities
\[
m>(l-m)\,R_x,\qquad n>(m-n)\,R_z,\qquad\text{where}\quad R_x=\sqrt{\frac ba}\,\log\alpha,\quad R_z=\frac{\sqrt{ac}}{b-a}\,\log\beta
\]
(Lemma~\ref{lem:ind_ine_and:3}), and Theorem~\ref{thm:clo_pel_uni:2} follows from them and Laurent's theorem.

The second criterion uses coordinates adapted to the hypergeometric method. A \emph{pair representation} of sign $\sigma\in\{-1,1\}$ of an Euler triple $\{a,b,c\}$ is a quadruple $(p_1,q_1,p_2,q_2)$ of positive integers with $a=p_1q_1$, $b=p_2q_2$ and $p_1q_2-p_2q_1=2\sigma$ (Definition~\ref{def:pai_rep_eul:1}). Every Euler triple has one, and its \emph{pair coordinates} $(p_1,q_1)$, $(p_2,q_2)$ and $(p_3,q_3)=(p_1+p_2,q_1+q_2)$ satisfy $c=p_3q_3$ (Lemma~\ref{lem:ide_pai_rep:2}).

\medskip\noindent\textbf{Pair coordinates} (Theorem~\ref{thm:reg_fro_pai:2}). \emph{Let $\{a,b,c\}$ be an Euler triple with a pair representation such that $p_1q_3\ge800\,p_3^2$, or such that $p_1q_3\ge42\,p_3^2$ and $c\ge4.5\cdot10^{12}$. Then $\{a,b,c\}$ has no irregular extension.}

\medskip
Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024} proved the regularity of a three-parameter family of Euler triples by the simultaneous approximations of Rickert \cite{locbib:Rickert1993} and the criterion of Bennett \cite{locbib:Bennett1998}, under a growth condition on the parameters. Their approximation measure extends to every pair representation with $p_1q_3\ge168$ (Theorem~\ref{thm:sim_app_mea:1}). Together with the index floor, which takes the place of their congruence lower bound for the index, it gives Theorem~\ref{thm:reg_fro_pai:2}; on their family it removes the growth condition.

The third criterion is arithmetic. For an Euler triple put
\[
\begin{gathered}
\Delta_{ab}=\frac{\gcd(a,b)}{\gcd(a,b,4)},\qquad\Delta_{bc}=\frac{\gcd(b,c)}{\gcd(b,c,4)},\qquad\Delta_{ac}=\frac{\gcd(a,c)}{\gcd(a,c,4)},\\
G_{rc}=\frac{\gcd(r,c)}{\gcd(r,c,2)},\qquad G_{ta}=\frac{\gcd(t,a)}{\gcd(t,a,2)},\qquad G_{sb}=\frac{\gcd(s,b)}{\gcd(s,b,2)},
\end{gathered}
\]
and call $\Pi_1=\Delta_{ab}G_{rc}$, $\Pi_2=\Delta_{bc}G_{ta}$ and $\Pi_3=\Delta_{ac}G_{sb}$ its \emph{coprime divisors} (Definition~\ref{def:cop_div_eul:1}); the two factors of each product are coprime (Lemma~\ref{lem:cop_the_gcd}). The \emph{index combinations} of an index system are $m-n$, $l+\lambda m$ and $l+\lambda n$.

\medskip\noindent\textbf{Coprime divisors} (Theorem~\ref{thm:cop_div_div:1}). \emph{Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with the coprime divisors $\Pi_1,\Pi_2,\Pi_3$ and the gap ratio $R_z$ above. Then
\[
\Pi_1\mid m-n,\qquad\Pi_2\mid l+\lambda m,\qquad\Pi_3\mid l+\lambda n,\qquad\text{and}\qquad m>\Pi_1(1+R_z).
\]}

\medskip
The application is to Euler triples with two elements in a fixed ratio, for which the coprime divisors grow linearly with $c$. An Euler triple has \emph{ratio type} $j:k$, for coprime integers $1\le j<k$, if two of its elements $v<w$ satisfy $jw=kv$ (Definition~\ref{def:rat_typ_eul:1}); for each $j:k$ and each choice of the two positions, these triples come from the positive solutions of the Pell equation $u^2-jkg^2=1$ (Lemma~\ref{lem:eul_tri_fix:2}).

\medskip\noindent\textbf{Fixed ratios} (Theorem~\ref{thm:eul_tri_sma:2}). \emph{Let $\{a,b,c\}$ be an Euler triple of ratio type $j:k$. If $\{a,b,c\}$ has an irregular extension, then
\[
\frac{c}{6(j+k)}-0.15<2.4638\cdot10^{12}(\log c)^2\log\frac{19.46\,c}{6(j+k)} .
\]
If $jk\le300$, then $\{a,b,c\}$ has no irregular extension.}

\medskip
Earlier results of this kind concern single ratios; they are listed in the table at the head of Section~\ref{sec:families}.

Finally, all irregular extensions of Euler triples are confined to an explicit range.

\medskip\noindent\textbf{Effective bound} (Theorem~\ref{thm:eff_bou_for:2}). \emph{Let $\{a,b,c,d\}$ be a Diophantine quadruple with $a<b<c<d$ and $c=a+b+2\sqrt{ab+1}$. If $d\ne d_+(a,b,c)$, then $c<4\cdot10^{48}$.}

\medskip
This improves the bound $c<10^{98}$ of \cite{locbib:HeTogbe2026Finite}. Near the new bound the index floor forces the index $m$ to be of order $10^{12}$.

As applications we settle two subfamilies of the three-parameter family of Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024}. With $F_{-1}=1$, $F_0=0$ and $F_{k+2}=F_{k+1}+F_k$, integers $\nu,A,K\ge1$ and a sign $\varepsilon\in\{-1,1\}$, put $\phi_k=F_kA+F_{k-1}$ and $f_k=\phi_k(\phi_kK+2\varepsilon F_k)$; the \emph{family triple} of the parameter point $(\nu,A,K,\varepsilon)$ is $\{f_\nu,f_{\nu+1},f_{\nu+2}\}$ (Section~\ref{subsec:fam_three}), an Euler triple for $K\ge3$ (Lemma~\ref{lem:eul_tri_and:2}). We prove that the family triple has no irregular extension when $\nu A\ge2$ and either $K\ge643$, or $K\ge128$ and $c\ge4.5\cdot10^{12}$ (Corollary~\ref{cor:the_thr_par:3}), and when $K=1$, $A\in\{2,3\}$ and $\nu\ge2$ (Theorem~\ref{thm:the_thr_par:3}). For $(A,\varepsilon)=(3,-1)$ the family triples are the Hoggatt--Bergum triples $\{F_{2\nu+2},F_{2\nu+4},F_{2\nu+6}\}$, and for extensions $d>c$ Theorem~\ref{thm:the_thr_par:3} recovers Dujella's theorem on them \cite{locbib:Dujella1999HoggattBergum}; these triples are also covered by the results of Filipin, Fujita and Togb\'e \cite{locbib:FilipinFujitaTogbe2014Examples} on the pairs $\{F_{2k},F_{2k+2}\}$ and of Park and Lee \cite{locbib:ParkLee2019Fibonacci} on the pairs $\{F_{2k},F_{2k+4}\}$. The table at the head of Section~\ref{sec:families} compares these applications, and the other families settled here, with what was known.

\subsection{Methods and plan of the paper} \label{subsec:approach}

The lower bounds are arithmetic. Expanding the three Pell sequences at their common terms to second order, by the congruences of Dujella \cite{locbib:Dujella2001Absolute}, and to third order, following He and Togb\'e \cite{locbib:HeTogbe2026Finite}, gives congruences for $l,m,n$ modulo $a$, $b$ and $c$, and integer combinations of them in which the leading terms cancel give the index floor. Reducing the multiplication matrices modulo the gcds of two elements, or of a root and an element, gives the divisibilities behind the coprime divisors, and the divisibility of a quadratic index form in pair coordinates gives a further lower bound in the pair-coordinate criterion; for close units the gap inequalities play the part of the lower bound. The upper bounds are analytic. Those from linear forms in logarithms start from the two linear forms
\[
\Lambda_x=2l\log\alpha-2m\log\beta+\log D_\lambda,\qquad\Lambda_z=2m\log\beta-2n\log\gamma+\log E_\lambda
\]
of Definition~\ref{def:lin_for_and:1}, with explicit algebraic numbers $D_\lambda,E_\lambda$, which satisfy $0<\Lambda_x<4.01\,\beta^{-4m}$ and $0<\Lambda_z<2\,\beta^{-4n}$ (Lemma~\ref{lem:ind_ine_and:3}). They are bounded from below by Laurent's theorem on linear forms in two logarithms \cite{locbib:Laurent2008} for close units, by Matveev's theorem \cite{locbib:Matveev2000} for the a priori bound (Proposition~\ref{prop:the_pri_bou:1}), and by the theorem of Mignotte and Voutier \cite{bib:mignotte2022} on linear forms in three logarithms for the effective bound. For pair coordinates the upper bound comes from the approximants of Rickert \cite{locbib:Rickert1993}, with Bennett's criterion \cite{locbib:Bennett1998} and the prime product of Cipu and Fujita \cite{locbib:CipuFujita2015Bounds}. Individual triples below the analytic thresholds are closed by the reduction of Baker and Davenport \cite{locbib:BakerDavenport1969} in the form of Dujella and Peth\H{o} \cite{locbib:DujellaPetho1998} (Proposition~\ref{prop:bak_dav_red:1}). Several steps of the proofs are finite computations: numerical inequalities certified in interval arithmetic with outward rounding, exhaustive checks over explicit finite sets, and these reductions. Each is stated where it is used, with what it checks and how. Published results are quoted with exact references and used without proof; where we need a variant of a published statement, we say so where it occurs and give the proof.

Section~\ref{sec:index} contains the common setting: Euler triples, their index systems and the two linear forms. Its results are used throughout, above all the existence and uniqueness of the index system (Proposition~\ref{prop:exi_and_uni:1}) and the ordering of the indices (Lemma~\ref{lem:ind_ord_for:2}), on which every later section rests. The index floor, the criteria for close units, pair coordinates and coprime divisors, and the effective bound are proved in Sections~\ref{sec:floor} to~\ref{sec:effective}, in this order. After Section~\ref{sec:index}, Sections~\ref{sec:floor}, \ref{sec:close} and~\ref{sec:coprime} can be read independently of one another; Section~\ref{sec:pair} uses the index floor, and Section~\ref{sec:effective} uses the index floor and the heights and Laurent's theorem of Section~\ref{sec:close}. Section~\ref{sec:families} proves the results on fixed ratios and on the three-parameter family, with a table comparing them with the literature. Appendix~\ref{sec:app_family} contains the proof for the three-parameter family with $643\le K\le2401$, and Appendix~\ref{sec:app_reduction} the reduction for a single triple.

\section{Euler triples, index systems and the two linear forms} \label{sec:index}

This section sets up the objects of the paper and proves the facts on which the later sections rest: every extension of an Euler triple has exactly one index system (Proposition~\ref{prop:exi_and_uni:1}), and for an irregular extension the indices are ordered (Lemma~\ref{lem:ind_ord_for:2}) and the two linear forms $\Lambda_x$ and $\Lambda_z$ are exponentially small in the index (Lemma~\ref{lem:ind_ine_and:3}). Most of it is routine or quoted. The key step is the comparison of two expressions of one number (Lemma~\ref{lem:com_two_exp:1}), which makes both linear forms small.

\subsection{Euler triples and their extensions} \label{subsec:euler}

\begin{definition}
A \textbf{Diophantine tuple} is a finite set of distinct positive integers in which the product of any two distinct elements, increased by $1$, is a perfect square. A Diophantine tuple with three elements is a \textbf{Diophantine triple}, and one with four elements is a \textbf{Diophantine quadruple}.
\label{def:diop_tupl}
\end{definition}

\begin{definition}
Let $\{a,b,c\}$ be a Diophantine triple (Definition~\ref{def:diop_tupl}) with $a<b<c$, and put
\[
d_\pm(a,b,c)=a+b+(2ab+1)c\pm2\sqrt{(ab+1)(ac+1)(bc+1)}.
\]
An \textbf{extension} of $\{a,b,c\}$ is an integer $d>c$ such that $\{a,b,c,d\}$ is a Diophantine quadruple. The extension $d$ is \textbf{regular} if $d=d_+(a,b,c)$ and \textbf{irregular} otherwise. A Diophantine quadruple $\{a,b,c,d\}$ with $a<b<c<d$ is \textbf{regular} or \textbf{irregular} according as $d$ is a regular or an irregular extension of $\{a,b,c\}$.
\label{def:reg_and_irr}
\end{definition}

\begin{definition}
An \textbf{Euler triple} is a set $\{a,b,c\}$ of positive integers $a<b<c$ such that $ab+1=r^2$ for a positive integer $r$ and
\[
c=a+b+2r.
\]
Its \textbf{roots} are $r$, $s=a+r$ and $t=b+r$. Its \textbf{units} are
\[
\alpha=r+\sqrt{ab},\qquad \beta=s+\sqrt{ac},\qquad \gamma=t+\sqrt{bc},
\]
and its \textbf{multiplication matrices} are
\[
\mathbf A=\begin{pmatrix}r&b\\a&r\end{pmatrix},\qquad
\mathbf B=\begin{pmatrix}s&c\\a&s\end{pmatrix},\qquad
\mathbf C=\begin{pmatrix}t&c\\b&t\end{pmatrix}.
\]
\label{def:eul_tri_its}
\end{definition}

\begin{lemma}
Let $\{a,b,c\}$ be an Euler triple with roots $r,s,t$, units $\alpha,\beta,\gamma$ and multiplication matrices $\mathbf A,\mathbf B,\mathbf C$. Then:
\begin{enumerate}
\item $ac+1=s^2$ and $bc+1=t^2$; in particular $\{a,b,c\}$ is a Diophantine triple;
\item $cr-st=rs-at=rt-bs=1$, and $d_+(a,b,c)=4rst=4r(cr-1)$;
\item $r,s,t$ are pairwise coprime, and $\gcd(a,r)=\gcd(a,s)=\gcd(b,t)=1$;
\item $b-a\ge2$, $b\ge3$, $a<r<b$ and $4a<c\le2(a+b)$;
\item none of $ab,ac,bc$ is a perfect square; $\det\mathbf A=\det\mathbf B=\det\mathbf C=1$, and $\alpha^{-1}=r-\sqrt{ab}$, $\beta^{-1}=s-\sqrt{ac}$, $\gamma^{-1}=t-\sqrt{bc}$; for integers $u,v$,
\[
\begin{gathered}(u\sqrt a+v\sqrt b)\,\alpha=u_1\sqrt a+v_1\sqrt b,\qquad (u\sqrt a+v\sqrt c)\,\beta=u_2\sqrt a+v_2\sqrt c,\\ (u\sqrt b+v\sqrt c)\,\gamma=u_3\sqrt b+v_3\sqrt c,\end{gathered}
\]
where $\binom{u_1}{v_1}=\mathbf A\binom uv$, $\binom{u_2}{v_2}=\mathbf B\binom uv$, $\binom{u_3}{v_3}=\mathbf C\binom uv$;
\item $\mathbf B\binom{-1}{1}=\binom tr$, $\mathbf B^{-1}\binom11=\binom{-t}{r}$, $\mathbf C\binom{-1}{1}=\binom sr$ and $\mathbf C^{-1}\binom11=\binom{-s}{r}$.
\end{enumerate}
\label{lem:ide_eul_tri}
\end{lemma}

\begin{proof}
Throughout, $c=a+b+2r$, $s=a+r$, $t=b+r$ and $r^2=ab+1$.

\emph{Items 1 and 2.} One has $s^2=a^2+2ar+ab+1=a(a+b+2r)+1=ac+1$, and in the same way $t^2=bc+1$; with $ab+1=r^2$ this shows that $\{a,b,c\}$ is a Diophantine triple (Definition~\ref{def:diop_tupl}). Next,
\[
cr-st=r(a+b)+2r^2-ab-r(a+b)-r^2=r^2-ab=1,
\]
\[
rs-at=ra+r^2-ab-ar=1,\qquad rt-bs=rb+r^2-ab-br=1.
\]
By Definition~\ref{def:reg_and_irr} and item 1, $d_+(a,b,c)=a+b+(2ab+1)c+2rst$. Using $a+b=c-2r$, $2ab+1=2r^2-1$ and $cr-1=st$,
\[
d_+(a,b,c)=c-2r+(2r^2-1)c+2rst=2r(cr-1+st)=4rst=4r(cr-1).
\]

\emph{Item 3.} A common divisor of $r$ and $s$ divides $rt-bs=1$; a common divisor of $r$ and $t$, or of $s$ and $t$, divides $rs-at=1$; a common divisor of $a$ and $r$ divides $rs-at=1$. Finally $s^2-ac=1$ and $t^2-bc=1$ give $\gcd(a,s)=\gcd(b,t)=1$.

\emph{Item 4.} If $b=a+1$, then $a^2<ab+1=a^2+a+1<(a+1)^2$, so $ab+1$ is not a square; hence $b-a\ge2$ and $b\ge3$. Since $r^2=ab+1>a^2$, $r>a$; since $a\le b-1$, $r^2\le b^2-b+1<b^2$, so $r<b$. Then $c=a+b+2r>a+a+2a=4a$. Finally $(a+b)^2-4r^2=(b-a)^2-4\ge0$, so $2r\le a+b$ and $c\le2(a+b)$.

\emph{Item 5.} Since $r>a\ge1$, $r\ge2$ and $(r-1)^2<r^2-1=ab<r^2$, so $ab$ is not a square; likewise $ac=s^2-1$ and $bc=t^2-1$ with $s,t\ge3$. The determinants are $r^2-ab$, $s^2-ac$, $t^2-bc$, all equal to $1$ by $r^2=ab+1$ and item 1, and $(r+\sqrt{ab})(r-\sqrt{ab})=r^2-ab=1$, and likewise for $\beta,\gamma$. Expanding,
\[
(u\sqrt a+v\sqrt b)(r+\sqrt{ab})=(ru+bv)\sqrt a+(au+rv)\sqrt b,
\]
\[
\begin{gathered}(u\sqrt a+v\sqrt c)(s+\sqrt{ac})=(su+cv)\sqrt a+(au+sv)\sqrt c,\\ (u\sqrt b+v\sqrt c)(t+\sqrt{bc})=(tu+cv)\sqrt b+(bu+tv)\sqrt c,\end{gathered}
\]
which are the matrix products of item 5. Since $ab$ is not a square, $\sqrt a$ and $\sqrt b$ are linearly independent over $\mathbb Q$, so the coordinates in the first display are unique; likewise for the pairs $\sqrt a,\sqrt c$ and $\sqrt b,\sqrt c$.

\emph{Item 6.} Since $c-s=b+r=t$, $s-a=r$, $c-t=a+r=s$ and $t-b=r$,
\[
\mathbf B\binom{-1}{1}=\binom{c-s}{s-a}=\binom tr,\qquad \mathbf B^{-1}\binom11=\begin{pmatrix}s&-c\\-a&s\end{pmatrix}\binom11=\binom{-t}{r},
\]
\[
\mathbf C\binom{-1}{1}=\binom{c-t}{t-b}=\binom sr,\qquad \mathbf C^{-1}\binom11=\begin{pmatrix}t&-c\\-b&t\end{pmatrix}\binom11=\binom{-s}{r},
\]
where $\mathbf B^{-1}$ and $\mathbf C^{-1}$ are the adjugates because the determinants are $1$.
\end{proof}

\subsection{The index system of an extension} \label{subsec:index_system}

An extension $d$ of an Euler triple gives one solution of the Pell equation of each pair of the triple, and the index system records where these solutions lie in the orbits of the units.

\begin{definition}
Let $d$ be an extension (Definition~\ref{def:reg_and_irr}) of an Euler triple $\{a,b,c\}$ with units $\alpha,\beta,\gamma$ (Definition~\ref{def:eul_tri_its}), and let $x,y,z$ be the positive integers with
\[
ad+1=x^2,\qquad bd+1=y^2,\qquad cd+1=z^2.
\]
An \textbf{index system} of $d$ is a quadruple $(\lambda,l,m,n)$, where $\lambda\in\{-1,1\}$ and $l,m,n\ge0$ are integers, such that
\[
y\sqrt a+x\sqrt b=(\sqrt a+\sqrt b)\,\alpha^{2l},\qquad
z\sqrt a+x\sqrt c=(\lambda\sqrt a+\sqrt c)\,\beta^{2m},\qquad
z\sqrt b+y\sqrt c=(\lambda\sqrt b+\sqrt c)\,\gamma^{2n}.
\]
The integer $m$ is the \textbf{index} of the index system. The \textbf{Pell equation of the pair} $\{a,b\}$ is the equation $ay^2-bx^2=a-b$ in the unknowns $x,y$; likewise the Pell equation of $\{a,c\}$ is $az^2-cx^2=a-c$, and that of $\{b,c\}$ is $bz^2-cy^2=b-c$.
\label{def:ind_sys_ext}
\end{definition}

By Proposition~\ref{prop:exi_and_uni:1} below, every extension has exactly one index system, so we speak of the index system and the index of an extension. The pair $(x,y)$ solves the Pell equation of $\{a,b\}$, since $ay^2-bx^2=a(bd+1)-b(ad+1)=a-b$; likewise $(x,z)$ and $(y,z)$ solve those of $\{a,c\}$ and $\{b,c\}$. The second and third displays say that $z=V^\lambda_m=W^\lambda_n$ (Lemma~\ref{lem:mat_for_and:1}), with the Pell sequences defined below; in the notation of Dujella \cite{locbib:Dujella2001Absolute} and of Fujita and Miyazaki \cite{locbib:FujitaMiyazaki2018} this reads $z=v_{2m}=w_{2n}$.

Let $\{a,b,c\}$ be an Euler triple with multiplication matrices $\mathbf B,\mathbf C$ (Definition~\ref{def:eul_tri_its}). For $\lambda\in\{-1,1\}$ and integers $j\ge0$, the \textbf{Pell sequences} $V^\lambda_j$ and $W^\lambda_j$ are the first coordinates of the integer vectors
\[
\mathbf B^{2j}\binom{\lambda}{1}\qquad\text{and}\qquad\mathbf C^{2j}\binom{\lambda}{1},
\]
respectively.

\begin{lemma}
Let $P,Q,S$ be positive integers with $PQ+1=S^2$, put $\eta_{PQ}=S+\sqrt{PQ}$, and let $u_0,v_0\in\mathbb Z$. For $j\ge0$ let $u_j,v_j\in\mathbb Z$ be defined by
\[
u_j\sqrt P+v_j\sqrt Q=(u_0\sqrt P+v_0\sqrt Q)\,\eta_{PQ}^{\,j}.
\]
\begin{enumerate}
\item The even subsequences satisfy $X_{i+1}=(4PQ+2)X_i-X_{i-1}$ for $i\ge1$, where $X_i=u_{2i}$ or $X_i=v_{2i}$.
\item For every integer $i\ge0$,
\[
\begin{aligned}
u_{2i}&\equiv u_0+2Qi\,(Pi\,u_0+S\,v_0)\pmod{8PQ^2},\\
v_{2i}&\equiv v_0+2Pi\,(Qi\,v_0+S\,u_0)\pmod{8P^2Q}.
\end{aligned}
\]
\end{enumerate}
\label{lem:eve_ind_rec}
\end{lemma}

\begin{proof}
Item 2 is a form of the second-order congruences of Dujella \cite{locbib:Dujella2001Absolute} (see also \cite{locbib:Dujella2024Book}) that is symmetric in the two square roots and covers both coordinates, with the moduli $8PQ^2$ and $8P^2Q$; we give the proof.

Since $PQ=S^2-1$ with $S\ge2$, $PQ$ is not a square, so $\sqrt P$ and $\sqrt Q$ are linearly independent over $\mathbb Q$ and $u_j,v_j$ are well defined; explicitly $u_{j+1}=Su_j+Qv_j$ and $v_{j+1}=Pu_j+Sv_j$.

\emph{Item 1.} Since $\eta_{PQ}^{-1}=S-\sqrt{PQ}$, one has $\eta_{PQ}^2+\eta_{PQ}^{-2}=2(2PQ+1)=4PQ+2$, hence $\eta_{PQ}^{2(i+1)}=(4PQ+2)\eta_{PQ}^{2i}-\eta_{PQ}^{2(i-1)}$. Multiplying by $u_0\sqrt P+v_0\sqrt Q$ and comparing the coefficients of $\sqrt P$ and $\sqrt Q$ gives item 1.

\emph{Item 2.} Put $T=PQ$ and write $\eta_{PQ}^{2i}=U_i+K_i\sqrt T$ with $U_i,K_i\in\mathbb Z$. Expanding $(u_0\sqrt P+v_0\sqrt Q)(U_i+K_i\sqrt{PQ})$ gives
\[
u_{2i}=u_0U_i+Qv_0K_i,\qquad v_{2i}=v_0U_i+Pu_0K_i.
\tag{1}
\]
From $\eta_{PQ}^{2i+2}=\eta_{PQ}^{2i}\bigl((2T+1)+2S\sqrt T\bigr)$ one gets $U_{i+1}=(2T+1)U_i+2STK_i$ and $K_{i+1}=(2T+1)K_i+2SU_i$, with $U_0=1$, $K_0=0$. By induction $K_i=SJ_i$ with $J_i\in\mathbb Z$, where $J_0=0$ and, using $S^2=T+1$,
\[
J_{i+1}=(2T+1)J_i+2U_i,\qquad U_{i+1}=(2T+1)U_i+2T(T+1)J_i.
\]
We claim that
\[
U_i\equiv1+2i^2T\pmod{8T^2},\qquad J_i\equiv2i\pmod{8T}.
\tag{2}
\]
This holds for $i=0$. If $U_i=1+2i^2T+8T^2g$ and $J_i=2i+8Th$ with $g,h\in\mathbb Z$, then
\[
J_{i+1}=2(i+1)+4i(i+1)T+8T\,(h+2Th+2Tg),
\]
\[
U_{i+1}=1+2(i+1)^2T+4i(i+1)T^2+8T^2\,(g+2Tg+2h+2Th),
\]
and $8\mid4i(i+1)$, which proves (2) for $i+1$.

By (1) and (2),
\[
u_{2i}-u_0-2Qi(Piu_0+Sv_0)=u_0\bigl(U_i-1-2i^2PQ\bigr)+QSv_0\bigl(J_i-2i\bigr),
\]
where the first term is divisible by $8T^2=8P^2Q^2$ and the second by $8QT=8PQ^2$. Likewise
\[
v_{2i}-v_0-2Pi(Qiv_0+Su_0)=v_0\bigl(U_i-1-2i^2PQ\bigr)+PSu_0\bigl(J_i-2i\bigr)\equiv0\pmod{8P^2Q}.\qedhere
\]

\end{proof}

\begin{lemma}
Let $\{a,b,c\}$ be an Euler triple with roots $r,s,t$, units $\alpha,\beta,\gamma$ and multiplication matrices $\mathbf A,\mathbf B,\mathbf C$, and let $\lambda\in\{-1,1\}$.
\begin{enumerate}
\item For every integer $k\ge0$, the vectors $\mathbf A^k\binom11$, $\mathbf B^k\binom\lambda1$ and $\mathbf C^k\binom\lambda1$ are the coordinate vectors of $(\sqrt a+\sqrt b)\,\alpha^k$ with respect to $\sqrt a,\sqrt b$, of $(\lambda\sqrt a+\sqrt c)\,\beta^k$ with respect to $\sqrt a,\sqrt c$, and of $(\lambda\sqrt b+\sqrt c)\,\gamma^k$ with respect to $\sqrt b,\sqrt c$. Equivalently, they are the vectors $\binom{u_k}{v_k}$ of Lemma~\ref{lem:eve_ind_rec} for $(P,Q,S,u_0,v_0)=(a,b,r,1,1)$, $(a,c,s,\lambda,1)$ and $(b,c,t,\lambda,1)$, respectively.
\item Let $d$ be an extension of $\{a,b,c\}$, let $x,y,z$ be as in Definition~\ref{def:ind_sys_ext}, and let $l,m,n\ge0$ be integers. The first, second and third displays of Definition~\ref{def:ind_sys_ext} hold if and only if, respectively,
\[
\binom yx=\mathbf A^{2l}\binom11,\qquad\binom zx=\mathbf B^{2m}\binom\lambda1,\qquad\binom zy=\mathbf C^{2n}\binom\lambda1 .
\]
In particular, if $(\lambda,l,m,n)$ is an index system of $d$, then $z=V^\lambda_m=W^\lambda_n$, where $V^\lambda_j$ and $W^\lambda_j$ are the Pell sequences.
\item For every integer $j\ge1$,
\[
\begin{gathered}\mathbf A^{2j+2}\binom11=(4ab+2)\,\mathbf A^{2j}\binom11-\mathbf A^{2j-2}\binom11,\\
\mathbf B^{2j+2}\binom\lambda1=(4ac+2)\,\mathbf B^{2j}\binom\lambda1-\mathbf B^{2j-2}\binom\lambda1,\end{gathered}
\]
\[
\mathbf C^{2j+2}\binom\lambda1=(4bc+2)\,\mathbf C^{2j}\binom\lambda1-\mathbf C^{2j-2}\binom\lambda1 .
\]
In particular the Pell sequences satisfy $V^\lambda_{j+1}=(4ac+2)V^\lambda_j-V^\lambda_{j-1}$ and $W^\lambda_{j+1}=(4bc+2)W^\lambda_j-W^\lambda_{j-1}$ for $j\ge1$, and their initial terms are
\[
V^\lambda_0=W^\lambda_0=\lambda,\qquad V^\lambda_1=\lambda(2ac+1)+2sc,\qquad W^\lambda_1=\lambda(2bc+1)+2tc .
\]
Both coordinates of $\mathbf B^{2j}\binom\lambda1$ and both coordinates of $\mathbf C^{2j}\binom\lambda1$ are strictly increasing in $j\ge0$ and positive for $j\ge1$.
\end{enumerate}
\label{lem:mat_for_and:1}
\end{lemma}

\begin{proof}
By item 5 of Lemma~\ref{lem:ide_eul_tri}, none of $ab,ac,bc$ is a square, so each of the pairs $\sqrt a,\sqrt b$, $\sqrt a,\sqrt c$ and $\sqrt b,\sqrt c$ is linearly independent over $\mathbb Q$ and coordinate vectors with respect to it are unique; by the same item, multiplication by $\alpha$, $\beta$, $\gamma$ acts on them through $\mathbf A$, $\mathbf B$, $\mathbf C$. Induction on $k$ gives the first assertion of item 1. Since $ab+1=r^2$ (Definition~\ref{def:eul_tri_its}) and $ac+1=s^2$, $bc+1=t^2$ (Lemma~\ref{lem:ide_eul_tri}, item 1), the triples $(P,Q,S)=(a,b,r)$, $(a,c,s)$, $(b,c,t)$ satisfy the hypothesis of Lemma~\ref{lem:eve_ind_rec}, with $\eta_{PQ}=\alpha,\beta,\gamma$, and its vectors $\binom{u_k}{v_k}$ are, by their defining identity, the coordinate vectors just described. Item 2 follows from item 1 by the uniqueness of coordinates, and $z=V^\lambda_m=W^\lambda_n$ are the first coordinates of its last two identities, by the definition of the Pell sequences.

For item 3, the three vector recurrences are item 1 of Lemma~\ref{lem:eve_ind_rec}, applied to both coordinates, and their first coordinates for $\mathbf B$ and $\mathbf C$ are the recurrences of $V^\lambda_j$ and $W^\lambda_j$. Since $\mathbf B\binom\lambda1=\binom{\lambda s+c}{\lambda a+s}$ and $s^2=ac+1$,
\[
\mathbf B^2\binom\lambda1=\binom{\lambda(2ac+1)+2sc}{1+2a(c+\lambda s)},\qquad\text{and likewise}\qquad \mathbf C^2\binom\lambda1=\binom{\lambda(2bc+1)+2tc}{1+2b(c+\lambda t)},
\]
which gives the initial terms. Let $(X_j)_{j\ge0}$ be one of the four coordinate sequences of $\mathbf B^{2j}\binom\lambda1$ and $\mathbf C^{2j}\binom\lambda1$. By the recurrences, $X_{j+1}-X_j=4PQ\,X_j+(X_j-X_{j-1})$ for $j\ge1$, with $PQ=ac$ or $bc$. Since $c-s=b+r>0$, $c-t=a+r>0$ and $s-a=t-b=r$, the second coordinates at $j=1$ are at least $1+2a(c-s)>1$ and $1+2b(c-t)>1$, and $V^\lambda_1,W^\lambda_1\ge2cr-1>1\ge\lambda$; so $X_1>X_0$ and $X_1>0$, and by induction $X_{j+1}>X_j>0$ for every $j\ge1$.

\end{proof}

We quote two results on the fundamental solutions of these Pell equations; they are the inputs of Proposition~\ref{prop:exi_and_uni:1}.

\begin{thm}
Let $d$ be an extension of an Euler triple $\{a,b,c\}$ with roots $r,s,t$ and multiplication matrices $\mathbf B,\mathbf C$, and let $x,y,z$ be as in Definition~\ref{def:ind_sys_ext}. There are integers $k_1,k_2\ge0$ and integers $z_1,x_1,z_2,y_2$ with $x_1,y_2>0$ such that
\[
\binom zx=\mathbf B^{k_1}\binom{z_1}{x_1},\qquad \binom zy=\mathbf C^{k_2}\binom{z_2}{y_2},
\]
and, according to the parities of $(k_1,k_2)$:
\begin{itemize}
\item even/even: $(|z_1|,x_1;|z_2|,y_2)=(1,1;1,1)$, with $z_1=z_2$;
\item odd/even: $(|z_1|,x_1;|z_2|,y_2)=(t,r;1,1)$, with $z_1z_2<0$;
\item even/odd: $(|z_1|,x_1;|z_2|,y_2)=(1,1;s,r)$, with $z_1z_2<0$;
\item odd/odd: $(|z_1|,x_1;|z_2|,y_2)=(t,r;s,r)$, with $z_1z_2>0$.
\end{itemize}
\label{thm:cla_the_fun}
\end{thm}

\begin{proof}
This is \cite[Theorem~2.1]{locbib:CipuFujitaMiyazaki2018}, specialised to an Euler triple; that theorem completes \cite[Theorem~1.3]{locbib:FujitaMiyazaki2018} by the values of the second coordinates. In the source the fundamental solutions are written $(z_0,x_0)$ and $(z_1,y_1)$ and the exponents $m,n$; its matrices of multiplication by $\beta$ and $\gamma$ are $\mathbf B$ and $\mathbf C$ (Lemma~\ref{lem:ide_eul_tri}, item 5); and the values $cr-st$, $rs-at$, $rt-bs$ that occur in its four cases are all equal to $1$ (Lemma~\ref{lem:ide_eul_tri}, item 2). With these values the two alternatives of the even/even case coincide, and the four cases become the four cases above.
\end{proof}

\begin{lemma}
Let $P<Q$ be positive integers with $PQ+1=S^2$ for an integer $S$, and put $\eta_{PQ}=S+\sqrt{PQ}$. Every solution in positive integers $(X,Y)$ of $PY^2-QX^2=P-Q$ satisfies
\[
Y\sqrt P+X\sqrt Q=(Y_0\sqrt P+X_0\sqrt Q)\,\eta_{PQ}^{\,k}
\]
for an integer $k\ge0$ and an integer solution $(X_0,Y_0)$ of the same equation with
\[
1\le X_0\le\sqrt{\frac{P(Q-P)}{2(S-1)}},\qquad 1\le|Y_0|\le\sqrt{\frac{(S-1)(Q-P)}{2P}} .
\]
In particular $Y_0^2<Q^2/4$.
\label{lem:bou_fun_sol}
\end{lemma}

\begin{proof}
This is \cite[Lemma~8]{bib:he2016h} (numbering of the arXiv version~2), going back to \cite{locbib:Dujella2001Absolute}. For the last inequality, $S^2-1=PQ$ gives $(S-1)/P=Q/(S+1)$, so $Y_0^2\le Q(Q-P)/(2(S+1))$; since $S\ge2$ and $Q-P<Q$, this is less than $Q^2/4$.
\end{proof}

\begin{prop}
Every extension of an Euler triple has exactly one index system.
\label{prop:exi_and_uni:1}
\end{prop}

\begin{proof}
Existence comes from the classification of the fundamental solutions (Theorem~\ref{thm:cla_the_fun}), which gives the second and third displays of Definition~\ref{def:ind_sys_ext}, and from the bounded fundamental solutions of the Pell equation of $\{a,b\}$ (Lemma~\ref{lem:bou_fun_sol}), which give the first; uniqueness follows by comparing two index systems in the three displays. For $d>d_+(a,b,c)$ existence is known \cite[Introduction]{locbib:FujitaMiyazaki2018}; see also \cite{locbib:CipuFujitaMignotte2024} for the three-parameter family. The proof below is valid for every extension.

Let $d$ be an extension of the Euler triple $\{a,b,c\}$, with roots $r,s,t$, units $\alpha,\beta,\gamma$, multiplication matrices $\mathbf B,\mathbf C$, and $x,y,z$ as in Definition~\ref{def:ind_sys_ext}.

\emph{The second and third displays.} By Theorem~\ref{thm:cla_the_fun} there are integers $k_1,k_2\ge0$ and fundamental solutions with $\binom zx=\mathbf B^{k_1}\binom{z_1}{x_1}$ and $\binom zy=\mathbf C^{k_2}\binom{z_2}{y_2}$, in one of four parity cases. Let $\varepsilon\in\{-1,1\}$ be the sign of $z_1$. By the one-step identities of Lemma~\ref{lem:ide_eul_tri}, item 6, the four cases convert as follows.
\begin{itemize}
\item Even/even, $k_1=2m_0$, $k_2=2n_0$: $(z_1,x_1)=(z_2,y_2)=(\varepsilon,1)$. Take $\lambda=\varepsilon$, $m=m_0$, $n=n_0$.
\item Odd/odd, $k_1=2m_0+1$, $k_2=2n_0+1$: $(z_1,x_1)=(\varepsilon t,r)$, $(z_2,y_2)=(\varepsilon s,r)$. If $\varepsilon=1$, then $\binom tr=\mathbf B\binom{-1}1$ and $\binom sr=\mathbf C\binom{-1}1$ give $\binom zx=\mathbf B^{2m_0+2}\binom{-1}1$, $\binom zy=\mathbf C^{2n_0+2}\binom{-1}1$: take $\lambda=-1$, $m=m_0+1$, $n=n_0+1$. If $\varepsilon=-1$, then $\binom{-t}r=\mathbf B^{-1}\binom11$ and $\binom{-s}r=\mathbf C^{-1}\binom11$ give $\binom zx=\mathbf B^{2m_0}\binom11$, $\binom zy=\mathbf C^{2n_0}\binom11$: take $\lambda=1$, $m=m_0$, $n=n_0$.
\item Even/odd, $k_1=2m_0$, $k_2=2n_0+1$: $(z_1,x_1)=(\varepsilon,1)$, $(z_2,y_2)=(-\varepsilon s,r)$. If $\varepsilon=1$: $\lambda=1$, $m=m_0$, $n=n_0$. If $\varepsilon=-1$: $\lambda=-1$, $m=m_0$, $n=n_0+1$.
\item Odd/even, $k_1=2m_0+1$, $k_2=2n_0$: $(z_1,x_1)=(\varepsilon t,r)$, $(z_2,y_2)=(-\varepsilon,1)$. If $\varepsilon=1$: $\lambda=-1$, $m=m_0+1$, $n=n_0$. If $\varepsilon=-1$: $\lambda=1$, $m=m_0$, $n=n_0$.
\end{itemize}
In every case $\binom zx=\mathbf B^{2m}\binom\lambda1$ and $\binom zy=\mathbf C^{2n}\binom\lambda1$ with the same $\lambda$ and $m,n\ge0$, which by item 2 of Lemma~\ref{lem:mat_for_and:1} are the second and third displays.

\emph{The first display.} The positive integers $x,y$ satisfy $ay^2-bx^2=a(bd+1)-b(ad+1)=a-b$. By Lemma~\ref{lem:bou_fun_sol} with $(P,Q,S)=(a,b,r)$, so that $\eta_{PQ}=\alpha$, there are an integer $k\ge0$ and integers $X_0\ge1$, $Y_0$ with $aY_0^2-bX_0^2=a-b$, $Y_0^2<b^2/4$ and
\[
y\sqrt a+x\sqrt b=(Y_0\sqrt a+X_0\sqrt b)\,\alpha^k.
\]
Write $\alpha^k=p_k+q_k\sqrt{ab}$. Then $y=Y_0p_k+bX_0q_k$, and in the binomial expansion of $(r+\sqrt{ab})^k$ every term of $p_k$ except $r^k$ contains a positive power of $ab$; so $y\equiv Y_0r^k\pmod b$. On the other hand, writing $\gamma^{2n}=u+v\sqrt{bc}$, the third display gives $y=u+\lambda bv$, and in the same way $u\equiv t^{2n}=(bc+1)^n\equiv1\pmod b$. Hence $Y_0r^k\equiv1\pmod b$, and since $r^2=ab+1\equiv1\pmod b$ (multiply by $r$ when $k$ is odd),
\[
Y_0\equiv1\pmod b\ \ (k\text{ even}),\qquad Y_0\equiv r\pmod b\ \ (k\text{ odd}).
\]
By Lemma~\ref{lem:ide_eul_tri}, item 4, $b\ge3$ and $1\le r<b$; and the integers in $(-\frac b2,\frac b2)$ are pairwise incongruent modulo $b$.

If $k$ is even, $Y_0=1$, hence $bX_0^2=b$ and $X_0=1$; take $l=k/2$.

If $k$ is odd, $Y_0\in\{r,r-b\}$. The value $Y_0=r$ gives $bX_0^2=ar^2-a+b=b(a^2+1)$, impossible since $a^2<a^2+1<(a+1)^2$. So $Y_0=r-b$, and $bX_0^2=a(r-b)^2-a+b=b(r-a)^2$ by $ab+1=r^2$; as $r>a$, $X_0=r-a$. Then
\[
Y_0\sqrt a+X_0\sqrt b=(r-b)\sqrt a+(r-a)\sqrt b=(\sqrt a+\sqrt b)(r-\sqrt{ab})=(\sqrt a+\sqrt b)\,\alpha^{-1},
\]
so the first display holds with $l=(k-1)/2\ge0$.

\emph{Uniqueness.} Let $(\lambda_1,l_1,m_1,n_1)$ and $(\lambda_2,l_2,m_2,n_2)$ be index systems of $d$; we show first that $\lambda_1=\lambda_2$. By the second display, $(\lambda_1\sqrt a+\sqrt c)\beta^{2m_1}=(\lambda_2\sqrt a+\sqrt c)\beta^{2m_2}$. If $\lambda_1\ne\lambda_2$ then, up to exchanging the two systems, $\lambda_1=1$, $\lambda_2=-1$, and
\[
\beta^{2(m_2-m_1)}=\frac{\sqrt c+\sqrt a}{\sqrt c-\sqrt a}=\frac{c+a}{c-a}+\frac{2}{c-a}\sqrt{ac}.
\]
The left side lies in $\mathbb Z[\sqrt{ac}]$, because $\beta^{\pm1}=s\pm\sqrt{ac}$ (Lemma~\ref{lem:ide_eul_tri}, item 5), and $\sqrt{ac}$ is irrational; so $(c-a)\mid2$. But $c>4a$ (Lemma~\ref{lem:ide_eul_tri}, item 4), so $c-a>3a\ge3$, a contradiction.

With $\lambda_1=\lambda_2$, after cancelling the factors $\lambda_1\sqrt a+\sqrt c$, $\lambda_1\sqrt b+\sqrt c$ and $\sqrt a+\sqrt b$, which are nonzero as $a<b<c$, the second display gives $\beta^{2(m_1-m_2)}=1$, so $m_1=m_2$ because $\beta>1$. The third display gives $\gamma^{2(n_1-n_2)}=1$, so $n_1=n_2$, and the first gives $\alpha^{2(l_1-l_2)}=1$, so $l_1=l_2$.

\end{proof}

The next lemma identifies the index system of the regular extension. It is used to exclude small indices in Lemma~\ref{lem:ind_ord_for:2}, and its common term $V^{-1}_1=W^{-1}_1$ reappears in the finite computations of Section~\ref{sec:families} and Appendix~\ref{sec:app_family}.

\begin{lemma}
Let $\{a,b,c\}$ be an Euler triple. Then $d_+(a,b,c)$ is an extension of $\{a,b,c\}$, and its index system is $(-1,1,1,1)$. In particular $V^{-1}_1=W^{-1}_1$, and this common term is the number $z$ of $d_+(a,b,c)$.
\label{lem:ind_sys_the:1}
\end{lemma}

\begin{proof}
Let $r,s,t$ be the roots of $\{a,b,c\}$ and $d=d_+(a,b,c)$. By Lemma~\ref{lem:ide_eul_tri}, item 2, $d=4rst$ and $st=cr-1$, so $d=4r(cr-1)>c$, as $r>a\ge1$ (item 4 of Lemma~\ref{lem:ide_eul_tri}). By Definition~\ref{def:eul_tri_its} and items 2 and 6 of Lemma~\ref{lem:ide_eul_tri} ($rs-at=rt-bs=1$, $\mathbf B\binom{-1}1=\binom tr$, $\mathbf C\binom{-1}1=\binom sr$),
\[
\begin{gathered}\mathbf A^2\binom11=\mathbf A\binom ts=\binom{1+2bs}{1+2at},\qquad\mathbf B^2\binom{-1}1=\mathbf B\binom tr=\binom{cr+st}{1+2at},\\ \mathbf C^2\binom{-1}1=\mathbf C\binom sr=\binom{cr+st}{1+2bs}.\end{gathered}
\]
Put $x=1+2at$, $y=1+2bs$ and $z=cr+st$. Since $rs=1+at$, $rt=1+bs$ and $cr-st=1$,
\[
x^2=1+4at\,rs=ad+1,\qquad y^2=1+4bs\,rt=bd+1,\qquad z^2=(cr-st)^2+4crst=cd+1,
\]
so, by item 1 of Lemma~\ref{lem:ide_eul_tri}, $d$ is an extension of $\{a,b,c\}$ and $x,y,z$ are its numbers of Definition~\ref{def:ind_sys_ext}. By item 2 of Lemma~\ref{lem:mat_for_and:1}, the three identities above are the three displays of Definition~\ref{def:ind_sys_ext} for $(\lambda,l,m,n)=(-1,1,1,1)$, which by Proposition~\ref{prop:exi_and_uni:1} is therefore the index system of $d$. Finally $z=V^{-1}_1=W^{-1}_1$ by the definition of the Pell sequences.

\end{proof}

\subsection{The index ordering and the two linear forms} \label{subsec:forms}

For an irregular extension the indices are ordered, $3\le n<m<l<2n$, and the triple is not small, $b>4000$; the second fact is a result of Cipu, Filipin and Fujita \cite{locbib:CipuFilipinFujita2016}, which we quote.

\begin{thm}
Let $\{a,b,c\}$ be a Diophantine triple with $a<b<c$, and let $d$ be an extension of $\{a,b,c\}$ with $d>d_+(a,b,c)$. Then $b>4000$.
\label{thm:low_bou_for}
\end{thm}

\begin{proof}
This is a result of Cipu, Filipin and Fujita \cite{locbib:CipuFilipinFujita2016}, in the form quoted in \cite[Lemma~2.1]{locbib:FujitaMiyazaki2018}: if $a<b<c<d_+(a,b,c)<d$, then $b>21000$ when $b<2a$, $b>130000$ when $2a\le b\le12a$, and $b>4000$ when $b>12a$. The hypothesis $c<d_+(a,b,c)$ holds because $d_+(a,b,c)>(2ab+1)c$ (Definition~\ref{def:reg_and_irr}).
\end{proof}

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$. Then
\[
3\le n<m<l<2n,\qquad m\ge4,\qquad l\ge5,
\]
and $d>d_+(a,b,c)$ and $b>4000$.
\label{lem:ind_ord_for:2}
\end{lemma}

\begin{proof}
Each of the inequalities $n<m$, $m<l$ and $l<2n$ compares the same coordinate, $z$, $x$ or $y$, along two sequences built from the three displays of Definition~\ref{def:ind_sys_ext}. The two sequences satisfy second-order recurrences with different coefficients; the one with the larger coefficient stays ahead (the comparison principle below), so it reaches the common value at the smaller index.

By items 1 and 5 of Lemma~\ref{lem:ide_eul_tri}, $s^2=ac+1$, $t^2=bc+1$, and multiplication by $\alpha,\beta,\gamma$ acts on coordinates through $\mathbf A,\mathbf B,\mathbf C$. For $k\ge0$ write $\mathbf A^k\binom11=\binom{u_k}{v_k}$, i.e.\ $(\sqrt a+\sqrt b)\alpha^k=u_k\sqrt a+v_k\sqrt b$; then $u_0=v_0=1$, $u_{k+1}=ru_k+bv_k$, $v_{k+1}=au_k+rv_k$, so $u_k,v_k$ are positive and strictly increasing in $k$. For $j\ge0$ write
\[
\mathbf B^{2j}\binom\lambda1=\binom{V^\lambda_j}{\xi_j},\qquad \mathbf C^{2j}\binom\lambda1=\binom{W^\lambda_j}{\psi_j},
\]
with the Pell sequences $V^\lambda_j,W^\lambda_j$. By item 2 of Lemma~\ref{lem:mat_for_and:1}, the three displays say
\[
x=v_{2l}=\xi_m,\qquad y=u_{2l}=\psi_n,\qquad z=V^\lambda_m=W^\lambda_n .
\]
By item 3 of Lemma~\ref{lem:mat_for_and:1}, the sequences $(v_{2j})_j$, $(V^\lambda_j)_j$ and $(\xi_j)_j$, $(W^\lambda_j)_j$ and $(\psi_j)_j$ satisfy $X_{j+1}=TX_j-X_{j-1}$ ($j\ge1$) with $T=4ab+2$, $4ac+2$, $4bc+2$ respectively; and $(u_{4j})_j$ satisfies it with $T=T_\alpha:=\alpha^4+\alpha^{-4}=2(8r^4-8r^2+1)$, since $\alpha^4$ and $\alpha^{-4}$ are the roots of $X^2-T_\alpha X+1$. The initial values of $(V^\lambda_j)$ and $(W^\lambda_j)$ are given in item 3 of Lemma~\ref{lem:mat_for_and:1}; those of the other sequences are $v_0=\xi_0=\psi_0=u_0=1$ and
\[
v_2=1+2a(b+r),\qquad \xi_1=1+2a(c+\lambda s),
\]
\[
\psi_1=1+2b(c+\lambda t),\qquad u_4=8r^4-8r^2+1+4br(2r^2-1).
\]

We use the following comparison principle. Let $X_{j+1}=T_1X_j-X_{j-1}$ and $Y_{j+1}=T_2Y_j-Y_{j-1}$ ($j\ge1$) with $T_1>T_2\ge2$, and let $j_0\ge1$ be such that $\delta_j=X_j-Y_j$ satisfies $\delta_{j_0}>\delta_{j_0-1}\ge0$ and $X_j>0$ for $j\ge j_0$. Then $X_j>Y_j$ for all $j\ge j_0$. Indeed $\delta_{j+1}-\delta_j=(T_2-2)\delta_j+(\delta_j-\delta_{j-1})+(T_1-T_2)X_j$, so by induction $\delta_{j+1}>\delta_j>0$ for $j\ge j_0$. By item 3 of Lemma~\ref{lem:mat_for_and:1}, the sequences $(\xi_j)$, $(V^\lambda_j)$, $(W^\lambda_j)$, $(\psi_j)$ are strictly increasing and positive for $j\ge1$.

\emph{Small indices.} If $m=0$ or $n=0$ then $z=\lambda$ and $cd=z^2-1=0$, impossible. By Lemma~\ref{lem:ind_sys_the:1}, $V^{-1}_1=W^{-1}_1$ is the number $z_+$ of the regular extension. If $\lambda=-1$ and $m=1$ or $n=1$, then $z=z_+$, so $d=(z^2-1)/c=d_+(a,b,c)$, contradicting irregularity. Hence $m,n\ge1$, and $m,n\ge2$ when $\lambda=-1$. Put $j_0=1$ if $\lambda=1$ and $j_0=2$ if $\lambda=-1$; then $m,n\ge j_0$.

\emph{The inequality $m>n$.} Here $W^\lambda_1-V^\lambda_1=2c(b-a)(1+\lambda)$ because $t-s=b-a$. If $\lambda=1$, $W^\lambda_1-V^\lambda_1=4c(b-a)>0=W^\lambda_0-V^\lambda_0$. If $\lambda=-1$, $W^\lambda_1=V^\lambda_1$ and $W^\lambda_2-V^\lambda_2=4(b-a)cW^\lambda_1>0$. The comparison principle with $T_1=4bc+2>T_2=4ac+2$ gives $W^\lambda_j>V^\lambda_j$ for $j\ge j_0$, in particular $W^\lambda_n>V^\lambda_n$. If $m\le n$, then $z=V^\lambda_m\le V^\lambda_n<W^\lambda_n=z$, since $(V^\lambda_j)$ is increasing. So $m>n$.

\emph{The inequality $l>m$.} Here $\xi_1-v_2=2a(c+\lambda s-b-r)=2as(1+\lambda)$. If $\lambda=1$ this is positive; if $\lambda=-1$, $\xi_1=v_2$ and $\xi_2-v_4=4a(c-b)v_2>0$. The comparison principle with $T_1=4ac+2>T_2=4ab+2$ gives $\xi_j>v_{2j}$ for $j\ge j_0$, in particular $\xi_m>v_{2m}$. If $l\le m$, then $x=v_{2l}\le v_{2m}<\xi_m=x$. So $l>m$.

\emph{The inequality $l<2n$.} First $T_\alpha>4bc+2$: this is $16r^2(r^2-1)>4bc$, i.e.\ $4ar^2>c$, true as $4ar^2>4b>a+b+2r=c$ (by $a<r<b$, Lemma~\ref{lem:ide_eul_tri}, item 4). Second $u_4>\psi_1$: since $\psi_1\le1+2b(c+t)=1+2b(a+2b+3r)$,
\[
u_4-\psi_1\ge8r^2(r^2-1)+2b\bigl(r(4r^2-5)-a-2b\bigr)>0,
\]
because $r(4r^2-5)=r(4ab-1)\ge2(4b-1)>a+2b$. With $u_0=\psi_0$, the comparison principle with $T_1=T_\alpha>T_2=4bc+2$ and $j_0=1$ gives $u_{4j}>\psi_j$ for $j\ge1$. If $l\ge2n$, then $y=u_{2l}\ge u_{4n}>\psi_n=y$. So $l<2n$.

Next, $n<m<l<2n$ places two distinct integers strictly between $n$ and $2n$, so $n\ge3$, $m\ge n+1\ge4$ and $l\ge m+1\ge5$.

\emph{The bounds for $d$ and $b$.} Since $(V^\lambda_j)$ is increasing, $m\ge2$ and $V^1_1-V^{-1}_1=2(2ac+1)>0$, we have $z=V^\lambda_m>V^\lambda_1\ge V^{-1}_1=z_+$. Hence $d=(z^2-1)/c>(z_+^2-1)/c=d_+(a,b,c)$.
By Theorem~\ref{thm:low_bou_for}, applied to the Diophantine triple $\{a,b,c\}$ (Lemma~\ref{lem:ide_eul_tri}, item 1), $b>4000$.

\end{proof}

The two linear forms come from the closed forms below: each of $x$ and $z$ is a coordinate of two of the three representations, and the closed forms write it in two ways.

\begin{lemma}
Let $(\lambda,l,m,n)$ be an index system of an extension $d$ of an Euler triple $\{a,b,c\}$ with units $\alpha,\beta,\gamma$, and let $x,y,z$ be as in Definition~\ref{def:ind_sys_ext}. Then
\[
2x=\Bigl(1+\sqrt{\tfrac ab}\Bigr)\alpha^{2l}+\Bigl(1-\sqrt{\tfrac ab}\Bigr)\alpha^{-2l}=\Bigl(1+\lambda\sqrt{\tfrac ac}\Bigr)\beta^{2m}+\Bigl(1-\lambda\sqrt{\tfrac ac}\Bigr)\beta^{-2m},
\]
\[
2z=\Bigl(\sqrt{\tfrac ca}+\lambda\Bigr)\beta^{2m}+\Bigl(\lambda-\sqrt{\tfrac ca}\Bigr)\beta^{-2m}=\Bigl(\sqrt{\tfrac cb}+\lambda\Bigr)\gamma^{2n}+\Bigl(\lambda-\sqrt{\tfrac cb}\Bigr)\gamma^{-2n}.
\]
\label{lem:clo_for_ind}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ide_eul_tri}, item 5, $(u\sqrt a+v\sqrt b)\alpha=u_1\sqrt a+v_1\sqrt b$ with $\binom{u_1}{v_1}=\mathbf A\binom uv$ for integers $u,v$; since $\alpha^{-1}=r-\sqrt{ab}$, the same expansion gives $(u\sqrt a-v\sqrt b)\alpha^{-1}=u_1\sqrt a-v_1\sqrt b$. By induction on $k\ge0$, for integers $u_0,v_0$ the identity $(u_0\sqrt a+v_0\sqrt b)\alpha^k=u\sqrt a+v\sqrt b$ implies $(u_0\sqrt a-v_0\sqrt b)\alpha^{-k}=u\sqrt a-v\sqrt b$, the coordinates being unique because $ab$ is not a square. The same holds for $\beta$ with $\sqrt a,\sqrt c$ and $\mathbf B$, and for $\gamma$ with $\sqrt b,\sqrt c$ and $\mathbf C$. So the three displays of Definition~\ref{def:ind_sys_ext} imply
\[
\begin{gathered}y\sqrt a-x\sqrt b=(\sqrt a-\sqrt b)\alpha^{-2l},\qquad z\sqrt a-x\sqrt c=(\lambda\sqrt a-\sqrt c)\beta^{-2m},\\ z\sqrt b-y\sqrt c=(\lambda\sqrt b-\sqrt c)\gamma^{-2n}.\end{gathered}
\]
Subtracting the first two of these identities from the corresponding displays and dividing by $\sqrt b$ and by $\sqrt c$ gives the two expressions of $2x$; adding the last two to the corresponding displays and dividing by $\sqrt a$ and by $\sqrt b$ gives the two expressions of $2z$.

\end{proof}

\begin{definition}
Let $\{a,b,c\}$ be an Euler triple with units $\alpha,\beta,\gamma$ (Definition~\ref{def:eul_tri_its}). For $\lambda\in\{-1,1\}$ put
\[
D_\lambda=\frac{\sqrt{bc}+\sqrt{ac}}{\sqrt{bc}+\lambda\sqrt{ab}},\qquad
E_\lambda=\frac{\sqrt{bc}+\lambda\sqrt{ab}}{\sqrt{ac}+\lambda\sqrt{ab}},\qquad
\kappa_\lambda=\frac{2c(b-a)}{b(\sqrt c+\lambda\sqrt a)^2}.
\]
The \textbf{linear forms} of an index system $(\lambda,l,m,n)$ (Definition~\ref{def:ind_sys_ext}) of an extension of $\{a,b,c\}$ are
\[
\Lambda_x=2l\log\alpha-2m\log\beta+\log D_\lambda,\qquad
\Lambda_z=2m\log\beta-2n\log\gamma+\log E_\lambda,
\]
and the \textbf{gap ratios} of $\{a,b,c\}$ are
\[
R_x=\sqrt{\frac ba}\,\log\alpha,\qquad R_z=\frac{\sqrt{ac}}{b-a}\,\log\beta .
\]
\label{def:lin_for_and:1}
\end{definition}

The numbers $D_\lambda$ and $E_\lambda$ are the ratios of the leading coefficients of the two expressions of $x$ and of $z$ in Lemma~\ref{lem:clo_for_ind}, so that $\Lambda_x$ and $\Lambda_z$ are the logarithms of the ratios of the leading terms. The number $\kappa_\lambda$ is the constant of the bound $\Lambda_z<\kappa_\lambda\beta^{-4m}$ of Lemma~\ref{lem:ind_ine_and:3}, item 5, which is the form in which the reduction of Appendix~\ref{sec:app_reduction} uses $\Lambda_z$; the gap ratios are the factors of the gap inequalities, item 3 there. The two comparisons are one argument, which we prove once, for two abstract expressions.

\begin{lemma}
Let $\mu_1>\mu_2>0$, $\nu_1$ and $\nu_2$ be real numbers with $\nu_1<\mu_2$ and $\mu_1+\nu_1=\mu_2+\nu_2$, and put $e_i=\mu_i\nu_i$ for $i=1,2$. Let $u_1\ge1$ and $u_2>1$ be real numbers with
\[
\mu_1u_1+\nu_1u_1^{-1}=\mu_2u_2+\nu_2u_2^{-1},
\]
and put $X_i=\mu_iu_i$. Then $e_1<e_2$ and $X_2^2>e_2$, and:
\begin{enumerate}
\item $u_1<u_2$ and $X_1>X_2$, that is, $0<\log(X_1/X_2)<\log(\mu_1/\mu_2)$;
\item $\log(X_1/X_2)<\dfrac{e_2-e_1}{X_2^2-e_2}$;
\item if $e_2\le0$ and $2(e_2-e_1)\le X_1^2$, then $\log(X_1/X_2)<\dfrac{2(e_2-e_1)}{X_1^2}$.
\end{enumerate}
\label{lem:com_two_exp:1}
\end{lemma}

\begin{proof}
We compare the two expressions, which agree at $u_1=u_2=1$, in three ways: at equal arguments the first is the larger, which gives the upper side of item 1; at equal leading terms it is the smaller, which gives the lower side; and one exact identity between the leading terms gives the size of $\log(X_1/X_2)$, items 2 and 3.

Put $\sigma=\mu_1+\nu_1=\mu_2+\nu_2$, and, for $i=1,2$, a real number $e$ and real numbers $u,X>0$,
\[
F_i(u)=\mu_iu+\nu_iu^{-1},\qquad h_e(X)=X+eX^{-1}.
\]
Then $F_i(u)=h_{e_i}(\mu_iu)$, because $e_i(\mu_iu)^{-1}=\nu_iu^{-1}$; moreover $F_1(1)=F_2(1)=\sigma$, and the hypothesis reads $F_1(u_1)=F_2(u_2)$, that is, $h_{e_1}(X_1)=h_{e_2}(X_2)$. Since $\mu_1,\mu_2>0$ and $u_1,u_2\ge1$, we have $X_1,X_2>0$.

First, $e_1<e_2$: since $\nu_i=\sigma-\mu_i$, one has $e_i=\sigma\mu_i-\mu_i^2$, so
\[
e_2-e_1=(\mu_1^2-\mu_2^2)-\sigma(\mu_1-\mu_2)=(\mu_1-\mu_2)(\mu_1+\mu_2-\sigma)=(\mu_1-\mu_2)(\mu_2-\nu_1),
\]
and both factors are positive, as $\mu_1>\mu_2$ and $\nu_1<\mu_2$.

To see that $u_1<u_2$, note that, since $\nu_1-\nu_2=\mu_2-\mu_1$,
\[
F_1(u)-F_2(u)=(\mu_1-\mu_2)(u-u^{-1})>0\qquad(u>1).
\]
For $u\ge1$ one has $\nu_1u^{-2}\le\max\{\nu_1,0\}<\mu_1$, because $\nu_1<\mu_2<\mu_1$; hence $F_1'(u)=\mu_1-\nu_1u^{-2}>0$, and $F_1$ is strictly increasing on $[1,\infty)$. If $u_1\ge u_2$, then, as $u_2>1$, $F_1(u_1)\ge F_1(u_2)>F_2(u_2)$, which contradicts $F_1(u_1)=F_2(u_2)$. So $u_1<u_2$.

To prove $X_2^2>e_2$, suppose that $X_2^2\le e_2$. Then $e_2>0$, so $\nu_2>0$; and $u_2^2\le\nu_2/\mu_2$, because $X_2^2=\mu_2^2u_2^2$ and $e_2=\mu_2\nu_2$. Thus $1<u_2\le(\nu_2/\mu_2)^{1/2}$. For $0<u<(\nu_2/\mu_2)^{1/2}$ one has $F_2'(u)=\mu_2-\nu_2u^{-2}<0$, so $F_2$ is strictly decreasing on $(0,(\nu_2/\mu_2)^{1/2}]$, and $F_2(u_2)<F_2(1)=\sigma$. On the other hand $F_1(u_1)\ge F_1(1)=\sigma$, because $u_1\ge1$ and $F_1$ is increasing on $[1,\infty)$. Hence $F_2(u_2)<F_1(u_1)$, a contradiction.

Next, for $X>0$ one has $h_e'(X)=1-eX^{-2}$. Since $u_1\ge1$ and $\mu_1>\nu_1$, $X_1^2\ge\mu_1^2>\mu_1\nu_1=e_1$; so $h_{e_1}'(X)>0$ for $X\ge X_1$, and $h_{e_1}$ is strictly increasing on $[X_1,\infty)$. If $X_1\le X_2$, then
\[
h_{e_1}(X_1)\le h_{e_1}(X_2)<h_{e_2}(X_2),
\]
the second inequality because $e_1<e_2$ and $X_2>0$; this contradicts $h_{e_1}(X_1)=h_{e_2}(X_2)$. So $X_1>X_2$. Since $\log(X_1/X_2)=\log(\mu_1/\mu_2)+\log(u_1/u_2)$, the inequalities $u_1<u_2$ and $X_1>X_2$ say that $0<\log(X_1/X_2)<\log(\mu_1/\mu_2)$, which is item 1.

Items 2 and 3 rest on an exact identity. The relation $h_{e_1}(X_1)=h_{e_2}(X_2)$ reads $X_1-X_2=e_2X_2^{-1}-e_1X_1^{-1}$. Multiplying by $X_1X_2$ gives $(X_1-X_2)X_1X_2=e_2X_1-e_1X_2$, and subtracting $e_2(X_1-X_2)$ from both sides gives
\[
(X_1-X_2)(X_1X_2-e_2)=(e_2-e_1)X_2 .
\]

\emph{Item 2.} Since $X_1>X_2>0$ and $X_2^2>e_2$, we have $X_1X_2-e_2>X_2^2-e_2>0$. Since $X_1/X_2>1$ and the logarithm lies strictly below its tangent line at $1$, the identity gives
\[
\log\frac{X_1}{X_2}<\frac{X_1-X_2}{X_2}=\frac{e_2-e_1}{X_1X_2-e_2}<\frac{e_2-e_1}{X_2^2-e_2},
\]
the last step because $e_2-e_1>0$.

\emph{Item 3.} Let $e_2\le0$ and $2(e_2-e_1)\le X_1^2$. Since $0<X_2<X_1$ and $e_2\le0$, we have $e_2X_2^{-1}\le e_2X_1^{-1}$, so
\[
X_1-X_2=e_2X_2^{-1}-e_1X_1^{-1}\le(e_2-e_1)X_1^{-1}.
\]
Hence $\delta=1-X_2/X_1$ satisfies $0<\delta\le(e_2-e_1)/X_1^2\le\frac12$. For $0<\delta<1$ one has $-\log(1-\delta)=\sum_{k\ge1}\delta^k/k<\sum_{k\ge1}\delta^k=\delta/(1-\delta)$, and $\delta/(1-\delta)\le2\delta$ because $\delta\le\frac12$. Therefore
\[
\log\frac{X_1}{X_2}=-\log(1-\delta)<\frac{\delta}{1-\delta}\le2\delta\le\frac{2(e_2-e_1)}{X_1^2}.
\]

\end{proof}

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with the linear forms, the gap ratios and the numbers $D_\lambda,E_\lambda,\kappa_\lambda$ of Definition~\ref{def:lin_for_and:1}. Then:
\begin{enumerate}
\item $l\log\alpha<m\log\beta<n\log\gamma$;
\item $\sqrt{a/c}<\log(\beta/\alpha)<\sqrt{a/b}$, $\ \dfrac{b-a}{\sqrt{bc}}<\log(\gamma/\beta)<\dfrac{b-a}{\sqrt{ac}}$, and $\log(\gamma/\alpha)<\sqrt{b/a}$;
\item $m>(l-m)R_x$ and $n>(m-n)R_z$;
\item $0<\Lambda_x<\min\{\log D_\lambda,\ 4.01\,\beta^{-4m}\}$;
\item $0<\Lambda_z<\min\{\log E_\lambda,\ \kappa_\lambda\beta^{-4m},\ 2\beta^{-4n}\}$.
\end{enumerate}
\label{lem:ind_ine_and:3}
\end{lemma}

\begin{proof}
Items 1, 4 and 5 compare the two expressions of $x$ and of $z$ given by Lemma~\ref{lem:clo_for_ind}, by Lemma~\ref{lem:com_two_exp:1}; items 2 and 3 are elementary. By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$ and $m\ge4$. By items 1 and 4 of Lemma~\ref{lem:ide_eul_tri}, $s^2=ac+1$, $t^2=bc+1$ and $c>4a$; so $\sqrt{a/c}<\frac12$, and $\beta=s+\sqrt{ac}>2\sqrt{ac}$.

\emph{The two expressions of $x$.} By Lemma~\ref{lem:clo_for_ind}, $2x=\mu_1u_1+\nu_1u_1^{-1}=\mu_2u_2+\nu_2u_2^{-1}$ with
\[
(\mu_1,\nu_1,u_1)=\bigl(1+\sqrt{a/b},\,1-\sqrt{a/b},\,\alpha^{2l}\bigr),\qquad(\mu_2,\nu_2,u_2)=\bigl(1+\lambda\sqrt{a/c},\,1-\lambda\sqrt{a/c},\,\beta^{2m}\bigr).
\]
The hypotheses of Lemma~\ref{lem:com_two_exp:1} hold: $\mu_1+\nu_1=\mu_2+\nu_2=2$; $\mu_1>\mu_2\ge1-\sqrt{a/c}>\frac12$ and $\nu_1<\mu_2$, because $\sqrt{a/c}<\sqrt{a/b}$; and $u_1\ge1$, $u_2>1$. Dividing the numerator and the denominator of $D_\lambda$ by $\sqrt{bc}$ gives $\mu_1/\mu_2=D_\lambda$, so $\log(\mu_1u_1/(\mu_2u_2))=\Lambda_x$. Item 1 of Lemma~\ref{lem:com_two_exp:1} gives $\alpha^{2l}<\beta^{2m}$ and $0<\Lambda_x<\log D_\lambda$. Here $e_1=1-a/b$ and $e_2=1-a/c$, so $0<e_2-e_1<1$ and $e_2<1$; with $\mu_2u_2>\frac12\beta^{2m}$, item 2 gives
\[
\Lambda_x<\frac1{\frac14\beta^{4m}-1}=\frac4{\beta^{4m}-4}<4.01\,\beta^{-4m},
\]
the last inequality because $\beta^{4m}\ge\beta^{16}>(4ac)^8>1604$.

\emph{The two expressions of $z$.} By Lemma~\ref{lem:clo_for_ind}, $2z=\mu_1u_1+\nu_1u_1^{-1}=\mu_2u_2+\nu_2u_2^{-1}$ with
\[
(\mu_1,\nu_1,u_1)=\bigl(\sqrt{c/a}+\lambda,\,\lambda-\sqrt{c/a},\,\beta^{2m}\bigr),\qquad(\mu_2,\nu_2,u_2)=\bigl(\sqrt{c/b}+\lambda,\,\lambda-\sqrt{c/b},\,\gamma^{2n}\bigr).
\]
The hypotheses hold: $\mu_1+\nu_1=\mu_2+\nu_2=2\lambda$; $\mu_1>\mu_2>0$ and $\nu_1<0<\mu_2$, because $a<b<c$; and $u_1,u_2>1$. Here $\mu_1/\mu_2=E_\lambda$,  so $\log(\mu_1u_1/(\mu_2u_2))=\Lambda_z$, and item 1 gives $\beta^{2m}<\gamma^{2n}$ and $0<\Lambda_z<\log E_\lambda$. Here $e_1=1-c/a$ and $e_2=1-c/b<0$, so $e_2-e_1=c(b-a)/(ab)$ and $2(e_2-e_1)/(\mu_1u_1)^2=\kappa_\lambda\beta^{-4m}$. Since $\sqrt c+\lambda\sqrt a\ge\sqrt c-\sqrt a>\frac12\sqrt c$, we have $\kappa_\lambda<8(b-a)/b<8$, while $\beta^4>16a^2c^2\ge16$; so $\kappa_\lambda\beta^{-4m}<1$, and item 3 gives $\Lambda_z<\kappa_\lambda\beta^{-4m}$. Finally $m\ge n+1$ gives $\kappa_\lambda\beta^{-4m}<8\beta^{-4}\beta^{-4n}<2\beta^{-4n}$.

The two comparisons give $\alpha^{2l}<\beta^{2m}<\gamma^{2n}$, which is item 1, and items 4 and 5.

Item 2 follows from one mean-value step. As $\alpha=r+\sqrt{r^2-1}$, $\beta=s+\sqrt{s^2-1}$ and $\gamma=t+\sqrt{t^2-1}$, one has $\log\alpha=f(r)$, $\log\beta=f(s)$, $\log\gamma=f(t)$ for $f(u)=\log(u+\sqrt{u^2-1})$, whose derivative $(u^2-1)^{-1/2}$ is strictly decreasing on $(1,\infty)$. By the mean value theorem on $[r,s]$, $[s,t]$ and $[r,t]$, where $s-r=a$, $t-s=b-a$ and $t-r=b$,
\[
\frac a{\sqrt{s^2-1}}<\log\frac\beta\alpha<\frac a{\sqrt{r^2-1}},\qquad \frac{b-a}{\sqrt{t^2-1}}<\log\frac\gamma\beta<\frac{b-a}{\sqrt{s^2-1}},\qquad \log\frac\gamma\alpha<\frac b{\sqrt{r^2-1}},
\]
and $\sqrt{r^2-1}=\sqrt{ab}$, $\sqrt{s^2-1}=\sqrt{ac}$, $\sqrt{t^2-1}=\sqrt{bc}$ give item 2.

Item 3 follows by an argument adapted from Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024}. By items 1 and 2, $(l-m)\log\alpha<m\log(\beta/\alpha)<m\sqrt{a/b}$, which is $m>(l-m)R_x$. Likewise $(m-n)\log\beta<n\log(\gamma/\beta)<n(b-a)/\sqrt{ac}$, which is $n>(m-n)R_z$.
\end{proof}

Items 4 and 5 are the input of every bound by linear forms in logarithms below, in Sections~\ref{sec:close} and~\ref{sec:effective} and in Appendix~\ref{sec:app_reduction}, and item 3, the gap inequalities, is the lower side of the criterion for close units. The lower bound for the index that holds for every irregular extension is the subject of the next section.

\section{A quartic index floor} \label{sec:floor}

The exponent $4$ in the quartic index floor (Theorem~\ref{thm:qua_ind_flo:2}) has a simple source: the index polynomials defined below are quadratic in $l,m,n$, the second-order congruences make the order-two quotients integers, with $0<k_c<H$ (Lemma~\ref{lem:int_and_sig:3}), and each of the two bounds of the section multiplies two quadratic quantities, $k_c$ and $L_3$ in the bracket for $c$ (Lemma~\ref{lem:qua_bra_for:2}), and the index polynomials and $k_c$ in the bound for $a+b$ that the cofactor triples give (Lemma~\ref{lem:cof_ide_and:4}). The bracket also needs the third-order congruence modulo $c$ of Lemma~\ref{lem:thi_ord_con:1}.

Let $\{a,b,c\}$ be an Euler triple with roots $r,s,t$ (Definition~\ref{def:eul_tri_its}), and let $\lambda\in\{-1,1\}$ and $l,m,n$ be integers; when $(\lambda,l,m,n)$ is an index system (Definition~\ref{def:ind_sys_ext}), the quantities below are evaluated at it. The \textbf{index polynomials} are
\[
L_1=l^2-m^2,\qquad L_2=l^2-n^2,\qquad L_3=m^2-n^2,
\]
\[
M_1=2m^2+\lambda m-l,\qquad M_2=2n^2+\lambda n-l,
\]
\[
H_1=m(m+\lambda),\qquad H_2=n(n+\lambda),\qquad H=H_1+H_2,
\]
\[
B_m=2m^2+\lambda(m+n),\qquad B_n=2n^2+\lambda(m+n),
\]
and the \textbf{order-two quotients} are the rational numbers
\[
k_a=\frac{bL_1-rM_1}{a},\qquad k_b=\frac{aL_2-rM_2}{b},\qquad k_c=\frac{aH+rB_n}{c}.
\]

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with the index polynomials and the order-two quotients $k_a,k_b,k_c$. Then:
\begin{enumerate}
\item the index polynomials satisfy
\[
\begin{aligned}
(bl^2+rl)-(cm^2+\lambda sm)&=bL_1-rM_1-aH_1,\\
(al^2+rl)-(cn^2+\lambda tn)&=aL_2-rM_2-bH_2,\\
am^2+\lambda sm-bn^2-\lambda tn&=aH+rB_n-cH_2;
\end{aligned}
\]
\item $k_a,k_b,k_c$ are integers, $k_a<0$, $k_b<0$ and $0<k_c<H$.
\end{enumerate}
\label{lem:int_and_sig:3}
\end{lemma}

\begin{proof}
Item 1 consists of polynomial identities. Integrality comes from comparing, for each of $x$, $y$ and $z$, the second-order congruences of the two Pell equations that contain it; the signs of $k_a$ and $k_b$ come from the index inequalities of Lemma~\ref{lem:ind_ine_and:3}, and the bounds for $k_c$ from the index ordering. Throughout, $c=a+b+2r$, $s=a+r$, $t=b+r$ and $r^2=ab+1$ (Definition~\ref{def:eul_tri_its}), so that $ac+1=s^2$ and $bc+1=t^2$ (item 1 of Lemma~\ref{lem:ide_eul_tri}), and the index polynomials are given by their defining formulas. By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$, so $l\le2n-1\le2m-3$ and $m\le2n-2$.

\emph{Item 1.} Substituting $c=a+b+2r$, $s=a+r$ and $t=b+r$ and expanding the index polynomials, the two sides of each identity become the same polynomial in $a,b,r$, with $\lambda,l,m,n$ as parameters.

\emph{Integrality.} By items 1 and 2 of Lemma~\ref{lem:mat_for_and:1}, $y\sqrt a+x\sqrt b$, $z\sqrt a+x\sqrt c$ and $z\sqrt b+y\sqrt c$ are the terms of index $2l$, $2m$, $2n$ of the orbits of Lemma~\ref{lem:eve_ind_rec} with $(P,Q,S,u_0,v_0)=(a,b,r,1,1)$, $(a,c,s,\lambda,1)$ and $(b,c,t,\lambda,1)$ respectively. Item 2 of Lemma~\ref{lem:eve_ind_rec}, applied to $x$ in the first two orbits, to $y$ in the first and the third, and to $z$ in the last two, gives
\[
x\equiv1+2a(bl^2+rl)\equiv1+2a(cm^2+\lambda sm)\pmod{8a^2},
\]
\[
y\equiv1+2b(al^2+rl)\equiv1+2b(cn^2+\lambda tn)\pmod{8b^2},
\]
\[
z\equiv\lambda+2c(\lambda am^2+sm)\equiv\lambda+2c(\lambda bn^2+tn)\pmod{8c^2}.
\]
Cancelling $2a$, $2b$, $2c$ and multiplying the last congruence by $\lambda$,
\[
4a\mid(bl^2+rl)-(cm^2+\lambda sm),\qquad 4b\mid(al^2+rl)-(cn^2+\lambda tn),\qquad 4c\mid am^2+\lambda sm-bn^2-\lambda tn.
\]
By item 1, these three differences are
\[
bL_1-rM_1-aH_1,\qquad aL_2-rM_2-bH_2,\qquad aH+rB_n-cH_2,
\]
so $a\mid bL_1-rM_1$, $b\mid aL_2-rM_2$ and $c\mid aH+rB_n$, that is, $k_a,k_b,k_c\in\mathbb Z$.

\emph{The signs of $k_a$ and $k_b$.} By Lemma~\ref{lem:ind_ord_for:2}, $b>4000$, so $r^2=ab+1>4000$ and $r\ge64$. Since $\alpha=r+\sqrt{ab}>r$,
\[
\log\alpha>\log64>3 .
\]

By item 3 of Lemma~\ref{lem:ind_ine_and:3}, with the gap ratio $R_x$ of Definition~\ref{def:lin_for_and:1}, $m>(l-m)R_x=(l-m)\sqrt{b/a}\,\log\alpha$, so $(l-m)\log\alpha<m\sqrt{a/b}$; and $l+m<3m$, as $l<2n<2m$. Hence
\[
bL_1=b(l-m)(l+m)<\frac{3\sqrt{ab}}{\log\alpha}\,m^2<rm^2<rM_1,
\]
since $\sqrt{ab}<r$, $\log\alpha>3$ and $M_1\ge2m^2-m-(2m-3)=2m^2-3m+3>m^2$; so $k_a<0$. By items 1 and 2 of Lemma~\ref{lem:ind_ine_and:3}, $l\log\alpha<n\log\gamma<n(\log\alpha+\sqrt{b/a})$, so $(l-n)\log\alpha<n\sqrt{b/a}$; and $l+n<3n$, as $l<2n$. Hence
\[
aL_2=a(l-n)(l+n)<\frac{3\sqrt{ab}}{\log\alpha}\,n^2<rn^2<rM_2,
\]
since $M_2\ge2n^2-n-(2n-1)=2n^2-3n+1>n^2$, as $n\ge3$; so $k_b<0$.

\emph{The bounds for $k_c$.} Clearly $H>0$, and $B_n\ge2n^2-(2n-2)-n=2n^2-3n+2>0$, so $k_c>0$. Since $2H-B_n=B_m=2m^2+\lambda(m+n)>0$, we have $aH+rB_n<(a+2r)H<cH$, so $k_c<H$.

\end{proof}

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with the order-two quotient $k_c$ and the index polynomial $H_2$, and put
\[
A_z=a(m^3-m)(2s+\lambda am)-b(n^3-n)(2t+\lambda bn).
\]
Then $A_z+3\lambda(k_c-H_2)\equiv0\pmod{24c}$.
\label{lem:thi_ord_con:1}
\end{lemma}

\begin{proof}
Following \cite{locbib:HeTogbe2026Finite}, we expand the common term $z$ to third order along each of the two Pell equations that contain it, modulo $16c^3$, and compare. By item 2 of Lemma~\ref{lem:int_and_sig:3}, $k_c$ is an integer. For $q\ge0$ put
\[
f_a(q)=\lambda+2c(\lambda aq^2+sq)+\tfrac23ac^2(q^3-q)(2s+\lambda aq),
\]
an integer since $6\mid q^3-q$, and define $f_b(q)$ in the same way with $(b,t)$ in place of $(a,s)$.

First, the Pell sequences satisfy $V^\lambda_q\equiv f_a(q)$ and $W^\lambda_q\equiv f_b(q)\pmod{16c^3}$ for all $q\ge0$: one has $f_a(0)=\lambda=V^\lambda_0$ and $f_a(1)=\lambda(2ac+1)+2sc=V^\lambda_1$, by item 3 of Lemma~\ref{lem:mat_for_and:1}. Identically in $a,c,s$,
\[
f_a(q+2)-(4ac+2)f_a(q+1)+f_a(q)=-\tfrac83a^2c^3\,q(q+1)(q+2)\bigl(2s+\lambda a(q+1)\bigr)\equiv0\pmod{16c^3},
\]
because $6\mid q(q+1)(q+2)$. By item 3 of Lemma~\ref{lem:mat_for_and:1}, the sequence $(V^\lambda_q)_q$ satisfies $V^\lambda_{q+2}=(4ac+2)V^\lambda_{q+1}-V^\lambda_q$. Induction on $q$ gives $V^\lambda_q\equiv f_a(q)\pmod{16c^3}$. The same argument with $(b,t)$ in place of $(a,s)$ gives $W^\lambda_q\equiv f_b(q)\pmod{16c^3}$.

Now compare the two expansions at the common term. By item 2 of Lemma~\ref{lem:mat_for_and:1}, $z=V^\lambda_m=W^\lambda_n$. By item 1 of Lemma~\ref{lem:int_and_sig:3}, $aH+rB_n-cH_2=am^2+\lambda sm-bn^2-\lambda tn$, and $aH+rB_n=ck_c$; hence $\lambda(am^2-bn^2)+sm-tn=\lambda c(k_c-H_2)$. Therefore
\[
\begin{aligned}0=V^\lambda_m-W^\lambda_n\equiv f_a(m)-f_b(n)&=2c\bigl(\lambda(am^2-bn^2)+sm-tn\bigr)+\tfrac23c^2A_z\\&=\tfrac23c^2\bigl(A_z+3\lambda(k_c-H_2)\bigr)\pmod{16c^3}.\end{aligned}
\]
Since $6$ divides $m^3-m$ and $n^3-n$, $3\mid A_z$, and dividing by $2c^2$ gives $A_z/3+\lambda(k_c-H_2)\equiv0\pmod{8c}$, that is $A_z+3\lambda(k_c-H_2)\equiv0\pmod{24c}$.

\end{proof}

The bracket below is the main step. Its lower end $\Psi(m,n)$ is shown to be positive when $m\le\frac32n$, and the end of its proof shows by two examples that this condition cannot be replaced by $m<2n$; the range $m>\frac32n$ is covered by the bound for $a+b$ that follows it, since $c\le2(a+b)$ (Lemma~\ref{lem:ide_eul_tri}).

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with the index polynomials and the order-two quotient $k_c$. Put
\[
\Psi(u,v)=-u^4+u^2(3v^2+\lambda v+1)+2\lambda uv(2v+\lambda)+v^2(2v^2+3\lambda v+1),\qquad P_z=3k_cL_3+\Psi(m,n).
\]
Then $c\mid P_z$ and
\[
\Psi(m,n)<P_z<\Psi(n,m)<4m^2(m+\lambda)^2.
\]
If moreover $m\le\frac32n$, then $\Psi(m,n)>0$ and $c\le P_z<4m^2(m+\lambda)^2$.
\label{lem:qua_bra_for:2}
\end{lemma}

\begin{proof}
The divisibility comes from the third-order congruence of Lemma~\ref{lem:thi_ord_con:1}, multiplied by $L_3$ and reduced modulo $c$; the bracket from writing $P_z$ as a convex combination of $\Psi(m,n)$ and $\Psi(n,m)$ with weight $k_c/H$. By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$; by item 2 of Lemma~\ref{lem:int_and_sig:3}, $k_c$ is an integer with $0<k_c<H$.

\emph{The divisibility $c\mid P_z$.} Write $b=c-2s+a$ and $t=c-s$, where $s^2=ac+1\equiv1\pmod c$ (item 1 of Lemma~\ref{lem:ide_eul_tri}), and note that $ck_c=aH+rB_n=a(H-B_n)+(a+r)B_n=aL_3+sB_n$. Substituting $b\equiv a-2s$, $t\equiv-s$ and $s^2\equiv1\pmod c$ in $A_z$, with $A_z$ as in Lemma~\ref{lem:thi_ord_con:1}, gives
\[
\begin{gathered}A_z\equiv\lambda a^2L_3(m^2+n^2-1)+2as\,\Theta-4(n^3-n)(1+\lambda n)\pmod c,\\ \Theta=(m^3-m)+(n^3-n)+2\lambda n(n^3-n),\end{gathered}
\]
since $(a-2s)(n^3-n)\bigl(-2s+\lambda(a-2s)n\bigr)\equiv(n^3-n)\bigl(\lambda a^2n-2as-4\lambda asn+4+4\lambda n\bigr)$. Multiplying by $\lambda L_3$ and using $aL_3\equiv-sB_n$ and $s^2\equiv1$: $a^2L_3^2(m^2+n^2-1)\equiv B_n^2(m^2+n^2-1)$, $2\lambda asL_3\Theta\equiv-2\lambda B_n\Theta$, and $-4\lambda L_3(n^3-n)(1+\lambda n)=-4L_3\bigl(\lambda(n^3-n)+n^4-n^2\bigr)$. Together with $3L_3(k_c-H_2)$ this gives
\[
\begin{aligned}\lambda L_3\bigl(A_z+3\lambda(k_c-H_2)\bigr)&\equiv B_n^2(m^2+n^2-1)-2\lambda B_n\Theta-4L_3\bigl(\lambda(n^3-n)+n^4-n^2\bigr)\\&\qquad+3L_3(k_c-H_2)=P_z\pmod c,\end{aligned}
\]
the last equality being an identity of polynomials in $m,n,k_c$ for each $\lambda\in\{-1,1\}$. Since $24c\mid A_z+3\lambda(k_c-H_2)$ by Lemma~\ref{lem:thi_ord_con:1}, $c\mid P_z$.

\emph{The bracket.} Grouping terms by degree and using $\lambda^2=1$,
\[
\begin{aligned}\Psi(n,m)-\Psi(m,n)&=3(m^4-n^4)+3\lambda(m^3+m^2n-mn^2-n^3)\\&=3(m^2-n^2)\bigl(m^2+n^2+\lambda(m+n)\bigr)=3HL_3 .\end{aligned}
\]
Therefore $P_z=\bigl(1-\frac{k_c}H\bigr)\Psi(m,n)+\frac{k_c}H\Psi(n,m)$. Since $0<k_c<H$ and $L_3>0$, $\Psi(m,n)<\Psi(n,m)$ and $\Psi(m,n)<P_z<\Psi(n,m)$. Writing $n=m-e$,
\[
\Psi(n,m)=4m^2(m+\lambda)^2-e\bigl(2m(m+\lambda)(m+2\lambda)+(3m^2-\lambda m-1)e-4me^2+e^3\bigr).
\]
Because $n<m<2n$, we have $1\le e<m/2$, so $4me<2m^2$ and the bracket exceeds $2m(m-1)(m-2)+(m^2-m-1)e>0$, as $m\ge4$. Hence $\Psi(n,m)<4m^2(m+\lambda)^2$.

\emph{The case $m\le\frac32n$.} For real $u\ge n$,
\[
\frac{\partial^2\Psi}{\partial u^2}(u,n)=-12u^2+2(3n^2+\lambda n+1)\le-6n^2+2n+2<0,
\]
so $u\mapsto\Psi(u,n)$ is strictly concave on $[n,\frac32n]$. At the endpoints $\Psi(n,n)=4n^2(n+\lambda)^2>0$ and $16\,\Psi(\frac32n,n)=n^2(59n^2+180\lambda n+100)>0$, the last because $59n^2-180n+100>0$ for $n\ge3$. Hence $\Psi(m,n)>0$ for $n<m\le\frac32n$, and then $P_z>\Psi(m,n)>0$ is a positive multiple of $c$, so $c\le P_z<4m^2(m+\lambda)^2$. For the positivity of $\Psi(m,n)$, the condition $m\le\frac32n$ cannot be replaced by $m<2n$: $\Psi(50,26)=-7344$ for $\lambda=1$ and $\Psi(18,10)=-432$ for $\lambda=-1$.

\end{proof}

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$. Then $a+b\le F_\lambda(m,n)$, where
\[
\begin{aligned}
F_1(m,n)&=4m^2n^2+m^3+m^2n-m^2+mn^2-2m+n^3-n^2,\\
F_{-1}(m,n)&=4m^2n^2-2m^3-2m^2n-2mn^2+2mn+m-2n^3+n.
\end{aligned}
\]
\label{lem:cof_ide_and:4}
\end{lemma}

\begin{proof}
The two \emph{cofactor triples} $(Q_a,Q_b,Q_r)$ and $(Q'_a,Q'_b,Q'_r)$ defined below are cross products of two integer vectors orthogonal to $(a,b,r)$, hence integer multiples of $(a,b,r)$, with positive multipliers $g,g'$; then $a+b\le g'a+gb$, and the identity for $g'a+gb$, with $0<k_c<H$, bounds it by a polynomial of degree $4$ in $m,n$. In terms of the index polynomials and the order-two quotients $k_a,k_b,k_c$, the cofactor triples are given by
\[
Q_a=k_b(B_n-2k_c)+M_2k_c,\qquad Q_b=L_2B_n+M_2H-(2L_2+M_2)k_c,\qquad Q_r=k_b(k_c-H)+L_2k_c,
\]
\[
Q'_a=(2L_1+M_1)k_c-L_1B_n,\qquad Q'_b=M_1(H-k_c)+k_a(2k_c-B_n),\qquad Q'_r=(-k_a)k_c+L_1(H-k_c).
\]
By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$, so $L_1,L_2,L_3,M_1,M_2,H,B_n$ are positive integers; by item 2 of Lemma~\ref{lem:int_and_sig:3}, $k_a,k_b,k_c\in\mathbb Z$ with $k_a<0$, $k_b<0$, $0<k_c<H$. In particular $Q_a,Q_b,Q_r,Q'_a,Q'_b,Q'_r$ are integers.

\emph{The cofactor triples.} They are positive integer multiples of $(a,b,r)$. By the definitions of $k_a,k_b,k_c$ and $c=a+b+2r$, the vector $(a,b,r)$ is orthogonal to each of
\[
\mathbf v_1=(k_a,-L_1,M_1),\qquad \mathbf v_2=(-L_2,k_b,M_2),\qquad \mathbf v_3=(k_c-H,\,k_c,\,2k_c-B_n),
\]
and $(Q_a,Q_b,Q_r)=-(\mathbf v_2\times\mathbf v_3)$, $(Q'_a,Q'_b,Q'_r)=-(\mathbf v_1\times\mathbf v_3)$. Direct expansion using $ak_a=bL_1-rM_1$, $bk_b=aL_2-rM_2$ and $ck_c=aH+rB_n$ gives
\[
bQ_r=rQ_b,\qquad aQ_b=bQ_a,\qquad aQ'_r=rQ'_a,\qquad bQ'_a=aQ'_b.
\]

Since $k_a<0$, $k_b<0$, $0<k_c<H$ and $L_1,L_2>0$, both summands of $Q_r=(-k_b)(H-k_c)+L_2k_c$ and of $Q'_r=(-k_a)k_c+L_1(H-k_c)$ are positive, so $Q_r,Q'_r>0$. As $r^2-ab=1$, $\gcd(a,r)=\gcd(b,r)=1$; hence $r\mid Q_r$ (from $bQ_r=rQ_b$) and $r\mid Q'_r$ (from $aQ'_r=rQ'_a$), and with $g=Q_r/r\ge1$, $g'=Q'_r/r\ge1$ the four identities give $(Q_a,Q_b,Q_r)=g(a,b,r)$ and $(Q'_a,Q'_b,Q'_r)=g'(a,b,r)$.

\emph{An identity for $g'a+gb$.} We have $2L_1+M_1=2l^2-l+\lambda m$ and $2L_2+M_2=2l^2-l+\lambda n$, so $(2L_1+M_1)-(2L_2+M_2)=\lambda(m-n)$, while $L_2-L_1=L_3$. Adding $Q'_a=g'a$ and $Q_b=gb$ cancels $l^2$ and gives
\[
g'a+gb=L_3B_n+M_2H+\lambda(m-n)k_c.
\]

\emph{The bound.} Since $g,g'\ge1$, $a+b\le g'a+gb$. Since $l\ge m+1$, $M_2\le2n^2+\lambda n-m-1$; and $1\le k_c\le H-1$. When $\lambda=1$, using $(m-n)k_c\le(m-n)(H-1)$,
\[
g'a+gb\le L_3B_n+(2n^2-1)H-(m-n)=F_1(m,n).
\]
When $\lambda=-1$, using $-(m-n)k_c<0$ and $M_2\le2n^2-n-m-1$,
\[
g'a+gb<L_3B_n+(2n^2-n-m-1)H=F_{-1}(m,n).
\]

\end{proof}

\begin{thm}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$. Then
\[
c<4m^2(m+\lambda)^2<8m^4 .
\]
\label{thm:qua_ind_flo:2}
\end{thm}

\begin{proof}
The first inequality comes from the quartic bracket of Lemma~\ref{lem:qua_bra_for:2} when $m\le\frac32n$, and from the quartic bound for $a+b$ of Lemma~\ref{lem:cof_ide_and:4} otherwise; the second from $m\ge4$. By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$ and $m\ge4$, so $m\le2n-2$.

If $m\le\frac32n$, then Lemma~\ref{lem:qua_bra_for:2} gives $c\le P_z<4m^2(m+\lambda)^2$.

Suppose now $m>\frac32n$, so $n<\frac23m$. By item 4 of Lemma~\ref{lem:ide_eul_tri}, $c\le2(a+b)$, and by Lemma~\ref{lem:cof_ide_and:4}, $a+b\le F_\lambda(m,n)$.

When $\lambda=1$: $4m^2n^2<\frac{16}9m^4$ and $m^3+m^2n+mn^2+n^3<\bigl(1+\frac23+\frac49+\frac8{27}\bigr)m^3=\frac{65}{27}m^3$, while the remaining terms of $F_1(m,n)$ are negative, so
\[
c\le2F_1(m,n)<\frac{32}9m^4+\frac{130}{27}m^3<4m^4+8m^3<4m^2(m+1)^2 .
\]

When $\lambda=-1$: $-2m^2n+2mn\le0$, $m-2mn^2<0$ and $n-2n^3<0$, so $F_{-1}(m,n)<4m^2n^2-2m^3<\frac{16}9m^4-2m^3$. Moreover $\frac32n<m\le2n-2$ with $n\ge3$ forces $m\ge8$: for $n\le4$ no integer $m$ satisfies $\frac32n<m\le2n-2$, and for $n\ge5$, $m>\frac{15}2$. Hence
\[
4m^2(m-1)^2-c>4m^2(m-1)^2-2\Bigl(\frac{16}9m^4-2m^3\Bigr)=\frac49m^2(m^2-9m+9)>0 .
\]
Here $m^2-9m+9=m(m-9)+9\ge1$, as $m\ge8$. So $c<4m^2(m+\lambda)^2$ in all cases.

Finally, $m\ge4$ gives $m^2-2m-1>0$, that is $(m+1)^2<2m^2$; hence $4m^2(m+\lambda)^2\le4m^2(m+1)^2<8m^4$.
\end{proof}

The next section does not use it: for close units the gap inequalities take its place.

\section{Close Pell units force regularity} \label{sec:close}

Both conditions of the criterion for close Pell units (Theorem~\ref{thm:clo_pel_uni:2}), from which the ratio window Corollary~\ref{cor:rat_win_for:2} follows, rest on one mechanism, applied to two pairs of units. When $b/a$ is large, $\beta/\alpha$ is close to $1$ and $\Lambda_x$ is a linear form in $\log(\beta/\alpha)$ and $\log(\alpha^{2(l-m)}D_\lambda)$; when $b-a$ is small compared with $\sqrt{ac}$, $\gamma/\beta$ is close to $1$ and $\Lambda_z$ is a linear form in $\log(\gamma/\beta)$ and $\log(\beta^{2(m-n)}E_\lambda)$. The mechanism is proved once, for two abstract numbers (Lemma~\ref{lem:clo_uni_adm:1}), and the criterion checks its conditions in the two cases. All the numbers involved lie in the real biquadratic field $\mathcal K=\mathbb Q(\sqrt{ab},\sqrt{ac})$, and their sizes and heights are computed in Lemma~\ref{lem:siz_con_and:1}.

\begin{definition}
For a nonzero algebraic number $\eta$ of degree $\mathcal D=[\mathbb Q(\eta):\mathbb Q]$, let $a_\eta\prod_{j=1}^{\mathcal D}(X-\eta^{(j)})$, with $a_\eta>0$, be its primitive irreducible polynomial over $\mathbb Z$. Its \textbf{absolute logarithmic height} is
\[
\mathrm h(\eta)=\frac1{\mathcal D}\Bigl(\log a_\eta+\sum_{j=1}^{\mathcal D}\log\max\bigl\{1,|\eta^{(j)}|\bigr\}\Bigr).
\]
\label{def:abs_log_hei:2}
\end{definition}

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with $D_\lambda,E_\lambda$ as in Definition~\ref{def:lin_for_and:1}, and put $\mathcal K=\mathbb Q(\sqrt{ab},\sqrt{ac})$. Then:
\begin{enumerate}
\item $\frac12\log c<\log\alpha<\log c-\log2$, $\ \frac12\log c+\log2<\log\beta<\log c$, and $\log\beta-\log\alpha<\log2+4/c$;
\item $\mathcal K$ is a real biquadratic field that contains $\alpha,\beta,\gamma,D_\lambda,E_\lambda$, and for $(e_1,e_2)\in\{-1,1\}^2$ it has an embedding with $\alpha\mapsto\alpha^{e_1}$, $\beta\mapsto\beta^{e_2}$, $\gamma\mapsto\gamma^{e_1e_2}$;
\item for integers $i,j$, $\mathrm h(\beta^i\alpha^j)=\frac12\max(|i|\log\beta,|j|\log\alpha)$, in particular $\mathrm h(\alpha)=\frac12\log\alpha$ and $\mathrm h(\beta/\alpha)=\frac12\log\beta$; and $\mathrm h(\gamma/\beta)=\frac12\log\gamma$; moreover $\beta/\alpha$ and $\gamma/\beta$ have degree $4$ over $\mathbb Q$;
\item $0<\log D_\lambda<\min\{\log4,\ 2\sqrt{a/b}\}$, $\ N_{\mathcal K/\mathbb Q}(D_\lambda)=\bigl(\frac{c(b-a)}{b(c-a)}\bigr)^2\in(0,1)$, and $\mathrm h(D_\lambda)<\log c$;
\item $0<\log E_\lambda<2(b-a)/\sqrt{ac}$, $\ N_{\mathcal K/\mathbb Q}(E_\lambda)=\bigl(\frac{b(c-a)}{a(c-b)}\bigr)^2>1$, and $\mathrm h(E_\lambda)<\log\beta$ if $b\le\frac32a$;
\item The numbers $\alpha$, $\beta/\alpha$ and $D_\lambda$ exceed $1$ and are multiplicatively independent, and so do $\gamma/\beta$ and $\beta^{2(m-n)}E_\lambda$.
\end{enumerate}
\label{lem:siz_con_and:1}
\end{lemma}

\begin{proof}
The size estimates in items 1, 4 and 5 are elementary consequences of the identities of an Euler triple; the norms, heights, degrees and independence statements come from the four embeddings of $\mathcal K$ of item 2, which invert $\alpha$ and $\beta$ independently. We use the identities of Lemma~\ref{lem:ide_eul_tri} throughout: $s=a+r$, $t=b+r$, $s^2=ac+1$, $t^2=bc+1$, $a<r<b$ and $4a<c\le2(a+b)$; as $c=a+b+2r$, these give $2r\le a+b$, $c\ge4r$ and $c<4b$, and $c>4a$ gives $\sqrt a<\frac12\sqrt c$. By Lemma~\ref{lem:ind_ord_for:2}, $n<m$.

\emph{Item 1.} Since $c\ge4r$, $\alpha<2r\le c/2$, so $\log\alpha<\log c-\log2$. Next $\alpha^2=2ab+1+2r\sqrt{ab}$, so $\alpha^2-c=(2ab-a-b)+1+2r(\sqrt{ab}-1)>0$ and $\log\alpha>\frac12\log c$. Since $s^2=ac+1$,
\[
2\sqrt c\le2\sqrt{ac}<\beta<2s=2a+2r=c-(b-a)<c,
\]
so $\frac12\log c+\log2<\log\beta<\log c$. Finally $\alpha=2r-\alpha^{-1}>2r-r^{-1}$ and $s/r=1+a/r<2$, so, as $4r^2=4ab+4>2(a+b)\ge c$,
\[
\log\beta-\log\alpha<\log\frac{2s}{2r-r^{-1}}=\log\frac sr-\log\Bigl(1-\frac1{2r^2}\Bigr)<\log2+\frac1{r^2}<\log2+\frac4c ,
\]
using $-\log(1-x)\le x/(1-x)\le2x$ for $0<x\le\frac12$.

\emph{Item 2.} The integers $ab,ac,bc$ are not squares (Lemma~\ref{lem:ide_eul_tri}, item 5), and $ab\cdot ac=a^2\cdot bc$; hence $\mathcal K$ is a real biquadratic field with the four embeddings $\sigma_{e_1,e_2}\colon\sqrt{ab}\mapsto e_1\sqrt{ab}$, $\sqrt{ac}\mapsto e_2\sqrt{ac}$, and $\sqrt{bc}=\sqrt{ab}\sqrt{ac}/a$ lies in $\mathcal K$ and is sent to $e_1e_2\sqrt{bc}$. The units $\alpha=r+\sqrt{ab}$, $\beta=s+\sqrt{ac}$ and $\gamma=t+\sqrt{bc}$ lie in $\mathcal K$, and $\alpha^{-1}=r-\sqrt{ab}$, $\beta^{-1}=s-\sqrt{ac}$, $\gamma^{-1}=t-\sqrt{bc}$ (Lemma~\ref{lem:ide_eul_tri}, item 5); so $\sigma_{e_1,e_2}$ sends $\alpha\mapsto\alpha^{e_1}$, $\beta\mapsto\beta^{e_2}$ and $\gamma\mapsto\gamma^{e_1e_2}$. The numbers $D_\lambda$ and $E_\lambda$ are quotients of sums of $\pm\sqrt{ab},\pm\sqrt{ac},\sqrt{bc}$, so they lie in $\mathcal K$ as well.

\emph{Item 3.} By item 2, the conjugates of the unit $\beta^i\alpha^j$ are $\exp(\pm i\log\beta\pm j\log\alpha)$ with independent signs, so
\[
4\,\mathrm h(\beta^i\alpha^j)=|i\log\beta+j\log\alpha|+|i\log\beta-j\log\alpha|=2\max(|i|\log\beta,|j|\log\alpha).
\]
 With $\beta>\alpha>1$ (as $s>r$ and $\sqrt{ac}>\sqrt{ab}$) this gives $\mathrm h(\alpha)=\frac12\log\alpha$ and $\mathrm h(\beta/\alpha)=\frac12\log\beta$. Likewise, by item 2 the four conjugates of the unit $\gamma/\beta$ are $(\gamma/\beta)^{\pm1}$ and $(\beta\gamma)^{\pm1}$; as $\gamma>\beta>1$ (because $t>s$ and $\sqrt{bc}>\sqrt{ac}$), $\mathrm h(\gamma/\beta)=\frac14\bigl(\log(\gamma/\beta)+\log(\beta\gamma)\bigr)=\frac12\log\gamma$. For the degrees, the images $\beta^{e_2}\alpha^{-e_1}$ of $\beta/\alpha$ under the four embeddings of item 2 are $\beta/\alpha$, $\alpha\beta$, $(\alpha\beta)^{-1}$, $\alpha/\beta$, which are distinct because $\beta>\alpha>1$; and the images $\gamma^{e_1e_2}\beta^{-e_2}$ of $\gamma/\beta$ are $\gamma/\beta$, $\beta/\gamma$, $(\beta\gamma)^{-1}$, $\beta\gamma$ (for $(e_1,e_2)=(1,1),(1,-1),(-1,1),(-1,-1)$), which are distinct because $\gamma>\beta>1$. So $\beta/\alpha$ and $\gamma/\beta$ have degree $4$.

\emph{Item 4.} Dividing numerator and denominator in Definition~\ref{def:lin_for_and:1} by $\sqrt{bc}$ gives $D_\lambda=(1+\sqrt{a/b})/(1+\lambda\sqrt{a/c})$. Since $c-(\sqrt a+\sqrt b)^2=2(r-\sqrt{ab})>0$, one has $\sqrt{a/c}<\sqrt a/(\sqrt a+\sqrt b)$, i.e.\ $1-\sqrt{a/c}>(1+\sqrt{a/b})^{-1}$. Hence $1<D_\lambda\le D_{-1}<(1+\sqrt{a/b})^2$, where $D_\lambda>1$ because $\sqrt{a/b}>\sqrt{a/c}$. So $0<\log D_\lambda<2\log(1+\sqrt{a/b})$, which is less than $2\sqrt{a/b}$ and than $\log4$. The numerator $N_x=\sqrt{bc}+\sqrt{ac}$ and the denominator $M_x=\sqrt{bc}+\lambda\sqrt{ab}$ of $D_\lambda$ are algebraic integers, and by item 2
\[
\begin{gathered}\sigma_{e_1,e_2}N_x=e_2(e_1\sqrt{bc}+\sqrt{ac}),\quad |\sigma_{e_1,e_2}N_x|=\sqrt{bc}+e_1\sqrt{ac},\\ \sigma_{e_1,e_2}M_x=e_1(e_2\sqrt{bc}+\lambda\sqrt{ab}),\quad |\sigma_{e_1,e_2}M_x|=\sqrt{bc}+\lambda e_2\sqrt{ab}.\end{gathered}
\]
The inner factors $e_1\sqrt{bc}+\sqrt{ac}$ and $e_2\sqrt{bc}+\lambda\sqrt{ab}$ have signs $e_1$ and $e_2$, so $\sigma_{e_1,e_2}N_x$ and $\sigma_{e_1,e_2}M_x$ both have sign $e_1e_2$. Hence every conjugate of $D_\lambda$ is positive, $N_{\mathcal K/\mathbb Q}(N_x)=(bc-ac)^2$ and $N_{\mathcal K/\mathbb Q}(M_x)=(bc-ab)^2$, which gives the norm; it lies in $(0,1)$ because $b(c-a)-c(b-a)=a(c-b)>0$. Since $ac>ab$, the four values of $\max(|\sigma_{e_1,e_2}N_x|,|\sigma_{e_1,e_2}M_x|)$ are $\sqrt{bc}+\sqrt{ac}$ (for $e_1=1$, twice), $\sqrt{bc}+\sqrt{ab}$ and $\sqrt{bc}-\sqrt{ab}$ (for $e_1=-1$). By the product formula, $4\,\mathrm h(N_x/M_x)$ is the sum of $\log\max(\|N_x\|,\|M_x\|)$ over the normalized absolute values $\|\cdot\|$ of $\mathcal K$; the finite places contribute at most $0$ because $N_x,M_x$ are algebraic integers, and the four real places give
\[
4\,\mathrm h(D_\lambda)\le2\log(\sqrt{bc}+\sqrt{ac})+\log(bc-ab)=\log\bigl(c(\sqrt a+\sqrt b)^2\bigr)+\log\bigl(b(c-a)\bigr)<4\log c,
\]
using $(\sqrt a+\sqrt b)^2<c$ and $b(c-a)<c^2$.

\emph{Item 5.} Since $\sqrt{bc}>\sqrt{ac}>\sqrt{ab}$, $E_\lambda-1=(\sqrt{bc}-\sqrt{ac})/(\sqrt{ac}+\lambda\sqrt{ab})>0$. Put $u=\sqrt a$, $v=\sqrt b$ and $w=\sqrt c$, so that $u<v$ and $u+v<w<2v$ (as $(\sqrt a+\sqrt b)^2<c<4b$), and $E_\lambda=\frac{v(w+\lambda u)}{u(w+\lambda v)}$. For $\lambda=1$, $E_1<v/u$, so $\log E_1<\frac{v-u}u\le\frac{2(v^2-u^2)}{uw}$, the last step because $w<2v<2(u+v)$. For $\lambda=-1$, using $\log(1+\rho)<\rho$ for $\rho>0$,
\[
\log E_{-1}=\log\frac vu+\log\Bigl(1+\frac{v-u}{w-v}\Bigr)<(v-u)\Bigl(\frac1u+\frac1{w-v}\Bigr)\le\frac{2(v^2-u^2)}{uw},
\]
where the last inequality is equivalent to $w^2-(u+3v)w+2v(u+v)\le0$, that is, to $(w-u-v)(w-2v)\le0$. Since $v^2-u^2=b-a$ and $uw=\sqrt{ac}$, in both cases $0<\log E_\lambda<2(b-a)/\sqrt{ac}$.

The numerator $N_z=\sqrt{bc}+\lambda\sqrt{ab}$ and the denominator $M_z=\sqrt{ac}+\lambda\sqrt{ab}$ of $E_\lambda$ are algebraic integers, and by item 2 $|\sigma_{e_1,e_2}N_z|=\sqrt{bc}+\lambda e_2\sqrt{ab}$ and $|\sigma_{e_1,e_2}M_z|=\sqrt{ac}+\lambda e_1e_2\sqrt{ab}$, both positive. Hence $N_{\mathcal K/\mathbb Q}(N_z)=(bc-ab)^2=b^2(c-a)^2$ and $N_{\mathcal K/\mathbb Q}(M_z)=(ac-ab)^2=a^2(c-b)^2$; since $b(c-a)-a(c-b)=c(b-a)>0$, the norm of $E_\lambda$ exceeds $1$. For $e_1=1$ the larger of $|\sigma_{e_1,e_2}N_z|$ and $|\sigma_{e_1,e_2}M_z|$ is $|\sigma_{e_1,e_2}N_z|$, and the product of its two values ($e_2=\pm1$) is $bc-ab=b(c-a)$; for $e_1=-1$ both are at most $\sqrt{bc}+\sqrt{ab}=\sqrt b(\sqrt c+\sqrt a)$. By the product formula, the finite places contributing at most $0$,
\[
4\,\mathrm h(E_\lambda)\le\log\bigl(b(c-a)\bigr)+\log\bigl(b(\sqrt c+\sqrt a)^2\bigr).
\]
When $b\le\frac32a$, one has $b(c-a)<bc\le\frac32ac$ and, as $(\sqrt c+\sqrt a)^2<\frac94c$, $b(\sqrt c+\sqrt a)^2<\frac94bc\le\frac{27}8ac$; so $4\,\mathrm h(E_\lambda)<\log\bigl(\frac{81}{16}(ac)^2\bigr)<\log\beta^4$, because $\beta=s+\sqrt{ac}>2\sqrt{ac}$. Hence $\mathrm h(E_\lambda)<\log\beta$.

\emph{Item 6.} Here $\alpha>1$, $\beta/\alpha>1$ (as $s>r$ and $\sqrt{ac}>\sqrt{ab}$) and $D_\lambda>1$ (item 4). If $\alpha^{i}(\beta/\alpha)^{j}D_\lambda^{k}=1$ with integers $i,j,k$, taking norms gives $N_{\mathcal K/\mathbb Q}(D_\lambda)^k=1$, as the units $\alpha,\beta$ have norm $1$ by item 2; so $k=0$ by item 4. Then $\beta^j\alpha^{i-j}=1$, and the embedding $\sigma_{1,-1}$ gives $\beta^{-j}\alpha^{i-j}=1$, whence $\beta^{2j}=1$, $j=0$ and $i=0$. Next $\gamma/\beta>1$ because $t>s$ and $\sqrt{bc}>\sqrt{ac}$, and $\beta^{2(m-n)}E_\lambda>1$ because $m>n$ and $E_\lambda>1$ (item 5). If $(\gamma/\beta)^i\bigl(\beta^{2(m-n)}E_\lambda\bigr)^j=1$ with integers $i,j$, taking norms gives $N_{\mathcal K/\mathbb Q}(E_\lambda)^j=1$, as the units $\beta,\gamma$ have norm $1$ by item 2; so $j=0$ by item 5, and then $i=0$ because $\gamma/\beta>1$.
\end{proof}

The bound $\mathrm h(D_\lambda)<\log c$ of item 4 is essentially sharp: for the Euler triples $\{3,5,16\}$ and $\{1,120,143\}$ an exact computation gives $\mathrm h(D_\lambda)\approx0.875\log c$ and $\mathrm h(D_\lambda)\approx0.991\log c$, for both values of $\lambda$. It enters the criterion through the height of $\alpha^{2(l-m)}D_\lambda$ in the case of large $b/a$. The lower bound that we play against the smallness of the forms is Laurent's theorem on linear forms in two logarithms \cite{locbib:Laurent2008}, quoted in the form we use.

\begin{thm}
Let $\eta_1,\eta_2>1$ be real algebraic numbers that are multiplicatively independent, put $\mathcal D=[\mathbb Q(\eta_1,\eta_2):\mathbb Q]$, let $b_1,b_2$ be positive integers, and
\[
\Lambda_L=b_2\log\eta_2-b_1\log\eta_1 .
\]
Let $\rho>1$ and $\frac13\le\mu\le1$ be real, and put $\sigma_L=\frac{1+2\mu-\mu^2}2$ and $\lambda_L=\sigma_L\log\rho$. With the absolute logarithmic height $\mathrm h$, let $A_1,A_2$ be real numbers with
\[
A_i\ge\max\bigl\{1,\ (\rho-1)\log\eta_i+2\mathcal D\,\mathrm h(\eta_i)\bigr\}\quad(i=1,2),\qquad A_1A_2\ge\lambda_L^2,
\]
and let $h_L$ be a real number with
\[
h_L\ge\max\Bigl\{\mathcal D\Bigl(\log\Bigl(\frac{b_1}{A_2}+\frac{b_2}{A_1}\Bigr)+\log\lambda_L+1.75\Bigr)+0.06,\ \lambda_L,\ \frac{\mathcal D\log2}2\Bigr\}.
\]
Put
\[
\mathcal H=\frac{h_L}{\lambda_L}+\frac1{\sigma_L},\qquad \omega_L=2\Bigl(1+\sqrt{1+\frac1{4\mathcal H^2}}\Bigr),\qquad \theta_L=\sqrt{1+\frac1{4\mathcal H^2}}+\frac1{2\mathcal H},
\]
\[
\mathcal C=\frac{\mu}{\lambda_L^3\sigma_L}\Bigl(\frac{\omega_L}6+\frac12\sqrt{\frac{\omega_L^2}9+\frac{8\lambda_L\omega_L^{5/4}\theta_L^{1/4}}{3\sqrt{A_1A_2}\sqrt{\mathcal H}}+\frac43\Bigl(\frac1{A_1}+\frac1{A_2}\Bigr)\frac{\lambda_L\omega_L}{\mathcal H}}\Bigr)^2,\qquad \mathcal C'=\sqrt{\frac{\mathcal C\sigma_L\omega_L\theta_L}{\lambda_L^3\mu}} .
\]
Then
\[
\log|\Lambda_L|\ge-\mathcal C\,(h_L+\log\rho)^2A_1A_2-\sqrt{\omega_L\theta_L}\,(h_L+\log\rho)-\log\bigl(\mathcal C'(h_L+\log\rho)^2A_1A_2\bigr).
\]
\label{thm:lau_low_bou}
\end{thm}

\begin{proof}
This is \cite[Theorem~2, p.~327]{locbib:Laurent2008}, in the case of two real numbers greater than $1$ with their real logarithms; there $\mathcal D=[\mathbb Q(\eta_1,\eta_2):\mathbb Q]/[\mathbb R(\eta_1,\eta_2):\mathbb R]$, which is the degree in this case, and $\lambda_L/\sigma_L=\log\rho$.
\end{proof}

The next lemma is the crux of the section. It concerns two numbers $\eta_1,\eta_2$, the first close to $1$ and the second of height linear in an integer $g$, and it excludes a very small form $\log\eta_2-2k\log\eta_1$ when $k>gT\xi$; its two sets of constants serve the two cases of the criterion.

\begin{lemma}
Let $\eta_1,\eta_2>1$ be real algebraic numbers that are multiplicatively independent, with $[\mathbb Q(\eta_1,\eta_2):\mathbb Q]=4$, and let
\[
(T,\xi_0,h_0,C)=(3355,\ \log6710,\ 2,\ 4.01)\qquad\text{or}\qquad(T,\xi_0,h_0,C)=(3075,\ \log12300,\ 1,\ 2).
\]
There do not exist a real number $\xi>\xi_0$ and integers $g,k\ge1$ such that
\[
\log\eta_1<\frac1T,\qquad \mathrm h(\eta_1)<\frac12\Bigl(\xi+\frac1T\Bigr),\qquad \log\eta_2<2g\xi+\frac2T,\qquad \mathrm h(\eta_2)<(g+h_0)\xi,\qquad k>gT\xi,
\]
and
\[
0<\log\eta_2-2k\log\eta_1<C\,e^{-4k\xi}.
\]
\label{lem:clo_uni_adm:1}
\end{lemma}

\begin{proof}
We play the upper bound $Ce^{-4k\xi}$ of the last condition against Laurent's lower bound (Theorem~\ref{thm:lau_low_bou}). The first four conditions allow Laurent's parameters $A_1$ and $A_2$ of order $\xi$ and $g\xi$, so that the lower bound is roughly exponential in $g\xi^2$ times the square of $\log(k/(g\xi))$, while the upper bound is exponential in $k\xi$; and the condition $k>gT\xi$ makes $k/(g\xi)$ too large for both bounds to hold.

Suppose that $\xi>\xi_0$ and $g,k\ge1$ satisfy all the displayed conditions, and put $\Lambda_L=\log\eta_2-2k\log\eta_1$. We derive a contradiction from Theorem~\ref{thm:lau_low_bou}, applied with $b_1=2k$, $b_2=1$, $\mathcal D=[\mathbb Q(\eta_1,\eta_2):\mathbb Q]=4$, $\rho=37$ and $\mu=\frac{63}{100}$, so that $\sigma_L=\frac{1+2\mu-\mu^2}2=0.93155$ and $\lambda_L=\sigma_L\log37=3.36375\ldots$.

\emph{Parameters.} We fix $A_1,A_2,h_L$ and check the hypotheses of Theorem~\ref{thm:lau_low_bou}. Put $(\chi_1,\chi_2)=(4.0014,\,16.0025)$ in the first case and $(\chi_1,\chi_2)=(4.0015,\,8.0025)$ in the second, and
\[
A_1=\chi_1\xi,\qquad A_2=(80g+\chi_2)\xi .
\]
Laurent's condition with $\rho=37$, $\mathcal D=4$ reads $A_i\ge36\log\eta_i+8\,\mathrm h(\eta_i)$, with the height $\mathrm h$ of Definition~\ref{def:abs_log_hei:2}; and since $\xi>\xi_0$, the first four conditions give
\[
36\log\eta_1+8\,\mathrm h(\eta_1)<4\xi+\frac{40}{T}<\Bigl(4+\frac{40}{T\xi_0}\Bigr)\xi<A_1,
\]
\[
36\log\eta_2+8\,\mathrm h(\eta_2)<(80g+8h_0)\xi+\frac{72}{T}<\Bigl(80g+8h_0+\frac{72}{T\xi_0}\Bigr)\xi<A_2,
\]

and $A_1,A_2>1$, $A_1A_2>320\,\xi_0^2>\lambda_L^2$. Put $\delta_0=1/(\chi_1\xi_0)$, $\ell_*=\log\lambda_L+1.75+\frac14(0.06+\log37)=3.88078\ldots$, and
\[
\begin{gathered}Y=\frac{2k}{(80g+\chi_2)\xi},\qquad \ell_Y=\log(Y+\delta_0)+\ell_*,\\ h_L=4\ell_Y-\log37=4\bigl(\log(Y+\delta_0)+\log\lambda_L+1.75\bigr)+0.06 .\end{gathered}
\]
Since $b_1/A_2+b_2/A_1=Y+1/(\chi_1\xi)<Y+\delta_0$, the number $h_L$ satisfies the first lower bound required of it in Theorem~\ref{thm:lau_low_bou}. Next, the condition $k>gT\xi$, which enters only here, and $80g+\chi_2\le(80+\chi_2)g$ give
\[
\begin{gathered}Y>Y_0:=\frac{2T}{80+\chi_2},\\ \text{that is}\quad Y_0=\frac{6710}{96.0025}=69.89401\ldots\quad\text{or}\quad Y_0=\frac{6150}{88.0025}=69.88437\ldots,\end{gathered}
\]
so $\ell_Y>\ell_{Y_0}>8.12$ and $h_L>28$, which exceeds $\lambda_L$ and $\frac{\mathcal D\log2}2=2\log2$. As $\lambda_L/\sigma_L=\log37$, the quantity $\mathcal H$ of Theorem~\ref{thm:lau_low_bou} is $\mathcal H=(h_L+\log37)/\lambda_L=4\ell_Y/\lambda_L$, and since $\Lambda_L>0$ the theorem gives
\[
\log\Lambda_L\ge-16\,\mathcal C\,\ell_Y^2A_1A_2-4\sqrt{\omega_L\theta_L}\,\ell_Y-\log\bigl(16\,\mathcal C'\ell_Y^2A_1A_2\bigr). \tag{1}
\]

\emph{Constants for the auxiliary functions.} The functions $\omega_L$ and $\theta_L$ of Theorem~\ref{thm:lau_low_bou} decrease as $\mathcal H$ increases, so $\mathcal C$ decreases as $\mathcal H$, $A_1$ or $A_2$ increases, and so does $\mathcal C'$. We have $\mathcal H\ge\mathcal H_0:=4\ell_{Y_0}/\lambda_L$, $A_1\ge A_{1,0}:=\chi_1\xi_0$ and $A_2\ge A_{2,0}:=(80+\chi_2)\xi_0$. Let $\omega_{L,0},\theta_{L,0},\mathcal C_0,\mathcal C'_0$ denote the values of $\omega_L,\theta_L,\mathcal C,\mathcal C'$ at $(\mathcal H_0,A_{1,0},A_{2,0})$; then $\omega_L\theta_L\le\omega_{L,0}\theta_{L,0}$, $\mathcal C\le\mathcal C_0$ and $\mathcal C'\le\mathcal C'_0$.

Next, (1) and the upper bound for $\Lambda_L$ combine into an inequality $Y<\Theta(Y)$. By hypothesis $\log\Lambda_L<\log C-4k\xi$. Combining this with (1) and the three bounds just obtained, and dividing by $2A_2\xi=2\Xi$ with $\Xi=(80g+\chi_2)\xi^2$, we get, since $4k\xi/(2\Xi)=Y$ and $A_1A_2/(2A_2\xi)=\chi_1/2$,
\[
Y<8\chi_1\mathcal C_0\,\ell_Y^2+\frac{2\sqrt{\omega_{L,0}\theta_{L,0}}\,\ell_Y}{\Xi}+\frac{\log\bigl(16\,\mathcal C'_0\ell_Y^2\chi_1\Xi\bigr)+\log C}{2\Xi}.
\]
Put $\Xi_0=(80+\chi_2)\xi_0^2$, so that $\Xi\ge\Xi_0$. The function $u\mapsto\log(Qu)/u$ decreases for $Qu\ge e$, and $Q=16\,\mathcal C'_0\ell_Y^2\chi_1$ satisfies $Q\Xi_0>2\cdot10^6$; moreover $\log C>0$. Hence each of the last two terms is largest at $\Xi=\Xi_0$, and
\[
Y<\Theta(Y):=\psi_2\ell_Y^2+\psi_1\ell_Y+\psi_0\log\ell_Y+\psi_*,
\]
\[
\psi_2=8\chi_1\mathcal C_0,\qquad\psi_1=\frac{2\sqrt{\omega_{L,0}\theta_{L,0}}}{\Xi_0},\qquad\psi_0=\frac1{\Xi_0},\qquad\psi_*=\frac{\log\bigl(16\,C\,\mathcal C'_0A_{1,0}A_{2,0}\bigr)}{2\Xi_0},
\]
where $\ell_Y=\log(Y+\delta_0)+\ell_*$ is now read as a function of the real variable $Y\ge Y_0$.

\emph{Monotonicity.} The function $\Theta(Y)/Y$ is strictly decreasing for $Y\ge Y_0$. The coefficients $\psi_2,\psi_1,\psi_0$ are positive, and $\psi_*>0$ by the evaluation below. Since $d\ell_Y/dY=1/(Y+\delta_0)<1/Y$ and $\ell_Y\ge\ell_{Y_0}>2$,
\[
Y\Theta'(Y)<2\psi_2\ell_Y+\psi_1+\frac{\psi_0}{\ell_Y}\le\psi_2\ell_Y^2+\psi_1\ell_Y+\psi_0\log\ell_Y<\Theta(Y),
\]
because $2\ell_Y\le\ell_Y^2$, $1\le\ell_Y$ and $1/\ell_Y<\log\ell_Y$ for $\ell_Y\ge2$. Hence $\frac{d}{dY}\bigl(\Theta(Y)/Y\bigr)=\bigl(Y\Theta'(Y)-\Theta(Y)\bigr)/Y^2<0$.

It remains to evaluate at $Y_0$. All constants above are explicit, and their values were computed in interval arithmetic with $256$-bit endpoints, every comparison below holding for the full intervals. In the first case $\mathcal H_0=9.66560\ldots$, $\omega_{L,0}=4.00267\ldots$, $\theta_{L,0}=1.05306\ldots$, $\mathcal C_0=0.0329567\ldots$, $\mathcal C'_0=0.0734636\ldots$, $\psi_2=1.054986\ldots$, $\psi_1=5.5089\ldots\cdot10^{-4}$, $\psi_0=1.3416\ldots\cdot10^{-4}$, $\psi_*=7.9515\ldots\cdot10^{-4}$, and
\[
\Theta(Y_0)=69.70554\ldots<69.89401\ldots=Y_0 .
\]
In the second case $\mathcal H_0=9.66541\ldots$, $\omega_{L,0}=4.00267\ldots$, $\theta_{L,0}=1.05306\ldots$, $\mathcal C_0=0.0329086\ldots$, $\mathcal C'_0=0.0734100\ldots$, $\psi_2=1.053472\ldots$, $\psi_1=5.2611\ldots\cdot10^{-4}$, $\psi_0=1.2812\ldots\cdot10^{-4}$, $\psi_*=7.1772\ldots\cdot10^{-4}$, and
\[
\Theta(Y_0)=69.60241\ldots<69.88437\ldots=Y_0 .
\]
In both cases $Q\Xi_0>2\cdot10^6$ at $\ell_Y=\ell_{Y_0}$, which gives it for every larger $\ell_Y$. Since $\Theta(Y)/Y$ decreases, $\Theta(Y)<Y$ for every $Y\ge Y_0$, which contradicts $Y<\Theta(Y)$ at our $Y>Y_0$.

\end{proof}

\begin{thm}
Let $\{a,b,c\}$ be an Euler triple with
\[
b\ge3355^2a\qquad\text{or}\qquad\sqrt{ac}\ge3075\,(b-a).
\]
Then $\{a,b,c\}$ has no irregular extension.
\label{thm:clo_pel_uni:2}
\end{thm}

\begin{proof}
Suppose that $d$ is an irregular extension of $\{a,b,c\}$, and let $(\lambda,l,m,n)$ be its index system (Proposition~\ref{prop:exi_and_uni:1}), with the linear forms $\Lambda_x,\Lambda_z$, the numbers $D_\lambda,E_\lambda$ and the gap ratios $R_x,R_z$ of Definition~\ref{def:lin_for_and:1}. By Lemma~\ref{lem:ind_ord_for:2}, $n<m<l$. In each of the two cases we exhibit numbers $\eta_1,\eta_2,\xi,g,k$ that satisfy all the conditions which Lemma~\ref{lem:clo_uni_adm:1} excludes; the first case uses the linear form $\Lambda_x$, the second the linear form $\Lambda_z$. Throughout, $\mathrm h$ is the height of Definition~\ref{def:abs_log_hei:2}, and we use $\mathrm h(uv)\le\mathrm h(u)+\mathrm h(v)$.

By item 2 of Lemma~\ref{lem:siz_con_and:1}, the numbers $\alpha,\beta,\gamma,D_\lambda,E_\lambda$ lie in the real biquadratic field $\mathcal K=\mathbb Q(\sqrt{ab},\sqrt{ac})$.

\emph{The case $b\ge3355^2a$.} Put
\[
\eta_1=\frac\beta\alpha,\qquad\eta_2=\alpha^{2(l-m)}D_\lambda,\qquad\xi=\log\alpha,\qquad g=l-m\ge1,\qquad k=m,
\]
and $(T,\xi_0,h_0,C)=(3355,\log6710,2,4.01)$. We check the conditions of Lemma~\ref{lem:clo_uni_adm:1}.
\begin{itemize}
\item Since $\sqrt{ab}\ge3355a\ge3355$ and $r>\sqrt{ab}$, we have $\alpha>2\sqrt{ab}\ge6710$, so $\xi>\xi_0$.
\item By Lemma~\ref{lem:siz_con_and:1} (item 6), $\alpha$, $\beta/\alpha$ and $D_\lambda$ exceed $1$ and are multiplicatively independent; hence $\eta_1,\eta_2>1$, and $\eta_1^i\eta_2^j=1$ with integers $i,j$ forces $i=2gj=j=0$, so $\eta_1,\eta_2$ are multiplicatively independent. By Lemma~\ref{lem:siz_con_and:1} (item 3), $\eta_1$ has degree $4$, so $[\mathbb Q(\eta_1,\eta_2):\mathbb Q]=4$ as $\mathbb Q(\eta_1,\eta_2)\subseteq\mathcal K$.
\item By Lemma~\ref{lem:ind_ine_and:3} (item 2), $\log\eta_1<\sqrt{a/b}\le1/T$; by Lemma~\ref{lem:siz_con_and:1} (item 3), $\mathrm h(\eta_1)=\frac12\log\beta=\frac12(\xi+\log\eta_1)<\frac12(\xi+1/T)$.
\item By Lemma~\ref{lem:siz_con_and:1} (item 4), $\log\eta_2=2g\xi+\log D_\lambda<2g\xi+2\sqrt{a/b}\le2g\xi+2/T$. By items 3, 4 and 1 of Lemma~\ref{lem:siz_con_and:1}, $\mathrm h(\eta_2)\le\mathrm h(\alpha^{2g})+\mathrm h(D_\lambda)<g\xi+\log c<(g+2)\xi$, since $\log c<2\log\alpha$.
\item By Lemma~\ref{lem:ind_ine_and:3} (item 3), $k=m>(l-m)R_x=g\sqrt{b/a}\,\xi\ge gT\xi$.
\item $\log\eta_2-2k\log\eta_1=2l\log\alpha-2m\log\beta+\log D_\lambda=\Lambda_x$, and by Lemma~\ref{lem:ind_ine_and:3} (item 4) $0<\Lambda_x<4.01\,\beta^{-4m}<4.01\,e^{-4k\xi}$, as $\beta>\alpha$.
\end{itemize}
This contradicts Lemma~\ref{lem:clo_uni_adm:1}.

\emph{The case $\sqrt{ac}\ge3075(b-a)$.} Put
\[
\eta_1=\frac\gamma\beta,\qquad\eta_2=\beta^{2(m-n)}E_\lambda,\qquad\xi=\log\beta,\qquad g=m-n\ge1,\qquad k=n,
\]
and $(T,\xi_0,h_0,C)=(3075,\log12300,1,2)$. First, $b<\frac32a$: by Lemma~\ref{lem:ide_eul_tri} (item 4), $c\le2(a+b)<4b$, so $\sqrt{ac}<2b$ and $b-a\le\sqrt{ac}/3075<2b/3075$, whence $a>\frac{3073}{3075}b>\frac23b$. We check the conditions of Lemma~\ref{lem:clo_uni_adm:1}.
\begin{itemize}
\item Since $b-a\ge2$ (Lemma~\ref{lem:ide_eul_tri}, item 4) and $s>\sqrt{ac}$, we have $\beta>2\sqrt{ac}\ge6150(b-a)\ge12300$, so $\xi>\xi_0$.
\item By Lemma~\ref{lem:siz_con_and:1} (item 6), $\eta_1,\eta_2>1$ and they are multiplicatively independent. By Lemma~\ref{lem:siz_con_and:1} (item 3), $\eta_1$ has degree $4$, so $[\mathbb Q(\eta_1,\eta_2):\mathbb Q]=4$ as $\mathbb Q(\eta_1,\eta_2)\subseteq\mathcal K$.
\item By Lemma~\ref{lem:ind_ine_and:3} (item 2), $\log\eta_1<(b-a)/\sqrt{ac}\le1/T$; by Lemma~\ref{lem:siz_con_and:1} (item 3), $\mathrm h(\eta_1)=\frac12\log\gamma=\frac12(\xi+\log\eta_1)<\frac12(\xi+1/T)$.
\item By Lemma~\ref{lem:siz_con_and:1} (item 5), $\log\eta_2=2g\xi+\log E_\lambda<2g\xi+2(b-a)/\sqrt{ac}\le2g\xi+2/T$. By items 3 and 5 of Lemma~\ref{lem:siz_con_and:1}, the latter applicable as $b\le\frac32a$, $\mathrm h(\eta_2)\le\mathrm h(\beta^{2g})+\mathrm h(E_\lambda)<g\xi+\xi$.
\item By Lemma~\ref{lem:ind_ine_and:3} (item 3), $k=n>(m-n)R_z=g\frac{\sqrt{ac}}{b-a}\,\xi\ge gT\xi$.
\item $\log\eta_2-2k\log\eta_1=2m\log\beta-2n\log\gamma+\log E_\lambda=\Lambda_z$, and by Lemma~\ref{lem:ind_ine_and:3} (item 5) $0<\Lambda_z<2\beta^{-4n}=2e^{-4k\xi}$.
\end{itemize}
This contradicts Lemma~\ref{lem:clo_uni_adm:1}. Hence $\{a,b,c\}$ has no irregular extension.
\end{proof}

\begin{corollary}
If an Euler triple $\{a,b,c\}$ has an irregular extension, then $1+\frac1{1538}<\frac ba<3355^2$.
\label{cor:rat_win_for:2}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:clo_pel_uni:2}, $b<3355^2a$ and $\sqrt{ac}<3075(b-a)$. By Lemma~\ref{lem:ide_eul_tri} (item 4), $c>4a$, so $\sqrt{ac}>2a$. Hence $2a<3075(b-a)$, that is $b/a>1+\frac2{3075}>1+\frac1{1538}$.
\end{proof}

The heights of Lemma~\ref{lem:siz_con_and:1} and Laurent's theorem are used again in Section~\ref{sec:effective}.

\section{Regularity from pair coordinates} \label{sec:pair}

Written in pair coordinates, an Euler triple falls into the setting of Rickert's simultaneous approximations to square roots \cite{locbib:Rickert1993}; this gives the pair-coordinate criterion (Theorem~\ref{thm:reg_fro_pai:2}). In a pair representation $a=p_1q_1$, $b=p_2q_2$ with $p_1q_2-p_2q_1=\pm2$, the numbers $\sqrt{a/c}$ and $\sqrt{b/c}$, after rescaling, become square roots $\sqrt{1+a_j/N}$ with integer shifts $a_j$ and an integer $N$. The hypergeometric method then gives them an effective simultaneous approximation measure (Theorem~\ref{thm:sim_app_mea:1}), with an exponent below $2$ exactly when $40p_3^2<\omega p_1q_3$, while the common term $z$ of an irregular extension approximates them with exponent $2$. Comparing the two exponents caps the index $m$ (Lemma~\ref{lem:ind_ine_pai:2}); under the hypotheses of the criterion the cap is a multiple of $\log c$, against the floors for $m$ given by the quartic index floor (Theorem~\ref{thm:qua_ind_flo:2}) and, in the first case, by Lemma~\ref{lem:div_and_siz:1}.

The section has three parts: Subsection~\ref{subsec:pair_method} collects the method for general integer shifts, mostly from the literature, Subsection~\ref{subsec:pair_measure} applies it to a pair representation, and Subsection~\ref{subsec:pair_index} bounds the index and proves the criterion. The main steps are Theorem~\ref{thm:sim_app_mea:1} and Lemma~\ref{lem:ind_ine_pai:2}; the rest is the machinery of the method, quoted or adapted from the literature, and bookkeeping in pair coordinates. From the earlier sections the section uses the index system and its common term $z$ (Proposition~\ref{prop:exi_and_uni:1}, Lemma~\ref{lem:clo_for_ind}), the ordering of Lemma~\ref{lem:ind_ord_for:2}, the order-two quotient $k_c$ of Section~\ref{sec:floor}, and the quartic index floor.

\subsection{Rickert's approximants and Bennett's criterion} \label{subsec:pair_method}

We collect the hypergeometric method for distinct integer shifts $a_0,a_1,a_2$; nothing in this subsection involves a Diophantine triple. Rickert's approximants \cite{locbib:Rickert1993} are polynomials $p_{ij}$ of degree at most $k$ whose linear forms $\Lambda_i=\sum_jp_{ij}\vartheta_j$ in the three square roots $\vartheta_j=(1+a_jx)^{1/2}$ are small for small $x$. Their determinant does not vanish, and they are residues of one explicit integrand, which leads to bounds for them (Lemma~\ref{lem:ric_app_res}, after Rickert \cite{locbib:Rickert1993} and Bennett \cite{locbib:Bennett1996Simultaneous}). Their denominators are controlled: the coefficient products are integers divisible by the Cipu--Fujita prime product \cite{locbib:CipuFujita2015Bounds} (Lemma~\ref{lem:div_the_coe:1}), which exceeds $1.6^k/(4.09\cdot10^{13})$ (Lemma~\ref{lem:cip_fuj_low:1}). Bennett's criterion \cite{locbib:Bennett1998} (Lemma~\ref{lem:ben_cri_for:1}) then turns integer approximants with entries of size $P^k$ and linear forms of size $L^{-k}$ into an approximation measure with exponent $1+\log P/\log L$.

\textbf{Rickert's approximants} (\cite{locbib:Rickert1993}, in the normalisation of \cite{locbib:CipuFujitaMignotte2024}). Let the \textbf{shifts} $a_0,a_1,a_2$ be distinct integers, $M=\max_l|a_l|$, and
\[
F(z)=\prod_{l=0}^{2}(z-a_l),\qquad k_{il}=k+\delta_{il}\quad(0\le i,l\le2),
\]
where $k\ge1$ is an integer and $\delta_{il}$ the Kronecker delta. For $0\le i,j\le2$ the \textbf{Rickert polynomial} $p_{ij}(x)=p_{ij}^{(k)}(x)$ is
\[
p_{ij}(x)=\sum_{h_0+h_1+h_2=k_{ij}-1}\binom{k+\frac12}{h_j}\,x^{h_j}(1+a_jx)^{k-h_j}\prod_{l\ne j}\binom{-k_{il}}{h_l}\,(a_j-a_l)^{-(k_{il}+h_l)},
\]
the sum over all non-negative integers $h_0,h_1,h_2$ with $h_0+h_1+h_2=k_{ij}-1$. For a real number $x$ with $|x|M<1$ the \textbf{approximated numbers} are
\[
\vartheta_j=\vartheta_j(x)=(1+a_jx)^{1/2}>0\qquad(j=0,1,2),
\]
and the \textbf{linear forms} are $\Lambda_i(x)=\sum_{j=0}^{2}p_{ij}(x)\vartheta_j(x)$ ($i=0,1,2$). The index $k$ is suppressed when it is fixed. Throughout, $(1+zx)^{1/2}$ denotes the principal branch, analytic in the disc $|z|<1/|x|$.

The \textbf{coefficient products} of order $k$ are the rational numbers
\[
T^{(k)}_{ij}(h)=2^{2k-1}\binom{k+\frac12}{h_j}\prod_{l\ne j}\binom{-k_{il}}{h_l},
\]
for $i,j\in\{0,1,2\}$ and every triple $h=(h_0,h_1,h_2)$ of non-negative integers with $h_0+h_1+h_2=k_{ij}-1$. When all of them are integers, $G_k$ denotes their greatest common divisor.

\begin{lemma}
Let $a_0,a_1,a_2$ be distinct integers, one of them equal to $0$, let $k\ge1$ be an integer, and let $p_{ij}=p^{(k)}_{ij}$ be Rickert's polynomials of order $k$ for these shifts, with $M=\max_l|a_l|$, $F(z)=\prod_{l=0}^{2}(z-a_l)$, the approximated numbers $\vartheta_j$ and the linear forms $\Lambda_i$.
\begin{enumerate}
\item For every real $x$ with $|x|M<1$ and all $0\le i,j\le2$,
\[
p_{ij}(x)\,\vartheta_j(x)=\mathrm{Res}_{z=a_j}\psi_i(z),\qquad \psi_i(z)=\frac{(1+zx)^{k+1/2}}{(z-a_i)\,F(z)^k};
\]
consequently $\Lambda_i(x)=\frac1{2\pi\sqrt{-1}}\oint\psi_i(z)\,dz$ over every counter-clockwise circle $|z|=T$ with $M<T<1/|x|$ (any $T>M$ if $x=0$).
\item For every real $x$,
\[
\det\bigl(p_{ij}(x)\bigr)_{0\le i,j\le2}=C_k\,x^{3k},\qquad C_k=\prod_{v=-1}^{1}\binom{\frac12-vk}{k}\cdot\prod_{l=0}^{2}\prod_{s\ne l}(a_s-a_l)^{-k}\ne0 .
\]
In particular $\det(p_{ij}(x))\ne0$ for every real $x\ne0$.
\end{enumerate}
\label{lem:ric_app_res}
\end{lemma}

\begin{proof}
This is \cite[Sections~2 and~3]{locbib:Bennett1996Simultaneous} with $m=2$ and $\nu=\frac12$. Bennett's $a_u$, $A(z)$, $P_{uv}(x)$ and $I_u(x)$ are our $a_i$, $F(z)$, $p_{ij}(x)$ and $\Lambda_i(x)$, and his condition (2.2) is $|x|M<1$. He assumes throughout that one of the shifts is $0$, and orders them, $a_0<a_1<a_2$; the order is immaterial, as both items are invariant under a simultaneous permutation of the indices and $C_k$ is symmetric in the shifts. His formula (2.4) for $P_{uv}$, which he takes from \cite[Lemma~3.3]{locbib:Rickert1993}, is the defining formula of Rickert's polynomials $p_{ij}$. Item 1 is his identity (2.3) for the integral (2.1), together with his remark at the beginning of Section~3 that $P_{uv}(x)(1+a_vx)^{\nu}$ is the integral (2.1) over a contour enclosing $a_v$ and no other $a_l$. Item 2 is his explicit form of \cite[Lemma~3.4]{locbib:Rickert1993} at the end of Section~2; each factor $\binom{1/2-vk}{k}$ is nonzero because $\frac12-vk$ is not an integer.
\end{proof}

\begin{definition}
For an integer $k\ge1$ the \textbf{Cipu--Fujita prime product} $\mathcal P(k)$ (\cite{locbib:CipuFujita2015Bounds}, proof of Theorem 2.2) is the product of all primes $p$ with
\[
p>\sqrt{2k+1},\qquad \gcd(p,2k)=1,\qquad \Bigl\{\frac{k-1}{p}\Bigr\}>\frac34 ,
\]
where $\{u\}=u-\lfloor u\rfloor$; the empty product is $1$.
\label{def:cip_fuj_pri:1}
\end{definition}

\begin{lemma}
Let $k\ge1$ be an integer, and let $T^{(k)}_{ij}(h)$ be the coefficient products of order $k$. Every $T^{(k)}_{ij}(h)$ is a nonzero integer, so their greatest common divisor $G_k$ is defined, and the Cipu--Fujita prime product $\mathcal P(k)$ divides $G_k$; in particular $G_k\ge\mathcal P(k)$.
\label{lem:div_the_coe:1}
\end{lemma}

\begin{proof}
Cipu and Fujita \cite[proof of Theorem~2.2]{locbib:CipuFujita2015Bounds} derive from \cite[Lemma~4.1]{locbib:Bennett1996Simultaneous} that $\mathcal P(k)$ divides the coefficients of the polynomials $2^{2k-1}\prod_{l\ne j}(a_j-a_l)^{k_{il}+h_l}p_{ij}(x)$; we need the divisibility of each coefficient product, so we give the derivation. Fix $i,j$ and $h$ with $h_0+h_1+h_2=k_{ij}-1$, and let $\{l_1,l_2\}=\{0,1,2\}\setminus\{j\}$. Since $\binom{-v}{e}=(-1)^e\binom{v+e-1}{e}$ for integers $v\ge1$, $e\ge0$,
\[
T^{(k)}_{ij}(h)=\pm\,2^{2k-1}\binom{k+\frac12}{h_j}\binom{k_{il_1}+h_{l_1}-1}{h_{l_1}}\binom{k_{il_2}+h_{l_2}-1}{h_{l_2}} .
\]
As $h_j\le k_{ij}-1\le k$, the factor $2^{2k-1}\binom{k+1/2}{h_j}$ is an integer, by \cite[Section~3, proof of Theorem~3.1]{locbib:CipuFujitaMignotte2024} (see the proof of \cite[Lemma~4.3]{locbib:Rickert1993}), and it is nonzero as $k+\frac12$ is not an integer; the other two factors are positive integers. So $T^{(k)}_{ij}(h)$ is a nonzero integer.

A prime $p$ with $\{(k-1)/p\}>\frac34$ satisfies $p<\frac43(k-1)$: this is clear if $p\le k-1$, and if $p>k-1$ then $\{(k-1)/p\}=(k-1)/p$. So $\mathcal P(k)$ is a finite product of distinct primes. Let $p$ be one of them, and put
\[
\Pi=\binom{k+\frac12}{h_j}\binom{k+h_{l_1}-1}{h_{l_1}}\binom{k+h_{l_2}-1}{h_{l_2}} .
\]
Bennett's Lemma~4.1 \cite{locbib:Bennett1996Simultaneous}, with $(n,s,m)=(2,1,2)$, applies to exactly these primes, since its set of primes $S(1)$ is then the set of Definition~\ref{def:cip_fuj_pri:1}; for $(h_j,h_{l_1},h_{l_2})$, whose sum is $k_{ij}-1\in\{k-1,k\}$, it gives that the $p$-adic order of $\Pi$ is at least $1$. If $i=j$, then $k_{il_1}=k_{il_2}=k$ and $T^{(k)}_{ij}(h)=\pm2^{2k-1}\Pi$. If $i\ne j$, say $i=l_1$, then $k_{il_1}=k+1$, $k_{il_2}=k$ and $T^{(k)}_{ij}(h)=\pm2^{2k-1}\frac{k+h_{l_1}}{k}\,\Pi$, where $p\nmid k$. As $p$ is odd, in both cases the $p$-adic order of the integer $T^{(k)}_{ij}(h)$ is at least that of $\Pi$, hence at least $1$. So every prime factor of the squarefree number $\mathcal P(k)$ divides every coefficient product, and $\mathcal P(k)\mid G_k$.
\end{proof}

\begin{lemma}
For every integer $k\ge1$,
\[
\mathcal P(k)>\frac{1.6^k}{4.09\cdot10^{13}} ,
\]
where $\mathcal P(k)$ is the Cipu--Fujita prime product.
\label{lem:cip_fuj_low:1}
\end{lemma}

\begin{proof}
This is proved in \cite{locbib:CipuFujita2015Bounds}, proof of Theorem 2.2. With $J_l(k)$ the open interval $\bigl((k-1)/l,\,4(k-1)/(4l-1)\bigr)$, display (2.1) there bounds $\mathcal P(k)$ from below by the product of the primes $p\in J_l(k)$ with $\gcd(p,2k)=1$, over $1\le l\le\lfloor(k-1)/\sqrt{2k-1}\rfloor$. Each of these primes lies in $\mathcal P(k)$: $p\in J_l(k)$ means $\{(k-1)/p\}>\frac34$, and $p>\sqrt{2k+1}$ because $p>(k-1)/l\ge\sqrt{2k-1}$, $p^2$ is odd, and $p^2=2k+1$ would give $\{(k-1)/p\}=(p-3)/(2p)<\frac34$. The logarithm of this product is shown there to exceed $0.4706\,k>k\log1.6$ for $k\ge903683$ (explicit prime-number estimates, applied to the intervals with $l\le13$), and to exceed $k\log1.6-31.342$ for $1\le k\le903682$ (computer search; the minimum is attained at $k=607$). Since $e^{31.342}<4.09\cdot10^{13}$, this gives the claim; display (2.2) there states the resulting bound for an integer that is a multiple of $\mathcal P(k)$, but both derivations bound the right side of (2.1), hence $\mathcal P(k)$.

\end{proof}

\begin{lemma}
Let $\theta_1,\theta_2$ be real numbers and $\theta_0=1$. Assume that there are positive real numbers $\ell_*,p_*,L,P$ with $L>1$ such that for every positive integer $k$ there are integers $p_{ijk}$ ($0\le i,j\le2$) with $\det(p_{ijk})_{0\le i,j\le2}\ne0$,
\[
|p_{ijk}|\le p_*P^k\quad(0\le i,j\le2),\qquad\Bigl|\sum_{j=0}^{2}p_{ijk}\theta_j\Bigr|\le \ell_*L^{-k}\quad(0\le i\le2).
\]
Then for all integers $A_0,A_1,A_2$ with $A_0>0$,
\[
\max\Bigl\{\Bigl|\theta_1-\frac{A_1}{A_0}\Bigr|,\Bigl|\theta_2-\frac{A_2}{A_0}\Bigr|\Bigr\}>C\,A_0^{-\tau},\qquad
\tau=1+\frac{\log P}{\log L},\qquad C^{-1}=4p_*P\,\bigl(\max\{1,2\ell_*\}\bigr)^{\tau-1}.
\]
\label{lem:ben_cri_for:1}
\end{lemma}

\begin{proof}
This is \cite[Lemma~3.1]{locbib:Bennett1998}, as stated in \cite[Lemma~3.2]{locbib:CipuFujitaMignotte2024}; the constants $p,l$, the exponent $\lambda$, the numerators $p_1,p_2$ and the denominator $q$ of the sources are written $p_*,\ell_*$, $\tau$, $A_1,A_2$ and $A_0$ here. The statement is invariant under a permutation of the index $j$, since only the set of columns and the linear forms enter; this is used when the columns are indexed by the shifts $a_0,a_1,a_2$ of Rickert's approximants with $a_1=0$, so that the approximated number $\vartheta_1=1$ stands in the middle column.
\end{proof}

\subsection{An approximation measure for a pair representation} \label{subsec:pair_measure}

An Euler triple fits this setting as follows. A pair representation factors the two smaller elements so that the cross products are $p_1q_2=r+\sigma$ and $p_2q_1=r-\sigma$, and the sums $p_3=p_1+p_2$ and $q_3=q_1+q_2$ factor the largest, $c=p_3q_3$; every Euler triple has one of sign $+1$, its canonical quadruple (Lemma~\ref{lem:ide_pai_rep:2}).

\begin{definition}
Let $\{a,b,c\}$ be an Euler triple with root $r$ (Definition~\ref{def:eul_tri_its}). A \textbf{pair representation} of $\{a,b,c\}$ of \textbf{sign} $\sigma\in\{-1,1\}$ is a quadruple $(p_1,q_1,p_2,q_2)$ of positive integers with
\[
a=p_1q_1,\qquad b=p_2q_2,\qquad p_1q_2-p_2q_1=2\sigma .
\]
The \textbf{canonical quadruple} of $\{a,b,c\}$ is the quadruple of rational numbers
\[
p_1=\gcd(a,r+1),\qquad q_1=\frac{a}{p_1},\qquad q_2=\frac{r+1}{p_1},\qquad p_2=\frac{r-1}{q_1}.
\]
The \textbf{pair coordinates} of a pair representation are the vectors
\[
(p_1,q_1),\qquad(p_2,q_2),\qquad(p_3,q_3)=(p_1+p_2,\,q_1+q_2).
\]
\label{def:pai_rep_eul:1}
\end{definition}

\begin{definition}
Let $(p_1,q_1,p_2,q_2)$ be a pair representation of sign $\sigma$ of an Euler triple $\{a,b,c\}$, with $p_3=p_1+p_2$ and $q_3=q_1+q_2$ (Definition~\ref{def:pai_rep_eul:1}). Its \textbf{hypergeometric parameter} and its \textbf{shifts} are
\[
N=\tfrac12\,p_1p_2q_3,\qquad a_0=-\sigma p_2,\qquad a_1=0,\qquad a_2=\sigma p_1,
\]
and its \textbf{rescaled roots} are the positive real numbers
\[
\theta_1=\frac{p_3}{p_1}\sqrt{\frac ac},\qquad \theta_2=\frac{p_3}{p_2}\sqrt{\frac bc}.
\]
\label{def:hyp_dat_pai}
\end{definition}

These data are chosen so that the rescaled roots are numbers that Rickert's approximants approximate. By item 3 of the next lemma, $\theta_1=\sqrt{1+a_0/N}$ and $\theta_2=\sqrt{1+a_2/N}$, while $\sqrt{1+a_1/N}=1$; so $(\theta_1,1,\theta_2)$ are the approximated numbers $\vartheta_0,\vartheta_1,\vartheta_2$ of Section~\ref{subsec:pair_method} at $x=1/N$. The same item gives $2(N+a_j)/\Delta_j=q_1,-q_3,q_2$ for $j=0,1,2$, which is the hypothesis under which Lemma~\ref{lem:int_the_sca:2} makes the scaled approximants integers.

\begin{lemma}

Let $\{a,b,c\}$ be an Euler triple with roots $r,s,t$, and use the notation of Definition~\ref{def:pai_rep_eul:1} and Definition~\ref{def:hyp_dat_pai}.
\begin{enumerate}
\item The canonical quadruple of $\{a,b,c\}$ is a pair representation of sign $+1$. Every pair representation of sign $\sigma$ satisfies
\[
p_1q_2=r+\sigma,\qquad p_2q_1=r-\sigma .
\]
\item For every pair representation of sign $\sigma$,
\[
c=p_3q_3,\qquad s=p_1q_3-\sigma=p_3q_1+\sigma,\qquad t=p_3q_2-\sigma=p_2q_3+\sigma .
\]
\item For every pair representation of sign $\sigma$, the hypergeometric parameter $N$ is a positive integer and
\[
N+a_0=\tfrac12\,p_2p_3q_1,\qquad N+a_1=\tfrac12\,p_1p_2q_3,\qquad N+a_2=\tfrac12\,p_1p_3q_2 ;
\]
moreover, with $\Delta_j=\prod_{l\ne j}(a_j-a_l)$, one has $\Delta_0=p_2p_3$, $\Delta_1=-p_1p_2$, $\Delta_2=p_1p_3$, so that
\[
\frac{2(N+a_0)}{\Delta_0}=q_1,\qquad \frac{2(N+a_1)}{\Delta_1}=-q_3,\qquad \frac{2(N+a_2)}{\Delta_2}=q_2 .
\]
Consequently
\[
\theta_1=\sqrt{1+\frac{a_0}{N}},\qquad \theta_2=\sqrt{1+\frac{a_2}{N}},\qquad \frac ca=\frac{p_3^2}{p_1^2}\cdot\frac{p_1q_3}{p_1q_3-2\sigma}.
\]
\item For every pair representation of sign $\sigma$, $p_1\le p_2$ and $q_1\le q_2$.
\end{enumerate}
\label{lem:ide_pai_rep:2}
\end{lemma}

\begin{proof}
\emph{Item 1.} By Definition~\ref{def:eul_tri_its} and item 4 of Lemma~\ref{lem:ide_eul_tri}, $a\ge1$ and $b\ge3$, so $r^2=ab+1\ge4$ and $r\ge2$. Put $p_1=\gcd(a,r+1)$, $q_1=a/p_1$, $q_2=(r+1)/p_1$; these are positive integers with $\gcd(q_1,q_2)=1$. From $ab=r^2-1=(r-1)(r+1)$ we get $p_1q_1b=(r-1)p_1q_2$, hence $q_1b=(r-1)q_2$, and $\gcd(q_1,q_2)=1$ gives $q_1\mid r-1$. Thus $p_2=(r-1)/q_1$ is a positive integer, $b=(r-1)q_2/q_1=p_2q_2$, and $p_1q_2-p_2q_1=(r+1)-(r-1)=2$. So the canonical quadruple is a pair representation of sign $+1$. Finally let $(p_1,q_1,p_2,q_2)$ have sign $\sigma$ and put $u=p_1q_2$, $v=p_2q_1$. Then $u,v>0$, $uv=ab=r^2-1$ and $u-v=2\sigma$, so $(u+v)^2=(u-v)^2+4uv=4r^2$, $u+v=2r$, and $u=r+\sigma$, $v=r-\sigma$.

\emph{Item 2.} By Definition~\ref{def:eul_tri_its}, $c=a+b+2r$, $s=a+r$ and $t=b+r$. By item 1, $p_3q_3=(p_1+p_2)(q_1+q_2)=a+b+p_1q_2+p_2q_1=a+b+2r=c$, $p_1q_3-\sigma=a+(r+\sigma)-\sigma=s$, $p_3q_1+\sigma=a+(r-\sigma)+\sigma=s$, $p_3q_2-\sigma=(r+\sigma)+b-\sigma=t$ and $p_2q_3+\sigma=(r-\sigma)+b+\sigma=t$.

\emph{Item 3.} The number $N$ is an integer: since $p_1q_2-p_2q_1=2\sigma$ is even, $p_1q_2\equiv p_2q_1\pmod 2$. If $p_1p_2$ is even, $p_1p_2q_3$ is even. If $p_1$ and $p_2$ are both odd, then $q_1\equiv q_2\pmod 2$, so $q_3=q_1+q_2$ is even. In both cases $N=\frac12p_1p_2q_3\in\mathbb Z$, and $N>0$. Using $p_1q_2-2\sigma=p_2q_1$ and $p_2q_1+2\sigma=p_1q_2$ from item 1,
\[
N-\sigma p_2=\tfrac12p_2\,(p_1q_1+p_1q_2-2\sigma)=\tfrac12p_2\,(p_1q_1+p_2q_1)=\tfrac12p_2p_3q_1,
\]
\[
N+\sigma p_1=\tfrac12p_1\,(p_2q_1+p_2q_2+2\sigma)=\tfrac12p_1\,(p_1q_2+p_2q_2)=\tfrac12p_1p_3q_2 .
\]
The shift differences are $a_0-a_1=-\sigma p_2$, $a_0-a_2=-\sigma p_3$, $a_1-a_2=-\sigma p_1$, so $\Delta_0=(-\sigma p_2)(-\sigma p_3)=p_2p_3$, $\Delta_1=(\sigma p_2)(-\sigma p_1)=-p_1p_2$, $\Delta_2=(\sigma p_3)(\sigma p_1)=p_1p_3$, and the three quotients are $q_1$, $-q_3$, $q_2$. Using $a=p_1q_1$, $b=p_2q_2$ and $c=p_3q_3$ (item 2),
\[
\theta_1^2=\frac{p_3^2}{p_1^2}\cdot\frac{p_1q_1}{p_3q_3}=\frac{p_2p_3q_1}{p_1p_2q_3}=\frac{N+a_0}{N},\qquad
\theta_2^2=\frac{p_3^2}{p_2^2}\cdot\frac{p_2q_2}{p_3q_3}=\frac{p_1p_3q_2}{p_1p_2q_3}=\frac{N+a_2}{N},
\]
and $\theta_1,\theta_2>0$, which gives the two square roots. Finally $p_3q_1=p_1q_3-2\sigma$ by item 2, so $c/a=p_3q_3/(p_1q_1)=p_3^2q_3/(p_1(p_1q_3-2\sigma))$.

\emph{Item 4.} From item 1, $\frac{p_1}{p_2}\cdot\frac{q_2}{q_1}=\frac{r+\sigma}{r-\sigma}$ and $\frac{p_1}{p_2}\cdot\frac{q_1}{q_2}=\frac ab$, whence
\[
\frac{p_1^2}{p_2^2}=\frac{a(r+\sigma)}{b(r-\sigma)},\qquad \frac{q_1^2}{q_2^2}=\frac{a(r-\sigma)}{b(r+\sigma)} .
\]
By Lemma~\ref{lem:ide_eul_tri}, item 4, $b-a\ge2$. Now $a(r+1)\le b(r-1)$ is equivalent to $a+b\le r(b-a)$, which holds because both sides are positive and $r^2(b-a)^2-(a+b)^2=(ab+1)(b-a)^2-(a+b)^2=ab\bigl((b-a)^2-4\bigr)\ge0$. Also $a(r-1)<b(r+1)$, as $a<b$. For $\sigma=1$ this gives $p_1\le p_2$ and $q_1<q_2$; for $\sigma=-1$ it gives $p_1<p_2$ and $q_1\le q_2$.

\end{proof}

\begin{lemma}

Let $a_0,a_1,a_2$ be distinct integers, let $k\ge1$, and let $p_{ij}=p^{(k)}_{ij}$ be the Rickert polynomials with shifts $a_0,a_1,a_2$ and $G_k$ the greatest common divisor of the coefficient products of order $k$. Let $N$ be a nonzero rational number with $N+a_j\ne0$ ($j=0,1,2$), put $\Delta_j=\prod_{l\ne j}(a_j-a_l)$ and $\Delta=|(a_0-a_1)(a_0-a_2)(a_1-a_2)|$, and assume that
\[
\frac{2(N+a_j)}{\Delta_j}\in\mathbb Z\qquad(j=0,1,2).
\]
Then for all $i,j\in\{0,1,2\}$,
\[
\hat p_{ij}:=\frac{(8\Delta N)^k}{2\,G_k}\,p_{ij}\!\left(\frac1N\right)\in\mathbb Z .
\]
In particular, if $N$ and $a_0,a_1,a_2$ are the hypergeometric parameter and the shifts of a pair representation of an Euler triple, the hypothesis holds and $\Delta=p_1p_2p_3$, so that
\[
\frac{(8\,p_1p_2p_3N)^k}{2\,G_k}\,p_{ij}\!\left(\frac1N\right)\in\mathbb Z\qquad(k\ge1,\ 0\le i,j\le2).
\]
\label{lem:int_the_sca:2}
\end{lemma}

\begin{proof}

Cipu, Fujita and Mignotte prove this for the shifts of their three-parameter family \cite[Section~3, proof of Theorem~3.1]{locbib:CipuFujitaMignotte2024}; the proof below is theirs, for arbitrary shifts with the stated divisibility. By Lemma~\ref{lem:div_the_coe:1}, the coefficient products $T^{(k)}_{ij}(h)$ are integers, so $G_k$ is defined. Write $Y_j=2(N+a_j)/\Delta_j\in\mathbb Z$.

Consider first a single term. Fix $i$, $j$ and $h=(h_0,h_1,h_2)$ with $h_0+h_1+h_2=k_{ij}-1$, and write $\{l_1,l_2\}=\{0,1,2\}\setminus\{j\}$. Since $(1+a_j/N)^{k-h_j}N^{-h_j}=(N+a_j)^{k-h_j}N^{-k}$ and $\Delta^k=\pm(a_{l_1}-a_{l_2})^k\prod_{l\ne j}(a_j-a_l)^k$,
\[
2^k\Delta^kN^k\cdot\frac{(1+a_j/N)^{k-h_j}N^{-h_j}}{\prod_{l\ne j}(a_j-a_l)^{k_{il}+h_l}}=\pm\,2^k\,(N+a_j)^{k-h_j}\,(a_{l_1}-a_{l_2})^k\prod_{l\ne j}(a_j-a_l)^{\,k-k_{il}-h_l}.
\]
By hypothesis $2(N+a_j)=Y_j\Delta_j=Y_j\prod_{l\ne j}(a_j-a_l)$, so $2^k(N+a_j)^{k-h_j}=2^{h_j}Y_j^{k-h_j}\prod_{l\ne j}(a_j-a_l)^{k-h_j}$, and collecting the exponents of $a_j-a_l$ gives
\[
2^k\Delta^kN^k\cdot\frac{(1+a_j/N)^{k-h_j}N^{-h_j}}{\prod_{l\ne j}(a_j-a_l)^{k_{il}+h_l}}=\pm\,2^{h_j}\,Y_j^{\,k-h_j}\,(a_{l_1}-a_{l_2})^k\prod_{l\ne j}(a_j-a_l)^{\,k-h_j-h_l-\delta_{il}} .
\]

The right side is an integer: since $h_j+h_l=k_{ij}-1-h_{l'}$ for the third index $l'$, we have $k-h_j-h_l-\delta_{il}=k-k_{ij}+1+h_{l'}-\delta_{il}=1-\delta_{ij}-\delta_{il}+h_{l'}\ge0$, because $j\ne l$ so at most one of $\delta_{ij},\delta_{il}$ equals $1$. Also $k-h_j\ge k-(k_{ij}-1)\ge0$. Hence every factor on the right is an integer.

Multiplying the defining formula of the Rickert polynomial $p_{ij}$, evaluated at $x=1/N$, by $2^{3k-1}\Delta^kN^k=2^{2k-1}\cdot2^k\Delta^kN^k$ gives
\[
2^{3k-1}\Delta^kN^k\,p_{ij}(1/N)=\sum_{h}T^{(k)}_{ij}(h)\cdot\Bigl[2^k\Delta^kN^k\frac{(1+a_j/N)^{k-h_j}N^{-h_j}}{\prod_{l\ne j}(a_j-a_l)^{k_{il}+h_l}}\Bigr].
\]
In each summand $T^{(k)}_{ij}(h)$ is an integer divisible by $G_k$, and the bracket is an integer by the first two steps. Hence the sum is an integer divisible by $G_k$, and $\hat p_{ij}=2^{3k-1}\Delta^kN^kp_{ij}(1/N)/G_k\in\mathbb Z$, as $(8\Delta N)^k/2=2^{3k-1}\Delta^kN^k$.

It remains to check the hypothesis for a pair representation. By Lemma~\ref{lem:ide_pai_rep:2}, item 3, $N$ is a positive integer, $\Delta_0=p_2p_3$, $\Delta_1=-p_1p_2$, $\Delta_2=p_1p_3$, and $2(N+a_j)/\Delta_j$ equals $q_1$, $-q_3$, $q_2$ for $j=0,1,2$, which are integers; moreover $N+a_0=\frac12p_2p_3q_1$, $N+a_1=N$ and $N+a_2=\frac12p_1p_3q_2$ are positive, and the shifts $-\sigma p_2,0,\sigma p_1$ are distinct as $p_1,p_2>0$. So the hypothesis holds, and $\Delta=|\Delta_0\Delta_1\Delta_2|^{1/2}=p_1p_2p_3$.

\end{proof}

\begin{lemma}

Let $(p_1,q_1,p_2,q_2)$ be a pair representation of an Euler triple, with hypergeometric parameter $N$, shifts $a_0,a_1,a_2$ and rescaled roots $\theta_1,\theta_2$, and assume $N\ge3p_2$. Put $\mu=p_2/N\le\frac13$, and let $p_{ij}=p^{(k)}_{ij}$, $\vartheta_j$, $\Lambda_i$ be Rickert's approximants for these shifts at $x=1/N$. Then $(\vartheta_0,\vartheta_1,\vartheta_2)=(\theta_1,1,\theta_2)$, and for every integer $k\ge1$ and all $0\le i,j\le2$:
\begin{enumerate}
\item $\displaystyle\Bigl|\Lambda_i\Bigl(\frac1N\Bigr)\Bigr|\le\frac{27}{64}\,(1-\mu)^{-1}\Bigl\{\frac{27}{4}(1-\mu)^2N^3\Bigr\}^{-k}$;
\item $\displaystyle\Bigl|p_{ij}\Bigl(\frac1N\Bigr)\Bigr|\le\Bigl(\frac{1+\frac32\mu}{1-\mu}\Bigr)^{1/2}\Bigl(\frac{4}{p_1^2p_2}\Bigr)^{k}$.
\end{enumerate}
\label{lem:ben_bou_for:3}
\end{lemma}

\begin{proof}
Cipu, Fujita and Mignotte state bounds of this kind \cite[(8) and (9)]{locbib:CipuFujitaMignotte2024}, following Bennett \cite{locbib:Bennett1998}, for the shifts of their three-parameter family; we need them for every pair representation, for both signs and for the shift $a_0$, so we give the proof. Throughout, $x=1/N$, $\sigma$ is the sign of the representation and $M=\max_l|a_l|=p_2$, since $p_1\le p_2$ (Lemma~\ref{lem:ide_pai_rep:2}, item 4); so $xM=\mu<1$. By Lemma~\ref{lem:ide_pai_rep:2}, item 3, $\vartheta_0=(1+a_0/N)^{1/2}=\theta_1$ and $\vartheta_2=(1+a_2/N)^{1/2}=\theta_2$, and $\vartheta_1=1$ as $a_1=0$. Put
\[
\psi_i(z)=(1+zx)^{k+1/2}\,(z-a_i)^{-1}F(z)^{-k},\qquad F(z)=\prod_l(z-a_l),
\]
which is analytic in $|z|<N$ except for poles at $a_0,a_1,a_2$.

By item 1 of Lemma~\ref{lem:ric_app_res}, as $|x|M=\mu<1$, $\Lambda_i(x)=\frac1{2\pi\sqrt{-1}}\oint\psi_i(z)\,dz$ over the counter-clockwise circle $|z|=T$, for any $M<T<N$.

\emph{Item 1.} The integrand $\psi_i$ extends analytically to $\mathbb C\setminus\bigl((-\infty,-N]\cup\{a_0,a_1,a_2\}\bigr)$, with $|\psi_i(z)|=O(|z|^{-2k-1/2})$ at infinity, so the circle of radius $T\to\infty$ contributes nothing and the contour can be collapsed onto the cut: $\oint\psi_i\,dz=\int_{-\infty}^{-N}\bigl(\psi_i^+(z)-\psi_i^-(z)\bigr)dz$, where $\psi_i^\pm$ are the boundary values from the upper and lower half-planes (the small circle around the branch point $-N$ contributes nothing, as $\psi_i$ is bounded there). For $z=-\xi$, $\xi>N$, one has $(1+zx)^{1/2}=\pm\sqrt{-1}\,(\xi/N-1)^{1/2}$ from above and below, so $\psi_i^+(-\xi)-\psi_i^-(-\xi)=2\sqrt{-1}\,(1-\xi/N)^k(\xi/N-1)^{1/2}\bigl/\bigl((-\xi-a_i)F(-\xi)^k\bigr)$. Since $|\xi+a_l|\ge\xi-M$ for all $l$ and $\xi\ge N>M$,
\[
\begin{aligned}
|\Lambda_i(x)|&\le\frac1\pi\int_N^\infty\frac{(\xi/N-1)^{k+1/2}}{(\xi-M)^{3k+1}}\,d\xi
=\frac{N^{-3k}}{\pi}\int_0^\infty\frac{v^{k+1/2}\,dv}{(v+1-\mu)^{3k+1}}\\
&=\frac{N^{-3k}(1-\mu)^{-2k+1/2}}{\pi}\,\mathrm B\Bigl(k+\frac32,\,2k-\frac12\Bigr),
\end{aligned}
\]
by the substitutions $\xi=N(1+v)$, $v=(1-\mu)w$ and $\int_0^\infty w^{u_1-1}(1+w)^{-u_1-u_2}dw=\mathrm B(u_1,u_2)$. We claim $\mathrm B(k+\frac32,2k-\frac12)\le\frac{27\pi}{64}(\frac4{27})^k$ for $k\ge1$. At $k=1$, $\mathrm B(\frac52,\frac32)=\Gamma(\frac52)\Gamma(\frac32)/\Gamma(4)=\frac\pi{16}$, with equality. The ratio of consecutive values is
\[
\frac{\mathrm B(k+\frac52,2k+\frac32)}{\mathrm B(k+\frac32,2k-\frac12)}=\frac{(k+\frac32)(2k+\frac12)(2k-\frac12)}{(3k+3)(3k+2)(3k+1)}<\frac4{27},
\]
because $4(3k+3)(3k+2)(3k+1)-27(k+\frac32)(2k+\frac12)(2k-\frac12)=54k^2+\frac{555}4k+\frac{273}8>0$. Hence, as $(1-\mu)^{3/2}\le1$,
\[
|\Lambda_i(x)|\le\frac{27}{64}(1-\mu)^{-2k-1}\Bigl(\frac{4}{27}\Bigr)^kN^{-3k}=\frac{27}{64}(1-\mu)^{-1}\Bigl\{\frac{27}4(1-\mu)^2N^3\Bigr\}^{-k}.
\]

\emph{Item 2.} Fix $j$ and let $\Gamma_j$ be the circle $|z-a_j|=\rho$, $\rho=p_1/2$. It separates $a_j$ from the other shifts (their distances to $a_j$ are among $p_1,p_2,p_3$, all $\ge2\rho$), and lies in $|z|\le p_2+p_1/2<N$. By item 1 of Lemma~\ref{lem:ric_app_res}, $|p_{ij}(x)|\,\vartheta_j\le\rho\cdot\max_{\Gamma_j}|1+zx|^{k+1/2}\bigl/\bigl(\min_{\Gamma_j}|z-a_i|\cdot\min_{\Gamma_j}|F(z)|^k\bigr)$, and $\min_{\Gamma_j}|z-a_i|\ge\rho$ (equality if $i=j$; otherwise $|z-a_i|\ge|a_j-a_i|-\rho\ge p_1-\rho=\rho$). Also $\max_{\Gamma_j}|1+zx|\le1+(|a_j|+\rho)/N=:\Upsilon_j$. For $Z_j:=\min_{\Gamma_j}|F(z)|$, write $z=a_j+\rho e^{\sqrt{-1}\phi}$; the two factors $|z-a_l|$, $l\ne j$, are $\bigl(X_l^2+\rho^2+2\varepsilon_lX_l\rho\cos\phi\bigr)^{1/2}$ with $X_l=|a_j-a_l|$ and $\varepsilon_l=\operatorname{sgn}(a_j-a_l)$. For $j=0$ and $j=2$ the two signs $\varepsilon_l$ coincide ($a_0$ and $a_2$ are the extreme shifts), so both factors are minimal at the same $\phi$, giving $Z_0=\rho(p_2-\rho)(p_3-\rho)$ and $Z_2=\rho(p_1-\rho)(p_3-\rho)$. For $j=1$ the signs differ and the product of the squared factors is $(p_1^2+\rho^2-2p_1\rho u)(p_2^2+\rho^2+2p_2\rho u)$, $u=\cos\phi\in[-1,1]$, a concave quadratic in $u$, minimal at an endpoint; the values there are $(p_1-\rho)^2(p_2+\rho)^2$ and $(p_1+\rho)^2(p_2-\rho)^2$, and the first is the smaller since $(p_1+\rho)(p_2-\rho)-(p_1-\rho)(p_2+\rho)=2\rho(p_2-p_1)\ge0$. So $Z_1=\rho(p_1-\rho)(p_2+\rho)$. With $\rho=p_1/2$:
\[
Z_1=Z_2=\frac{p_1^2(p_1+2p_2)}{8},\qquad Z_0=\frac{p_1(2p_2-p_1)(2p_2+p_1)}{8},
\]
\[
\Upsilon_1=1+\frac{p_1}{2N},\qquad \Upsilon_2=1+\frac{3p_1}{2N},\qquad \Upsilon_0=1+\frac{2p_2+p_1}{2N}.
\]
Hence $|p_{ij}(x)|\le(\Upsilon_j/\vartheta_j^2)^{1/2}(\Upsilon_j/Z_j)^k$. For $j=1,2$, $\Upsilon_j\le1+\frac{3p_1}{2N}$ and $\Upsilon_j/Z_j\le\frac{8(1+3p_1/(2N))}{p_1^2(p_1+2p_2)}$. For $j=0$ the same bound holds because
\[
\begin{aligned}
\frac{\Upsilon_0}{Z_0}\le\frac{8(1+\frac{3p_1}{2N})}{p_1^2(p_1+2p_2)}&\iff p_1\Bigl(1+\frac{2p_2+p_1}{2N}\Bigr)\le(2p_2-p_1)\Bigl(1+\frac{3p_1}{2N}\Bigr)\\
&\iff-2(p_2-p_1)\Bigl(1+\frac{p_1}N\Bigr)\le0 .
\end{aligned}
\]

The prefactors: $\vartheta_1=1$, $\vartheta_2^2=1+\sigma p_1/N\ge1-p_1/N$, $\vartheta_0^2=1-\sigma p_2/N\ge1-\mu$, so $\Upsilon_j/\vartheta_j^2\le\frac{1+3p_1/(2N)}{1-p_1/N}\le\frac{1+\frac32\mu}{1-\mu}$ for $j=1,2$ (the function $y\mapsto(1+\frac32y)/(1-y)$ is increasing and $p_1/N\le\mu$) and $\Upsilon_0/\vartheta_0^2\le\frac{1+\frac32\mu}{1-\mu}$ since $2p_2+p_1\le3p_2$. Hence
\[
\Bigl|p_{ij}\Bigl(\frac1N\Bigr)\Bigr|\le\Bigl(\frac{1+\frac32\mu}{1-\mu}\Bigr)^{1/2}\Bigl(\frac{8\,(1+\frac{3p_1}{2N})}{p_1^2\,(p_1+2p_2)}\Bigr)^{k}.
\]
Finally $N\ge3p_2$ gives $8(1+\frac{3p_1}{2N})p_2\le4(p_1+2p_2)$, which is equivalent to $\frac{3p_1p_2}{N}\le p_1$; this is item 2.

\end{proof}

The \textbf{measure constant} of the hypergeometric method is $\omega=1.3175$.

The value of $\omega$ is fitted to the hypothesis $p_1q_3\ge168$ of the next theorem. For a pair representation the ratio $\mu=p_2/N$ of Lemma~\ref{lem:ben_bou_for:3} equals $2/(p_1q_3)$, so this hypothesis reads $\mu\le\frac1{84}$. The linear forms of the scaled approximants decay like $L_0^{-k}$ with $L_0=1.35(1-\mu)^2N^2/\Delta$, where $\Delta=p_1p_2p_3$ and $1.35=\frac{27}{20}$ is the factor $\frac{27}4$ of Lemma~\ref{lem:ben_bou_for:3} divided by the factor $8/1.6=5$ that the scaling of Lemma~\ref{lem:int_the_sca:2} leaves after the bound for the prime product. The constant $\omega$ lies just below $1.35(1-\frac1{84})^2=1.3180\ldots$, so for every such representation $L_0$ may be replaced by $\omega N^2/\Delta$, the quantity in the denominator of the exponent $\tau$.

\begin{thm}

Let $(p_1,q_1,p_2,q_2)$ be a pair representation of an Euler triple, with hypergeometric parameter $N$ and rescaled roots $\theta_1,\theta_2$, and assume that $p_1q_3\ge168$. With the measure constant $\omega$, put
\[
\tau=1+\frac{\log\bigl(20\,p_3N/p_1\bigr)}{\log\bigl(\omega N^2/(p_1p_2p_3)\bigr)}=1+\frac{\log\bigl(10\,p_2p_3q_3\bigr)}{\log\bigl(\omega\,p_1p_2q_3^2/(4p_3)\bigr)} .
\]
Then $\tau<2$ if and only if $40\,p_3^2<\omega\,p_1q_3$, and in that case, for all integers $A_0,A_1,A_2$ with $A_0>0$,
\[
\max\Bigl\{\Bigl|\theta_1-\frac{A_1}{A_0}\Bigr|,\Bigl|\theta_2-\frac{A_2}{A_0}\Bigr|\Bigr\}>\Bigl(2.9\cdot10^{28}\,\frac{p_3}{p_1}\,N\Bigr)^{-1}A_0^{-\tau}.
\]
\label{thm:sim_app_mea:1}
\end{thm}

\begin{proof}

We apply Bennett's criterion (Lemma~\ref{lem:ben_cri_for:1}) to Rickert's approximants at $x=1/N$, scaled to integers. Their entries grow at most like $P^k$ and their linear forms decay at least like $L^{-k}$, where $P=20p_3N/p_1$ and $L=\omega N^2/(p_1p_2p_3)$; so the exponent of the measure is $\tau=1+\log P/\log L$. This application follows Cipu, Fujita and Mignotte: the proof is that of \cite[Theorem~3.1]{locbib:CipuFujitaMignotte2024}, with the pair coordinates $(p_1,p_2,p_3)$ and $q_3$ in place of the parameters of the three-parameter family, and their constant $2.8605\cdot10^{28}$ becomes $2.9\cdot10^{28}$ because the prefactor of the bound for $p_{ij}$ in Lemma~\ref{lem:ben_bou_for:3} is taken for both signs of the representation and for the shift $a_0$, on the whole range $p_1q_3\ge168$. We use the shifts $a_0,a_1,a_2$ and Rickert's approximants $p_{ij}=p^{(k)}_{ij}$ at $x=1/N$, whose approximated numbers are $(\vartheta_0,\vartheta_1,\vartheta_2)=(\theta_1,1,\theta_2)$ (Lemma~\ref{lem:ben_bou_for:3}), $\Delta=p_1p_2p_3$ and $\mu=p_2/N=2/(p_1q_3)\le1/84$; in particular $N\ge84p_2\ge3p_2$, so Lemma~\ref{lem:ben_bou_for:3} applies.

By Lemma~\ref{lem:int_the_sca:2}, for every $k\ge1$ the numbers $\hat p_{ij}=\frac{(8\Delta N)^k}{2G_k}p_{ij}(1/N)$ are integers, where $G_k$ is the greatest common divisor of the coefficient products of order $k$. By Lemma~\ref{lem:div_the_coe:1} and Lemma~\ref{lem:cip_fuj_low:1}, $G_k\ge \mathcal P(k)>1.6^k/(4.09\cdot10^{13})$, where $\mathcal P(k)$ is the prime product of Definition~\ref{def:cip_fuj_pri:1}; hence
\[
\frac{(8\Delta N)^k}{2G_k}\le\frac{4.09\cdot10^{13}}{2}\Bigl(\frac{8\Delta N}{1.6}\Bigr)^k=2.045\cdot10^{13}\,(5\Delta N)^k .
\]
The matrix $(p_{ij}(1/N))_{i,j}$ is nonsingular by item 2 of Lemma~\ref{lem:ric_app_res}, since $1/N\ne0$; hence $\det(\hat p_{ij})=\bigl((8\Delta N)^k/(2G_k)\bigr)^3\det(p_{ij}(1/N))\ne0$.

These integers $p_{ijk}=\hat p_{ij}$ satisfy the two bounds of Lemma~\ref{lem:ben_cri_for:1}. By Lemma~\ref{lem:ben_bou_for:3}, item 2,
\[
|\hat p_{ij}|\le2.045\cdot10^{13}\Bigl(\frac{1+\frac32\mu}{1-\mu}\Bigr)^{1/2}\Bigl(5\Delta N\cdot\frac{4}{p_1^2p_2}\Bigr)^k=p_*\,P^k,\qquad P=\frac{20p_3N}{p_1},
\]
with $p_*=2.045\cdot10^{13}\bigl((1+\frac32\mu)/(1-\mu)\bigr)^{1/2}\le2.045\cdot10^{13}\cdot(85.5/83)^{1/2}<2.0756\cdot10^{13}$. By Lemma~\ref{lem:ben_bou_for:3}, item 1,
\[
\Bigl|\sum_{j}\hat p_{ij}\vartheta_j\Bigr|\le2.045\cdot10^{13}\cdot\frac{27}{64}(1-\mu)^{-1}\Bigl(\frac{5\Delta N\cdot4}{27(1-\mu)^2N^3}\Bigr)^k=\ell_*\,L_0^{-k},\qquad L_0=\frac{1.35\,(1-\mu)^2N^2}{\Delta},
\]
with $\ell_*=2.045\cdot10^{13}\cdot\frac{27}{64}\cdot(1-\mu)^{-1}\le2.045\cdot10^{13}\cdot\frac{27}{64}\cdot\frac{84}{83}<8.7313\cdot10^{12}$. The hypotheses of Lemma~\ref{lem:ben_cri_for:1} hold a fortiori with $p_*,\ell_*$ replaced by the upper bounds $2.0756\cdot10^{13}$ and $8.7313\cdot10^{12}$, which we use from now on. Since $1.35(1-\frac1{84})^2>1.31804>\omega$, we have $L_0\ge L=\omega N^2/\Delta$, so the bound holds with $L$ in place of $L_0$. In pair coordinates $N^2/\Delta=p_1p_2q_3^2/(4p_3)$ and $p_3N/p_1=p_2p_3q_3/2$, which gives the second expression of $\tau$. Moreover $L=\omega p_1p_2q_3^2/(4p_3)\ge\omega\cdot168\cdot q_3\cdot\frac{p_2}{4p_3}\ge21\omega q_3>1$, using $p_1q_3\ge168$ and $p_2\ge p_3/2$ (as $p_1\le p_2$ by Lemma~\ref{lem:ide_pai_rep:2}, item 4); and $P>1$. Hence $\tau=1+\log P/\log L>1$, and the decisive comparison is that of $P$ with $L$: $\tau<2$ if and only if $P<L$, that is $20p_3N/p_1<\omega N^2/(p_1p_2p_3)$, that is $20p_2p_3^2<\omega N=\frac12\omega p_1p_2q_3$, that is $40p_3^2<\omega p_1q_3$.

Finally, Lemma~\ref{lem:ben_cri_for:1}, applied with the columns indexed by the shifts as explained there, gives, for all integers $A_0,A_1,A_2$ with $A_0>0$, $\max_i|\theta_i-A_i/A_0|>CA_0^{-\tau}$ with $C^{-1}=4p_*P(\max\{1,2\ell_*\})^{\tau-1}=4p_*P(2\ell_*)^{\tau-1}$. If $\tau<2$, then $1<\tau<2$ gives $(2\ell_*)^{\tau-1}<2\ell_*$ and
\[
C^{-1}<8\,p_*\,\ell_*\,P\le8\cdot2.0756\cdot10^{13}\cdot8.7313\cdot10^{12}\cdot20\,\frac{p_3}{p_1}N<2.9\cdot10^{28}\,\frac{p_3}{p_1}N .
\]
The numerical constants of this proof are certified in interval arithmetic with $256$-bit precision.

\end{proof}

\subsection{The index in pair coordinates} \label{subsec:pair_index}

We return to an irregular extension $d$ with index system $(\lambda,l,m,n)$. The next two lemmas, both after Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024}, are the inputs of the index inequality Lemma~\ref{lem:ind_ine_pai:2}: the approximation of the rescaled roots by the common term $z$ (Lemma~\ref{lem:pel_app_the:2}), and the growth of $z$ with $m$ (Lemma~\ref{lem:gro_the_com:3}). Lemma~\ref{lem:div_and_siz:1} adds a lower bound for $m$ that is special to pair coordinates; it is used in the first case of Theorem~\ref{thm:reg_fro_pai:2}.

\begin{lemma}

Let $(p_1,q_1,p_2,q_2)$ be a pair representation of an Euler triple $\{a,b,c\}$, with rescaled roots $\theta_1,\theta_2$. Let $x,y,z$ be positive integers with
\[
az^2-cx^2=a-c,\qquad bz^2-cy^2=b-c.
\]
Then
\[
\max\Bigl\{\Bigl|\theta_1-\frac{p_3x}{p_1z}\Bigr|,\Bigl|\theta_2-\frac{p_3y}{p_2z}\Bigr|\Bigr\}<\frac{p_3\sqrt c}{2p_1\sqrt a}\,z^{-2}.
\]
\label{lem:pel_app_the:2}
\end{lemma}

\begin{proof}
This is a lemma of Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024} in pair coordinates, and the proof is that of the source. By Definition~\ref{def:hyp_dat_pai}, $\theta_1=\frac{p_3}{p_1}\sqrt{a/c}$ and $\theta_2=\frac{p_3}{p_2}\sqrt{b/c}$. Since $cx^2-az^2=c-a>0$, we have $x\sqrt c>z\sqrt a$, hence
\[
\Bigl|\theta_1-\frac{p_3x}{p_1z}\Bigr|=\frac{p_3}{p_1z\sqrt c}\,\bigl|z\sqrt a-x\sqrt c\bigr|=\frac{p_3}{p_1z\sqrt c}\cdot\frac{c-a}{z\sqrt a+x\sqrt c}<\frac{p_3}{p_1z\sqrt c}\cdot\frac{c}{2z\sqrt a}=\frac{p_3\sqrt c}{2p_1\sqrt a}\,z^{-2}.
\]
In the same way, $y\sqrt c>z\sqrt b$ and
\[
\Bigl|\theta_2-\frac{p_3y}{p_2z}\Bigr|=\frac{p_3}{p_2z\sqrt c}\cdot\frac{c-b}{z\sqrt b+y\sqrt c}<\frac{p_3\sqrt c}{2p_2\sqrt b}\,z^{-2}\le\frac{p_3\sqrt c}{2p_1\sqrt a}\,z^{-2},
\]
because $p_2\ge p_1$ (Lemma~\ref{lem:ide_pai_rep:2}, item 4) and $b>a$.
\end{proof}

\begin{lemma}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$. Then
\[
2z>\beta^{2m}>(4ac)^m .
\]
\label{lem:gro_the_com:3}
\end{lemma}

\begin{proof}
The argument is that of Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024}, without the factor $0.9999$ and without a lower bound on $c$. Here $z$ is the positive integer with $cd+1=z^2$ and $\beta=s+\sqrt{ac}$ (Definition~\ref{def:ind_sys_ext}, Definition~\ref{def:eul_tri_its}).

By Lemma~\ref{lem:clo_for_ind}, multiplied by $\sqrt a$, and since $\lambda\ge-1$,
\[
2z\sqrt a=(\sqrt c+\lambda\sqrt a)\,\beta^{2m}+(\lambda\sqrt a-\sqrt c)\,\beta^{-2m}\ \ge\ (\sqrt c-\sqrt a)\,\beta^{2m}-(\sqrt c+\sqrt a)\,\beta^{-2m}.
\]

It remains to show that $(\sqrt c-2\sqrt a)\,\beta^{4m}>\sqrt c+\sqrt a$. By Lemma~\ref{lem:ide_eul_tri}, item 4, $b\ge a+2$ and $r\ge a+1$, so $c-4a=b+2r-3a\ge4$, and $c>4a$ gives $2\sqrt a<\sqrt c$; hence
\[
\sqrt c-2\sqrt a=\frac{c-4a}{\sqrt c+2\sqrt a}>\frac{4}{2\sqrt c}=\frac{2}{\sqrt c}.
\]
Since $s^2=ac+1$, $s>\sqrt{ac}$ and $\beta>2\sqrt{ac}$; as $m\ge1$ (Lemma~\ref{lem:ind_ord_for:2}), $\beta^{4m}\ge\beta^4>16a^2c^2\ge16c^2$. Therefore $(\sqrt c-2\sqrt a)\beta^{4m}>32c^{3/2}>2\sqrt c>\sqrt c+\sqrt a$.

Combining, $(\sqrt c+\sqrt a)\beta^{-2m}<(\sqrt c-2\sqrt a)\beta^{2m}$, so $2z\sqrt a>(\sqrt c-\sqrt a)\beta^{2m}-(\sqrt c-2\sqrt a)\beta^{2m}=\sqrt a\,\beta^{2m}$, that is $2z>\beta^{2m}$. Finally $\beta^{2m}>(2\sqrt{ac})^{2m}=(4ac)^m$.
\end{proof}

\begin{lemma}

Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, and let $(p_1,q_1,p_2,q_2)$ be a pair representation of $\{a,b,c\}$. Then the integer
\[
\mathcal Q=2(p_1m^2+p_2n^2)+\lambda p_3(m+n)
\]
is divisible by $q_3$ and satisfies $0<\mathcal Q<2p_3m(m+1)$; in particular $q_3<2p_3m(m+1)$.
\label{lem:div_and_siz:1}
\end{lemma}

\begin{proof}

The divisibility is the integrality of the order-two quotient $k_c=(aH+rB_n)/c$ written in pair coordinates; here $H=H_1+H_2$ and $B_n=2n^2+\lambda(m+n)$ are index polynomials, and $k_c$ is an integer by item 2 of Lemma~\ref{lem:int_and_sig:3}. Let $\sigma$ be the sign of the pair representation.

\emph{Divisibility.} By Lemma~\ref{lem:ide_pai_rep:2}, items 1 and 2, $a=p_1q_1$, $c=p_3q_3$, $p_1q_2=r+\sigma$, $p_3q_1=p_1q_3-2\sigma$ and $p_3q_2=p_2q_3+2\sigma$. Consequently
\[
p_3r=p_3(p_1q_2-\sigma)=p_1(p_2q_3+2\sigma)-\sigma p_3=p_1p_2q_3+\sigma(p_1-p_2),
\]
and
\[
\begin{aligned}p_3^2q_3k_c=p_3(aH+rB_n)&=p_1(p_1q_3-2\sigma)H+\bigl(p_1p_2q_3+\sigma(p_1-p_2)\bigr)B_n\\&=q_3p_1(p_1H+p_2B_n)-\sigma\bigl(2p_1H-(p_1-p_2)B_n\bigr).\end{aligned}
\]
Since $2H-B_n=2m^2+2\lambda m+2n^2+2\lambda n-2n^2-\lambda(m+n)=2m^2+\lambda(m+n)$, we have
\[
2p_1H-(p_1-p_2)B_n=p_1\bigl(2m^2+\lambda(m+n)\bigr)+p_2\bigl(2n^2+\lambda(m+n)\bigr)=\mathcal Q .
\]
Hence $\sigma \mathcal Q=q_3\bigl(p_1(p_1H+p_2B_n)-p_3^2k_c\bigr)$, and as $\sigma=\pm1$ and all quantities in the bracket are integers, $q_3\mid \mathcal Q$.

\emph{The bounds.} By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$. Write $\mathcal Q=p_1\bigl(2m^2+\lambda(m+n)\bigr)+p_2\bigl(2n^2+\lambda(m+n)\bigr)$. Both brackets are positive: for $\lambda=1$ trivially, and for $\lambda=-1$ because $m+n<2m\le2m^2$ and $m+n<3n<2n^2$ (as $m<2n$ and $n\ge3$). So $\mathcal Q>0$. Since $n<m$ and $\lambda\le1$, $\mathcal Q\le2p_1m^2+2p_2n^2+p_3(m+n)<2p_3m^2+2p_3m=2p_3m(m+1)$. Finally $\mathcal Q$ is a positive multiple of $q_3$, so $q_3\le \mathcal Q<2p_3m(m+1)$.
\end{proof}

\begin{lemma}

Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, and let $(p_1,q_1,p_2,q_2)$ be a pair representation of $\{a,b,c\}$ with $p_1q_3\ge168$ and $40\,p_3^2<\omega\,p_1q_3$, where $\omega$ is the measure constant. Then
\[
m\log(4ac)<\log2+\frac{\log\bigl(\omega p_1p_2q_3^2/(4p_3)\bigr)}{\log\bigl(\omega p_1q_3/(40p_3^2)\bigr)}\cdot\log\bigl(7.3\cdot10^{27}\,p_2^3p_3^3q_3\bigr).
\]
\label{lem:ind_ine_pai:2}
\end{lemma}

\begin{proof}
The common term $z$ gives a simultaneous rational approximation of quality $z^{-2}$ to the rescaled roots $(\theta_1,\theta_2)$ (Lemma~\ref{lem:pel_app_the:2}), while the measure of Theorem~\ref{thm:sim_app_mea:1} has exponent $\tau<2$; this bounds $\log z$ from above, and since $z$ grows exponentially in $m$ (Lemma~\ref{lem:gro_the_com:3}), it bounds $m$.

Let $N$ be the hypergeometric parameter and $\theta_1,\theta_2$ the rescaled roots of the pair representation (Definition~\ref{def:hyp_dat_pai}), and let $\sigma$ be its sign. Let $\tau$ be as in Theorem~\ref{thm:sim_app_mea:1}; by that theorem and the hypothesis $40p_3^2<\omega p_1q_3$, $\tau<2$. Explicitly, in pair coordinates
\[
\tau=1+\frac{\log(10p_2p_3q_3)}{\log\bigl(\omega p_1p_2q_3^2/(4p_3)\bigr)},\qquad 2-\tau=\frac{\log\bigl(\omega p_1q_3/(40p_3^2)\bigr)}{\log\bigl(\omega p_1p_2q_3^2/(4p_3)\bigr)}>0,
\]
as $10p_2p_3q_3>1$ and $\omega p_1q_3/(40p_3^2)>1$.

\emph{An upper bound for $z$.} Let $x,y,z$ be the positive integers with $ad+1=x^2$, $bd+1=y^2$, $cd+1=z^2$ (Definition~\ref{def:ind_sys_ext}); then $az^2-cx^2=a(cd+1)-c(ad+1)=a-c$ and likewise $bz^2-cy^2=b-c$. Apply Theorem~\ref{thm:sim_app_mea:1} with $(A_1,A_2,A_0)=(p_2p_3x,\,p_1p_3y,\,p_1p_2z)$, so that $A_1/A_0=p_3x/(p_1z)$ and $A_2/A_0=p_3y/(p_2z)$, and compare with Lemma~\ref{lem:pel_app_the:2}:
\[
\Bigl(2.9\cdot10^{28}\frac{p_3}{p_1}N\Bigr)^{-1}(p_1p_2z)^{-\tau}<\max_i\Bigl|\theta_i-\frac{A_i}{A_0}\Bigr|<\frac{p_3\sqrt c}{2p_1\sqrt a}\,z^{-2}.
\]
Since $\tau<2$ and $p_1p_2\ge1$, $(p_1p_2)^\tau\le(p_1p_2)^2$, and with $N=\frac12p_1p_2q_3$,
\[
z^{2-\tau}<2.9\cdot10^{28}\,\frac{p_3}{p_1}\cdot\frac{p_1p_2q_3}{2}\cdot p_1^2p_2^2\cdot\frac{p_3\sqrt c}{2p_1\sqrt a}=\frac{2.9\cdot10^{28}}{4}\,p_1p_2^3p_3^2q_3\sqrt{\frac ca}.
\]
By Lemma~\ref{lem:ide_pai_rep:2}, item 3, $\sqrt{c/a}=\frac{p_3}{p_1}\bigl(\frac{p_1q_3}{p_1q_3-2\sigma}\bigr)^{1/2}\le\frac{p_3}{p_1}\bigl(\frac{168}{166}\bigr)^{1/2}$, as $p_1q_3\ge168$ and $u\mapsto u/(u-2)$ decreases (for $\sigma=-1$ the factor $u/(u+2)$ is below $1$). Hence
\[
z^{2-\tau}<\frac{2.9\cdot10^{28}}{4}\Bigl(\frac{168}{166}\Bigr)^{1/2}p_2^3p_3^3q_3<7.3\cdot10^{27}\,p_2^3p_3^3q_3=:\Xi .
\]

Taking logarithms ($\Xi>1$, $2-\tau>0$),
\[
\log z<\frac{\log\Xi}{2-\tau}=\frac{\log\bigl(\omega p_1p_2q_3^2/(4p_3)\bigr)}{\log\bigl(\omega p_1q_3/(40p_3^2)\bigr)}\,\log\Xi .
\]

\emph{A lower bound for $z$.} By Lemma~\ref{lem:gro_the_com:3}, $(4ac)^m<2z$, so $m\log(4ac)<\log z+\log2$. Combining the two bounds gives the claim.

\end{proof}

\begin{thm}
Let $\{a,b,c\}$ be an Euler triple with a pair representation such that
\[
p_1q_3\ge800\,p_3^2,\qquad\text{or such that}\qquad p_1q_3\ge42\,p_3^2\ \text{ and }\ c\ge4.5\cdot10^{12}.
\]
Then $\{a,b,c\}$ has no irregular extension.
\label{thm:reg_fro_pai:2}
\end{thm}

\begin{proof}

In each case the upper bound for the index $m$ given by Lemma~\ref{lem:ind_ine_pai:2} contradicts the lower bounds for $m$ given by Lemma~\ref{lem:div_and_siz:1} and Theorem~\ref{thm:qua_ind_flo:2} (first case) or by Theorem~\ref{thm:qua_ind_flo:2} alone (second case).

Suppose that $\{a,b,c\}$ has an irregular extension $d$, let $(\lambda,l,m,n)$ be its index system (Proposition~\ref{prop:exi_and_uni:1}), let $\sigma$ be the sign of the pair representation, and let $\omega$ be the measure constant. Both cases use the following. By Lemma~\ref{lem:ide_pai_rep:2}, item 4, $1\le p_1\le\frac12p_3$, so $p_3\ge2$. In both cases $p_1q_3\ge42\,p_3^2$, hence $p_1q_3\ge42\cdot4=168$ and $40p_3^2<42\,\omega p_3^2\le\omega p_1q_3$ (as $42\omega>40$); so Lemma~\ref{lem:ind_ine_pai:2} applies and gives
\[
m\log(4ac)<\mathcal R:=\log2+\frac{\log\bigl(\omega p_1p_2q_3^2/(4p_3)\bigr)}{\log\bigl(\omega p_1q_3/(40p_3^2)\bigr)}\cdot\log\bigl(7.3\cdot10^{27}\,p_2^3p_3^3q_3\bigr).
\]
The three logarithms in $\mathcal R$ are positive: $\omega p_1q_3/(40p_3^2)>1$ as just shown, $7.3\cdot10^{27}p_2^3p_3^3q_3>1$, and $\omega p_1p_2q_3^2/(4p_3)=10p_2p_3q_3\cdot\omega p_1q_3/(40p_3^2)>1$. Hence $\mathcal R$ can only increase when the two logarithms of the numerator are replaced by upper bounds and the logarithm of the denominator by a positive lower bound. On the other side, by Theorem~\ref{thm:qua_ind_flo:2}, $c<8m^4$, that is
\[
2m>(2c)^{1/4},
\]
and by Lemma~\ref{lem:div_and_siz:1}, $q_3<2p_3m(m+1)$, that is
\[
m(m+1)>\frac{q_3}{2p_3}.
\]

\emph{The case $p_1q_3\ge800\,p_3^2$.} Put $u:=q_3/(2p_3)$. Since $p_1\le\frac12p_3$, $u\ge p_1q_3/p_3^2\ge800$, and $c=p_3q_3=2up_3^2$ (Lemma~\ref{lem:ide_pai_rep:2}, item 2). Moreover $p_3q_1=p_1q_3-2\sigma\ge800\,p_3^2-2$ (Lemma~\ref{lem:ide_pai_rep:2}, item 2), so
\[
a=p_1q_1\ge q_1\ge800\,p_3-\frac{2}{p_3}\ge799.5\,p_3,\qquad 4ac\ge8\cdot799.5\,up_3^3=6396\,up_3^3.
\]
The two lower bounds for $m$ read
\[
m>\sqrt{u+\frac14}-\frac12\qquad\text{and}\qquad m>\frac12(2c)^{1/4}=\Bigl(\frac{up_3^2}{4}\Bigr)^{1/4}.
\]
On the other hand, $p_1p_2\le\frac14p_3^2$, $p_2<p_3$, $q_3=2up_3$ and $\log\bigl(\omega p_1q_3/(40p_3^2)\bigr)\ge\log(800\,\omega/40)=\log(20\omega)>0$, so the bound $m\log(4ac)<\mathcal R$ yields
\[
m\log(6396\,up_3^3)\le m\log(4ac)<\log2+\frac{\log(\omega u^2p_3^3/4)}{\log(20\omega)}\log\bigl(1.46\cdot10^{28}\,up_3^7\bigr)=:R^*(u,p_3).
\]

The contradiction need only be checked at $u=800$. Fix $p_3\ge2$, put $\xi=\log u$, $\eta=\log p_3$ and $w_0=1/\log(20\omega)<0.306$, and consider
\[
\begin{aligned}
g_1(u)&=\Bigl(\sqrt{u+\tfrac14}-\tfrac12\Bigr)\log(6396\,up_3^3)-R^*(u,p_3),\\
g_2(u)&=\Bigl(\frac{up_3^2}4\Bigr)^{1/4}\log(6396\,up_3^3)-R^*(u,p_3).
\end{aligned}
\]
Here $R^*(u,p_3)=\log2+w_0\bigl(2\xi+3\eta+\log(\omega/4)\bigr)\bigl(\xi+7\eta+\log(1.46\cdot10^{28})\bigr)$, so
\[
u\,\partial_uR^*(u,p_3)=w_0\bigl(4\xi+17\eta+2\log(1.46\cdot10^{28})+\log(\omega/4)\bigr)<1.23\xi+5.21\eta+39.4 .
\]
On the other hand, $\log(6396\,up_3^3)=\xi+3\eta+\log6396>\xi+3\eta+8.76$. For $u\ge800$ we have $u/(2\sqrt{u+1/4})>14.1$, so
\[
u\,\partial_u\Bigl[\Bigl(\sqrt{u+\tfrac14}-\tfrac12\Bigr)\log(6396\,up_3^3)\Bigr]>14.1(\xi+3\eta+8.76)>1.23\xi+5.21\eta+39.4 .
\]
For $u\ge800$ and $p_3\ge55$ we have $(up_3^2/4)^{1/4}>27.8$, so
\[
\begin{aligned}
u\,\partial_u\Bigl[\Bigl(\frac{up_3^2}4\Bigr)^{1/4}\log(6396\,up_3^3)\Bigr]&=\Bigl(\frac{up_3^2}4\Bigr)^{1/4}\Bigl(\frac{\xi+3\eta+\log6396}4+1\Bigr)\\
&>27.8\Bigl(\frac{\xi+3\eta+8.76}4+1\Bigr)>1.23\xi+5.21\eta+39.4 .
\end{aligned}
\]
Hence $g_1$ is strictly increasing on $[800,\infty)$ for every $p_3\ge2$, and $g_2$ is strictly increasing on $[800,\infty)$ for every $p_3\ge55$. The contradiction to be derived is $g_1(u)>0$ for $2\le p_3\le55$ and $g_2(u)>0$ for $p_3\ge55$, so it suffices to establish it at $u=800$.

Take first $u=800$ and $2\le p_3\le55$, with $\eta=\log p_3\ge\log2$. Using $m>\sqrt{800.25}-0.5$, the difference
\[
\begin{aligned}
f_1(\eta):={}&(\sqrt{800.25}-0.5)\bigl(\log(5\,116\,800)+3\eta\bigr)-\log2\\
&-\frac{(\log(160\,000\,\omega)+3\eta)(\log(1.168\cdot10^{31})+7\eta)}{\log(20\omega)}
\end{aligned}
\]
is a strictly concave quadratic polynomial in $\eta$, since its second derivative is $-42/\log(20\omega)<0$. Interval evaluation at the endpoints, in $256$-bit arithmetic, gives $f_1(\log2)>151.5836$ and $f_1(\log55)>23.5355$, so by concavity $f_1(\log p_3)>0$ for all $p_3\in[2,55]$.

Take next $u=800$ and $p_3\ge55$. Using $m>(200\,p_3^2)^{1/4}=200^{1/4}e^{\eta/2}$, the function
\[
f_2(\eta):=200^{1/4}e^{\eta/2}\bigl(\log(5\,116\,800)+3\eta\bigr)-R^*(800,e^\eta)
\]
satisfies $f_2(\log55)>26.3014$, by the same interval evaluation. Its derivative is positive for $\eta\ge\eta_0:=\log55$. Indeed, with $w_1=\log(5\,116\,800)$, $\xi_0=\log800$, $C_1=2\xi_0+\log(\omega/4)$ and $C_2=\xi_0+\log(1.46\cdot10^{28})$,
\[
f_2'(\eta)=200^{1/4}e^{\eta/2}\Bigl(\frac{w_1+3\eta}{2}+3\Bigr)-w_0\bigl(42\eta+3C_2+7C_1\bigr).
\]
By convexity $e^{\eta/2}\ge e^{\eta_0/2}\bigl(1+\frac{v}2\bigr)$ with $v=\eta-\eta_0\ge0$, so the first term is at least $200^{1/4}\sqrt{55}\,\bigl(1+\frac v2\bigr)\bigl(\frac{w_1+3\eta_0}2+3+\frac32v\bigr)>466+275v$, while the second is less than $145+13v$.

Thus $f_2(\log p_3)>0$ for all $p_3\ge55$. In both ranges the two lower bounds for $m$ contradict the upper bound $m\log(4ac)<\mathcal R$, which settles the first case.

\emph{The case $p_1q_3\ge42\,p_3^2$ and $c\ge4.5\cdot10^{12}$.} We follow an argument of Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024} in pair coordinates, with their congruence lower bound for $m$ replaced by the quartic index floor of Theorem~\ref{thm:qua_ind_flo:2}. First, $\mathcal R$ is bounded by a function of $c$ alone. By Lemma~\ref{lem:ide_pai_rep:2}, item 2, $c=p_3q_3$; moreover $p_1p_2\le\frac14p_3^2$ by the AM--GM inequality, and $p_3\ge2$. Hence
\[
\frac{\omega p_1p_2q_3^2}{4p_3}\le\frac{\omega p_3q_3^2}{16}=\frac{\omega c^2}{16p_3}\le\frac{\omega c^2}{32};\qquad\frac{\omega p_1q_3}{40p_3^2}\ge\frac{42\,\omega}{40}>1 .
\]
Moreover $p_1\le\frac12p_3$ gives $42p_3^2\le p_1q_3\le\frac12p_3q_3=\frac12c$, so $p_3\le(c/84)^{1/2}$, and with $p_2<p_3$, $q_3=c/p_3$,
\[
7.3\cdot10^{27}p_2^3p_3^3q_3<7.3\cdot10^{27}p_3^5\,c\le\frac{7.3\cdot10^{27}}{84^{5/2}}\,c^{7/2}.
\]
On the left, $2m>(2c)^{1/4}$, and $\log(4ac)\ge\log(4c)$ as $a\ge1$. Put $\zeta=\log c$, $A=7.3\cdot10^{27}/84^{5/2}$ and, for real $\zeta$,
\[
\phi(\zeta)=\frac{2^{1/4}}{2}\,e^{\zeta/4}(\zeta+\log4)-\log2-\frac{\bigl(2\zeta+\log\frac{\omega}{32}\bigr)\bigl(\frac72\zeta+\log A\bigr)}{\log\frac{42\omega}{40}} .
\]
Since $\frac12(2c)^{1/4}\log(4c)=\frac{2^{1/4}}2e^{\zeta/4}(\zeta+\log4)$, $\log(\omega c^2/32)=2\zeta+\log\frac\omega{32}$ and $\log(Ac^{7/2})=\frac72\zeta+\log A$, these bounds turn $m\log(4ac)<\mathcal R$ into $\phi(\log c)<0$.

It remains to show that $\phi\ge0$ on $[\zeta_1,\infty)$, where $\zeta_1=\log(4.5\cdot10^{12})$; since $\log c\ge\zeta_1$, this contradicts $\phi(\log c)<0$. Differentiating twice,
\[
\phi''(\zeta)=\frac{2^{1/4}}{2}\,e^{\zeta/4}\Bigl(\frac{\zeta+\log4}{16}+\frac12\Bigr)-\frac{14}{\log\frac{42\omega}{40}},
\]
and the first term has derivative $\frac{2^{1/4}}{2}e^{\zeta/4}\bigl(\frac{\zeta+\log4}{64}+\frac3{16}\bigr)>0$ for $\zeta>-12-\log4$. As $\zeta_1>29>-12-\log4$, $\phi''$ is increasing on $[\zeta_1,\infty)$. Hence, if $\phi''(\zeta_1)\ge0$, then $\phi'$ is non-decreasing on $[\zeta_1,\infty)$; and if moreover $\phi(\zeta_1)\ge0$ and $\phi'(\zeta_1)\ge0$, then for $\zeta\ge\zeta_1$, $\phi(\zeta)=\phi(\zeta_1)+\int_{\zeta_1}^{\zeta}\phi'\ge\phi(\zeta_1)+(\zeta-\zeta_1)\phi'(\zeta_1)\ge0$. In interval arithmetic with $256$-bit precision, $\phi(\zeta_1)>115.1$, $\phi'(\zeta_1)>5924$ and $\phi''(\zeta_1)>2041$. Hence $\phi(\log c)\ge0$, a contradiction, which settles the second case. So $\{a,b,c\}$ has no irregular extension.

\end{proof}

Since $p_1q_3=p_3q_1+2\sigma$ (Lemma~\ref{lem:ide_pai_rep:2}, item 2), the hypotheses $p_1q_3\ge800\,p_3^2$ and $p_1q_3\ge42\,p_3^2$ say, up to the term $2\sigma$, that $q_1\ge800\,p_3$ and $q_1\ge42\,p_3$: the smallest element $a=p_1q_1$ has a factor $q_1$ that is large compared with $p_1+p_2$. This is the case in the three-parameter family of Section~\ref{sec:families}, for which item 3 of Lemma~\ref{lem:eul_tri_and:2} gives $p_1q_3\ge\frac{K-2}3\,p_3^2$. The criterion is applied there, and Lemma~\ref{lem:ind_ine_pai:2} once more in Appendix~\ref{sec:app_family}.

\section{Coprime divisors of the index combinations} \label{sec:coprime}

The quartic floor (Theorem~\ref{thm:qua_ind_flo:2}) bounds $m$ from below by a power of $c$; Theorem~\ref{thm:cop_div_div:1} gives a lower bound of another kind. It shows that three coprime divisors of the triple, built from greatest common divisors of two elements or of an element and a root, divide the index combinations $m-n$, $l+\lambda m$ and $l+\lambda n$; through the gap inequality $n>(m-n)R_z$ (Lemma~\ref{lem:ind_ine_and:3}, item 3) the first of them bounds $m$ from below. Its one application, to the triples with two elements in a fixed ratio, is in Subsection~\ref{subsec:fam_ratio}. The whole argument lies in the proof of the theorem, which works with the matrix form of an index system (Lemma~\ref{lem:mat_for_and:1}, item 2); the lemma before it is a two-line coprimality check.

\begin{definition}
Let $\{a,b,c\}$ be an Euler triple with roots $r,s,t$ (Definition~\ref{def:eul_tri_its}). Its \textbf{gcd divisors} are
\[
\Delta_{ab}=\frac{\gcd(a,b)}{\gcd(a,b,4)},\qquad \Delta_{bc}=\frac{\gcd(b,c)}{\gcd(b,c,4)},\qquad \Delta_{ac}=\frac{\gcd(a,c)}{\gcd(a,c,4)},
\]
its \textbf{root divisors} are
\[
G_{rc}=\frac{\gcd(r,c)}{\gcd(r,c,2)},\qquad G_{ta}=\frac{\gcd(t,a)}{\gcd(t,a,2)},\qquad G_{sb}=\frac{\gcd(s,b)}{\gcd(s,b,2)},
\]
and its \textbf{coprime divisors} are the products
\[
\Pi_1=\Delta_{ab}G_{rc},\qquad \Pi_2=\Delta_{bc}G_{ta},\qquad \Pi_3=\Delta_{ac}G_{sb}.
\]

The three \textbf{index combinations} of an index system $(\lambda,l,m,n)$ of an extension of $\{a,b,c\}$ (Definition~\ref{def:ind_sys_ext}) are numbered
\[
1:\ m-n,\qquad 2:\ l+\lambda m,\qquad 3:\ l+\lambda n,
\]
and objects attached to them carry the same number and are listed in this order. The pair of elements and the element--root pair attached to them are $\{a,b\}$ and $\{r,c\}$ for $1$, $\{b,c\}$ and $\{t,a\}$ for $2$, $\{a,c\}$ and $\{s,b\}$ for $3$.
\label{def:cop_div_eul:1}
\end{definition}

Each index combination receives two divisors, one from a pair of elements and one from an element and a root. The factors $\gcd(\cdot,4)$ and $\gcd(\cdot,2)$ are removed because the congruences in the proof of Theorem~\ref{thm:cop_div_div:1} hold for $4$ and $2$ times the combination, respectively. The two divisors attached to one combination are coprime by the next lemma, so that with each of them their product $\Pi_i$ divides the combination.

\begin{lemma}
For every Euler triple $\{a,b,c\}$, the gcd divisors and the root divisors (Definition~\ref{def:cop_div_eul:1}) satisfy
\[
\gcd(\Delta_{ab},G_{rc})=\gcd(\Delta_{bc},G_{ta})=\gcd(\Delta_{ac},G_{sb})=1 .
\]
\label{lem:cop_the_gcd}
\end{lemma}

\begin{proof}
By Definition~\ref{def:cop_div_eul:1}, $\Delta_{ab}\mid a$ and $G_{rc}\mid r$, $\Delta_{bc}\mid b$ and $G_{ta}\mid t$, $\Delta_{ac}\mid a$ and $G_{sb}\mid s$. By Lemma~\ref{lem:ide_eul_tri}, item 3, $\gcd(a,r)=\gcd(b,t)=\gcd(a,s)=1$. Hence a common divisor of $\Delta_{ab}$ and $G_{rc}$ divides $\gcd(a,r)=1$, a common divisor of $\Delta_{bc}$ and $G_{ta}$ divides $\gcd(b,t)=1$, and a common divisor of $\Delta_{ac}$ and $G_{sb}$ divides $\gcd(a,s)=1$.
\end{proof}

\begin{thm}

Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, with the coprime divisors $\Pi_1,\Pi_2,\Pi_3$ and the gap ratio $R_z$. Then
\[
\Pi_1\mid m-n,\qquad\Pi_2\mid l+\lambda m,\qquad\Pi_3\mid l+\lambda n,\qquad\text{and}\qquad m>\Pi_1(1+R_z).
\]
\label{thm:cop_div_div:1}
\end{thm}

\begin{proof}
We reduce the three displays of Definition~\ref{def:ind_sys_ext} modulo each of the six integers $\gcd(a,b)$, $\gcd(b,c)$, $\gcd(a,c)$, $\gcd(r,c)$, $\gcd(t,a)$ and $\gcd(s,b)$: modulo each of them the squares of the multiplication matrices are unipotent or $-\mathbf I$, so the displays become linear congruences in $l,m,n$, which give the three divisibilities; the gap inequality then gives the lower bound for $m$. Congruences modulo factors of $c$ are used in \cite{locbib:CipuFujitaMignotte2024}; here the moduli are these six greatest common divisors. Throughout, $c=a+b+2r$, $s=a+r$, $t=b+r$ and $r^2=ab+1$, and $s^2=ac+1$, $t^2=bc+1$ by Lemma~\ref{lem:ide_eul_tri}, item 1. Let $\mathbf A,\mathbf B,\mathbf C$ be the multiplication matrices of $\{a,b,c\}$ (Definition~\ref{def:eul_tri_its}), and let $x,y,z$ be as in Definition~\ref{def:ind_sys_ext}.

In matrix form, by item 2 of Lemma~\ref{lem:mat_for_and:1},
\[
\binom yx=\mathbf A^{2l}\binom11,\qquad\binom zx=\mathbf B^{2m}\binom\lambda1,\qquad\binom zy=\mathbf C^{2n}\binom\lambda1.
\]

We need the squares of the multiplication matrices and the powers of special matrices modulo an integer. By $r^2=ab+1$, $s^2=ac+1$ and $t^2=bc+1$,
\[
\mathbf A^2=\begin{pmatrix}2ab+1&2rb\\2ra&2ab+1\end{pmatrix},\qquad\mathbf B^2=\begin{pmatrix}2ac+1&2sc\\2sa&2ac+1\end{pmatrix},\qquad\mathbf C^2=\begin{pmatrix}2bc+1&2tc\\2tb&2bc+1\end{pmatrix}.
\]
Modulo any integer, a matrix congruent to $\begin{pmatrix}1&u\\0&1\end{pmatrix}$, to $\begin{pmatrix}1&0\\u&1\end{pmatrix}$ or to $-\mathbf I$ has $k$-th power congruent to $\begin{pmatrix}1&ku\\0&1\end{pmatrix}$, to $\begin{pmatrix}1&0\\ku&1\end{pmatrix}$ or to $(-1)^k\mathbf I$, for every $k\ge0$. Modulo each of the six greatest common divisors above, the squares $\mathbf A^2,\mathbf B^2,\mathbf C^2$ are of one of these three shapes, so the three matrix equations above become linear in $l,m,n$; we compare a coordinate that two of them share. All congruences below are modulo the integer $g$ named at the start of the paragraph.

Modulo $g=\gcd(a,b)$: $r^2\equiv1$, $c\equiv2r$ and $s\equiv t\equiv r$, so $\mathbf B^2\equiv\begin{pmatrix}1&2sc\\0&1\end{pmatrix}$ and $\mathbf C^2\equiv\begin{pmatrix}1&2tc\\0&1\end{pmatrix}$. The first coordinates of the second and third equations give $z\equiv\lambda+2msc\equiv\lambda+2ntc$, hence $0\equiv2rc(m-n)\equiv4r^2(m-n)\equiv4(m-n)$.

Modulo $g=\gcd(b,c)$: $r^2\equiv1$, $a\equiv-2r$ and $s\equiv-r$, so $\mathbf A^2\equiv\begin{pmatrix}1&0\\2ra&1\end{pmatrix}$ and $\mathbf B^2\equiv\begin{pmatrix}1&0\\2sa&1\end{pmatrix}$. The second coordinates of the first two equations give $x\equiv1+2lra\equiv1+2\lambda msa$, hence $0\equiv2a(lr-\lambda ms)\equiv2ar(l+\lambda m)\equiv-4r^2(l+\lambda m)\equiv-4(l+\lambda m)$.

Modulo $g=\gcd(a,c)$: $r^2\equiv1$, $b\equiv-2r$ and $t\equiv-r$, so $\mathbf A^2\equiv\begin{pmatrix}1&2rb\\0&1\end{pmatrix}$ and $\mathbf C^2\equiv\begin{pmatrix}1&0\\2tb&1\end{pmatrix}$. The coordinate $y$ of the first and third equations gives $y\equiv1+2lrb\equiv1+2\lambda ntb$, hence $0\equiv2b(lr-\lambda nt)\equiv2br(l+\lambda n)\equiv-4r^2(l+\lambda n)\equiv-4(l+\lambda n)$.

Modulo $g=\gcd(r,c)$: $b\equiv-a$ and $ab\equiv-1$, so $a^2\equiv1$, $s\equiv a$ and $t\equiv-a$. Then $\mathbf A^2\equiv-\mathbf I$, so $x\equiv y\equiv(-1)^l$, while $\mathbf B^2\equiv\mathbf C^2\equiv\begin{pmatrix}1&0\\2&1\end{pmatrix}$, so $x\equiv1+2\lambda m$ and $y\equiv1+2\lambda n$. Hence $2\lambda m\equiv2\lambda n$, that is $2(m-n)\equiv0$, since $\lambda=\pm1$.

Modulo $g=\gcd(t,a)$: $r\equiv-b$, $b^2\equiv r^2\equiv1$, $c\equiv-b$ and $s\equiv-b$. Then $\mathbf C^2\equiv-\mathbf I$, so $z\equiv\lambda y$; $\mathbf A^2\equiv\begin{pmatrix}1&-2\\0&1\end{pmatrix}$ gives $y\equiv1-2l$; and $\mathbf B^2\equiv\begin{pmatrix}1&2\\0&1\end{pmatrix}$ gives $z\equiv\lambda+2m$. Hence $\lambda+2m\equiv\lambda-2\lambda l$, that is $2(m+\lambda l)\equiv0$, and multiplying by $\lambda$, $2(l+\lambda m)\equiv0$.

Modulo $g=\gcd(s,b)$: $r\equiv-a$, $a^2\equiv r^2\equiv1$, $c\equiv-a$ and $t\equiv-a$. Then $\mathbf B^2\equiv-\mathbf I$, so $z\equiv\lambda x$; $\mathbf A^2\equiv\begin{pmatrix}1&0\\-2&1\end{pmatrix}$ gives $x\equiv1-2l$; and $\mathbf C^2\equiv\begin{pmatrix}1&2\\0&1\end{pmatrix}$ gives $z\equiv\lambda+2n$. Hence $\lambda+2n\equiv\lambda-2\lambda l$, that is $2(n+\lambda l)\equiv0$, and multiplying by $\lambda$, $2(l+\lambda n)\equiv0$.

The six congruences just proved say that
\[
\gcd(a,b)\mid4(m-n),\qquad\gcd(b,c)\mid4(l+\lambda m),\qquad\gcd(a,c)\mid4(l+\lambda n),
\]
\[
\gcd(r,c)\mid2(m-n),\qquad\gcd(t,a)\mid2(l+\lambda m),\qquad\gcd(s,b)\mid2(l+\lambda n).
\]
If $g\mid4k$ for integers $g\ge1$ and $k$, then $\frac g{\gcd(g,4)}\mid k$, and if $g\mid2k$, then $\frac g{\gcd(g,2)}\mid k$.

Since $\gcd(a,b,4)=\gcd(\gcd(a,b),4)$ and $\gcd(r,c,2)=\gcd(\gcd(r,c),2)$, and likewise for the other four, it follows by Definition~\ref{def:cop_div_eul:1} that $\Delta_{ab}$ and $G_{rc}$ divide $m-n$, $\Delta_{bc}$ and $G_{ta}$ divide $l+\lambda m$, and $\Delta_{ac}$ and $G_{sb}$ divide $l+\lambda n$. The two divisors in each pair are coprime by Lemma~\ref{lem:cop_the_gcd}, so their products, the coprime divisors, satisfy
\[
\Pi_1\mid m-n,\qquad\Pi_2\mid l+\lambda m,\qquad\Pi_3\mid l+\lambda n.
\]

It remains to prove $m>\Pi_1(1+R_z)$. By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$. In particular $m-n\ge1$, and as $\Pi_1\mid m-n$, $m-n\ge\Pi_1$. By the gap inequality of Lemma~\ref{lem:ind_ine_and:3}, item 3, $n>(m-n)R_z$, where $R_z=\frac{\sqrt{ac}}{b-a}\log\beta>0$ is the gap ratio of Definition~\ref{def:lin_for_and:1}. Hence
\[
m=n+(m-n)>(m-n)(1+R_z)\ge\Pi_1(1+R_z).
\]
\end{proof}

\section{An effective bound for irregular extensions} \label{sec:effective}

The ceilings for the index behind the effective bound $c<4\cdot10^{48}$ (Theorem~\ref{thm:eff_bou_for:2}) come from lower bounds for linear forms in three logarithms, applied to the form $\Lambda_x=2l\log\alpha-2m\log\beta+\log D_\lambda$ of Definition~\ref{def:lin_for_and:1}, which is positive and smaller than $4.01\,\beta^{-4m}$ (Lemma~\ref{lem:ind_ine_and:3}, item 4); the sizes and heights of $\alpha$, $\beta$ and $D_\lambda$ are those of Lemma~\ref{lem:siz_con_and:1}. These bounds enter at two levels of precision. In Subsection~\ref{subsec:eff_apriori}, Matveev's theorem \cite{locbib:Matveev2000} gives the a priori bound for the index (Proposition~\ref{prop:the_pri_bou:1}), valid for every irregular extension, and against the quartic index floor (Theorem~\ref{thm:qua_ind_flo:2}) it gives $c<10^{75}$ (Proposition~\ref{prop:ini_bou_for:1}). In Subsection~\ref{subsec:eff_caps}, the theorem of Mignotte and Voutier \cite{bib:mignotte2022} gives caps for $m$, from $m<7\cdot10^{12}$ down to $m<10^{12}$, on four windows of $c$ (Proposition~\ref{prop:ind_cap_win:1}). Its proof is the bulk of the section; the main step excludes an exceptional linear relation between the coefficients of $\Lambda_x$, with Laurent's theorem (Theorem~\ref{thm:lau_low_bou}) from Section~\ref{sec:close}. The effective bound then follows by feeding each cap back into the quartic floor.

\subsection{The a priori bound} \label{subsec:eff_apriori}

The \textbf{a priori function} is defined, for real $c>1$ and $u\ge1$, by
\[
\Phi_c(u)=u-0.15-K_E(\log c)^2\log(19.46\,u),\qquad K_E=2.4638\cdot10^{12}.
\]
Its constants $K_E$, $0.15$ and $19.46$ are those of the a priori bound for the index, obtained from Matveev's theorem applied to the linear form $\Lambda_x$ (Definition~\ref{def:lin_for_and:1}).

The function $\Phi_c$ is the a priori bound in the form in which it is used: a single value $u_0\ge1$ with $\Phi_c(u_0)\ge0$ caps the index by $2m<u_0$ (Proposition~\ref{prop:the_pri_bou:1}). It is used in this form in this section, in Section~\ref{sec:families} and in Appendix~\ref{sec:app_reduction}.

\begin{thm}

Let $\mathcal L$ be a real number field of degree $\mathcal D$, let $\eta_1,\eta_2,\eta_3\in\mathcal L$ be positive and multiplicatively independent, and let $b_1,b_2,b_3\in\mathbb Z$ with $b_3\ne0$ and
\[
\Lambda_M=b_1\log\eta_1+b_2\log\eta_2+b_3\log\eta_3 .
\]
Let $A_1,A_2,A_3$ be real numbers with $A_i\ge\max\{\mathcal D\,\mathrm h(\eta_i),|\log\eta_i|,0.16\}$, where $\mathrm h$ is the absolute logarithmic height, and put $B_M=\max\{1,|b_1|A_1/A_3,|b_2|A_2/A_3,|b_3|\}$. Then
\[
\log|\Lambda_M|>-C_M(3)\,C_0\,W_0\,\mathcal D^2\,A_1A_2A_3,
\]
where $C_M(3)=\frac{16}{3!}\mathrm e^3\cdot9\cdot5\cdot16^4\cdot\frac{3\mathrm e}{2}<6.441\cdot10^8$, $C_0=\log\bigl(\mathrm e^{20.2}3^{5.5}\mathcal D^2\log(\mathrm e\mathcal D)\bigr)$ and $W_0=\log\bigl(1.5\mathrm e\,B_M\mathcal D\log(\mathrm e\mathcal D)\bigr)$.
\label{thm:mat_low_bou:1}
\end{thm}

\begin{proof}
This is Matveev's theorem \cite{locbib:Matveev2000} for three logarithms in a real field; the condition $A_i\ge0.16$ only restricts the admissible choices of $A_i$. With $A_j=\max\{\mathcal D\,\mathrm h(\eta_j),|\log\eta_j|\}$ it is stated in \cite[Proposition~6.2]{locbib:FujitaMiyazaki2018}, with the constant $11796480\,\mathrm e^4\mathcal D^2\log\bigl(3^{5.5}\mathrm e^{20.2}\mathcal D^2\log(\mathrm e\mathcal D)\bigr)$, which is $C_M(3)C_0\mathcal D^2$ because $11796480=\frac{16}{6}\cdot9\cdot5\cdot16^4\cdot\frac32$.
\end{proof}

\begin{prop}

Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, and let $\Phi_c$ be the a priori function. Then $\Phi_c(2m)<0$; consequently $2m<u_0$ for every real $u_0\ge1$ with $\Phi_c(u_0)\ge0$.
\label{prop:the_pri_bou:1}
\end{prop}

\begin{proof}
We apply Matveev's theorem (Theorem~\ref{thm:mat_low_bou:1}) to the linear form $\Lambda_x$ of Definition~\ref{def:lin_for_and:1}.

By Lemma~\ref{lem:ind_ord_for:2}, $m\ge4$ and $c>b>4000$. By Lemma~\ref{lem:ind_ine_and:3}, $l\log\alpha<m\log\beta$ (item 1) and $0<\Lambda_x<4.01\,\beta^{-4m}$ (item 4). By Lemma~\ref{lem:siz_con_and:1}: $\log\alpha<\log c$ and $\frac12\log c+\log2<\log\beta<\log c$ (item 1); $\mathcal K$ is a real biquadratic field (item 2); $\mathrm h(\alpha)=\frac12\log\alpha$ and $\mathrm h(\beta)=\frac12\log\beta$ (item 3); $0<\log D_\lambda<\log4$ and $\mathrm h(D_\lambda)<\log c$ (item 4); and $\alpha,\beta/\alpha,D_\lambda$ exceed $1$ and are multiplicatively independent (item 6).

For Theorem~\ref{thm:mat_low_bou:1}, take $\mathcal L=\mathcal K$, which contains $\alpha$, $\beta$ and $D_\lambda$ and has degree $\mathcal D=4$; take $\eta_1=\alpha$, $\eta_2=\beta$, $\eta_3=D_\lambda$ and $b_1=2l$, $b_2=-2m$, $b_3=1$, so that $\Lambda_M=\Lambda_x$. The $\eta_i$ are positive, and multiplicatively independent because they generate the same group as $\alpha,\beta/\alpha,D_\lambda$; $b_3\ne0$. We may take
\[
A_1=2\log\alpha,\qquad A_2=2\log\beta,\qquad A_3=4\log c,
\]
since $4\,\mathrm h(\alpha)=2\log\alpha$, $4\,\mathrm h(\beta)=2\log\beta$, $4\,\mathrm h(D_\lambda)<4\log c$, $\log D_\lambda<\log4<4\log c$, and all three exceed $0.16$ because $\log c>\log4000$ and $2\log\alpha>\log c$ (item 1 of Lemma~\ref{lem:siz_con_and:1}). As $l\log\alpha<m\log\beta$, $\log\beta<\log c$ and $m\ge4$,
\[
B_M=\max\Bigl\{1,\frac{l\log\alpha}{\log c},\frac{m\log\beta}{\log c}\Bigr\}\le m,
\]
so $W_0=\log\bigl(1.5e\,B_M\mathcal D\log(e\mathcal D)\bigr)\le\log\bigl(0.75e\,\mathcal D\log(e\mathcal D)\cdot2m\bigr)<\log(19.46\cdot2m)$.

Put $\widehat C=C_M(3)C_0\mathcal D^2$. Theorem~\ref{thm:mat_low_bou:1} gives $\log\Lambda_x>-\widehat C\,W_0A_1A_2A_3=-16\,\widehat C\,W_0\log\alpha\log\beta\log c$, and $\Lambda_x<4.01\,\beta^{-4m}$ gives $\log\Lambda_x<\log4.01-4m\log\beta$. Hence $4m\log\beta<\log4.01+16\,\widehat C\,W_0\log\alpha\log\beta\log c$; dividing by $2\log\beta$ and using $\log\alpha<\log c$ and $2\log\beta>\log4000+2\log2$,
\[
2m<\frac{\log4.01}{\log4000+2\log2}+8\widehat C(\log c)^2\log(19.46\cdot2m)<0.15+K_E(\log c)^2\log(19.46\cdot2m),
\]
that is, $\Phi_c(2m)<0$. The constants of $\Phi_c$ enter through three numerical bounds, $8\widehat C<K_E$, $\log4.01/(\log4000+2\log2)<0.15$ and $0.75e\,\mathcal D\log(e\mathcal D)<19.46$, which were verified in interval arithmetic with outward rounding.

For the second assertion, let $u_0\ge1$ with $\Phi_c(u_0)\ge0$. Since $\log(19.46\,u_0)>1$, $u_0>K_E(\log c)^2\log(19.46\,u_0)>K_E(\log c)^2$, and $\Phi_c'(u)=1-K_E(\log c)^2/u>0$ for $u\ge u_0$; so $\Phi_c$ is strictly increasing on $[u_0,\infty)$. If $2m\ge u_0$, then $\Phi_c(2m)\ge\Phi_c(u_0)\ge0$, contradicting the first assertion. Hence $2m<u_0$.
\end{proof}

To use the cap one needs a point at which $\Phi_c$ is positive for all large $c$ at once. The next lemma gives such points along curves $u=\iota c^\theta$, from a check at a single value $c_0$. It is developed once and used twice: with $(\iota,\theta,c_0)=(2^{1/4},\frac14,10^{75})$, against the quartic floor, in Proposition~\ref{prop:ini_bou_for:1}; and with $(\iota,\theta,c_0)=(1/1806,1,10^{21})$, against the floor from coprime divisors, which is linear in $c$, in Theorem~\ref{thm:eul_tri_sma:2}.

\begin{lemma}

Let $\Phi_c$ be the a priori function and $K_E$ its constant. Let $\iota>0$, $\theta>0$ and $c_0>1$ satisfy $\iota c_0^\theta\ge1$, $\theta\log c_0\ge2+|\log(19.46\,\iota)|$,
\[
\Phi_{c_0}(\iota c_0^\theta)>0\qquad\text{and}\qquad\theta\iota c_0^\theta>K_E\log c_0\,\bigl(2\log(19.46\,\iota c_0^\theta)+\theta\log c_0\bigr).
\]
Then $\Phi_c(\iota c^\theta)>0$ for every real $c\ge c_0$.
\label{lem:the_pri_fun}
\end{lemma}

\begin{proof}
Put $\ell=\log(19.46\iota)$ and $w=\theta\log c$, so that $\iota c^\theta=\iota e^w\ge1$ for $c\ge c_0$ and $\log(19.46\iota c^\theta)=\ell+w$. Then $\Phi_c(\iota c^\theta)=f(w)$, where
\[
f(w)=\iota e^w-P(w),\qquad P(w)=0.15+\frac{K_E}{\theta^2}\,w^2(\ell+w).
\]
Put $w_0=\theta\log c_0$. It suffices to show that $f(w)>0$ for $w\ge w_0$. We have
\[
\begin{gathered}
P'(w)=\frac{K_E}{\theta^2}\,(3w^2+2\ell w),\qquad P''(w)=\frac{K_E}{\theta^2}\,(6w+2\ell),\\
\frac{\theta^2}{K_E}\bigl(P'(w)-P''(w)\bigr)=3w(w-2)+2\ell(w-1).
\end{gathered}
\]
For $w\ge w_0\ge2+|\ell|$ the last quantity is nonnegative: if $\ell\ge0$ both terms are nonnegative, and if $\ell<0$ then $3w(w-2)\ge3w|\ell|\ge2|\ell|(w-1)$. Hence $P''\le P'$ on $[w_0,\infty)$.

Let $g=f'=\iota e^w-P'$. On $[w_0,\infty)$ we have $g'=\iota e^w-P''\ge g$, so $(e^{-w}g)'\ge0$ and $g(w)\ge g(w_0)\,e^{w-w_0}$. Moreover
\[
\theta\,g(w_0)=\theta\iota c_0^\theta-K_E\log c_0\,(3w_0+2\ell)=\theta\iota c_0^\theta-K_E\log c_0\,\bigl(2\log(19.46\,\iota c_0^\theta)+\theta\log c_0\bigr)>0
\]
by hypothesis. Hence $g>0$ on $[w_0,\infty)$, so $f$ is increasing there, and $f(w)\ge f(w_0)=\Phi_{c_0}(\iota c_0^\theta)>0$ for $w\ge w_0$.
\end{proof}

\begin{prop}
Let $d$ be an irregular extension of an Euler triple $\{a,b,c\}$. Then $c<10^{75}$.
\label{prop:ini_bou_for:1}
\end{prop}

\begin{proof}

We compare the quartic index floor with the a priori bound along the curve $u=2^{1/4}c^{1/4}$. Let $(\lambda,l,m,n)$ be the index system of $d$ (Proposition~\ref{prop:exi_and_uni:1}), let $\Phi_c$ be the a priori function and $K_E$ its constant, and suppose that $c\ge10^{75}$.

By Theorem~\ref{thm:qua_ind_flo:2}, $c<8m^4$, hence
\[
2m>2\Bigl(\frac c8\Bigr)^{1/4}=\iota\,c^{1/4},\qquad\iota=2^{1/4}.
\]

We apply Lemma~\ref{lem:the_pri_fun} with $\iota=2^{1/4}$, $\theta=\frac14$ and $c_0=10^{75}$, and check its four hypotheses. First, $\iota c_0^\theta=2^{1/4}10^{75/4}>6.68\cdot10^{18}\ge1$. Second, $\theta\log c_0=\frac{75}4\log10>43.17$, while $0<\log(19.46\,\iota)<3.15$, so $\theta\log c_0\ge2+|\log(19.46\,\iota)|$. Third, $\Phi_{c_0}(\iota c_0^\theta)>3.28\cdot10^{18}>0$. Fourth, $\theta\iota c_0^\theta>1.67\cdot10^{18}$, whereas $K_E\log c_0\,\bigl(2\log(19.46\,\iota c_0^\theta)+\theta\log c_0\bigr)<5.78\cdot10^{16}$. These four values were verified in $256$-bit interval arithmetic with outward rounding.

Hence Lemma~\ref{lem:the_pri_fun} gives $\Phi_c(\iota c^{1/4})>0$. Since $\iota c^{1/4}\ge1$, Proposition~\ref{prop:the_pri_bou:1} with $u_0=\iota c^{1/4}$ gives $2m<\iota c^{1/4}$, which contradicts the floor above. Therefore $c<10^{75}$.
\end{proof}

The value $10^{75}$ is not the limit of this argument: the function $c\mapsto\Phi_c(2^{1/4}c^{1/4})$ changes sign near $\log_{10}c=73.74$, so the same comparison gives $c<10^{73.75}$. We keep $10^{75}$ because it is the upper end of the first window of the index caps.

\subsection{Index caps on windows of $c$} \label{subsec:eff_caps}

Below $10^{75}$ we use the sharper lower bound of Mignotte and Voutier for linear forms in three logarithms (Theorem~\ref{thm:mig_and_vou}). It is quoted with its factorial term $\mathfrak b$ read from the definition (2.3)--(2.5) of \cite{bib:mignotte2022}, under which their main theorem is stated (see the proof of Theorem~\ref{thm:mig_and_vou}). In Proposition~\ref{prop:ind_cap_win:1} it is applied to $\Lambda_x$ in the basis $(\alpha,D_\lambda,\beta/\alpha)$ rather than $(\alpha,\beta,D_\lambda)$. The reason is the unit $\beta/\alpha$: its height is $\frac12\log\beta$ (Lemma~\ref{lem:siz_con_and:1}, item 3), but its logarithm is less than $\log2+4/c$ (item 1), so its parameter $(\rho-1)\log(\beta/\alpha)+8\,\mathrm h(\beta/\alpha)$ in Theorem~\ref{thm:mig_and_vou} is about $4\log\beta$, where $\beta$ itself would need $(\rho+3)\log\beta$, that is $28\log\beta$ for the value $\rho=25$ used there. The Liouville bound Lemma~\ref{lem:lio_bou_for} serves one step of that proof: it shows that the two logarithms of the centred linear form in two logarithms have opposite signs.

\begin{thm}

Let $\eta_1,\eta_2,\eta_3>1$ be real algebraic numbers that are multiplicatively independent, put $\mathcal D=[\mathbb Q(\eta_1,\eta_2,\eta_3):\mathbb Q]$, let $b_1,b_2,b_3$ be positive integers with $\gcd(b_1,b_2,b_3)=1$, and
\[
\Lambda_{\mathrm{MV}}=b_1\log\eta_1+b_2\log\eta_2-b_3\log\eta_3 ,\qquad 0<|\Lambda_{\mathrm{MV}}|<2\pi/w,
\]
where $w$ is the largest order of a root of unity in $\mathbb Q(\eta_1,\eta_2,\eta_3)$. Let $K_0\ge3$, $\ell\ge5$, $R_{\mathrm{MV}},S,T$ be positive integers, put $N_*=K_0(K_0+1)\ell/2$, assume $R_{\mathrm{MV}}ST\ge N_*$, and put $g=\frac14-\frac{N_*}{12R_{\mathrm{MV}}ST}$. Put $\delta_1=\gcd(b_1,b_3)$, $\delta_2=\gcd(b_2,b_3)$ and
\[
\mathfrak b=\frac{(R_{\mathrm{MV}}-1)b_3+(T-1)b_1}{2\delta_1}\cdot\frac{(S-1)b_3+(T-1)b_2}{2\delta_2}\cdot\Bigl(\prod_{j=1}^{K_0-1}(j!)^{K_0-j}\Bigr)^{-\frac{12}{K_0(K_0-1)(K_0+1)}} .
\]
Let $R_1,R_2,R_3,S_1,S_2,S_3,T_1,T_2,T_3$ be positive integers with $R_{\mathrm{MV}}>R_1+R_2+R_3$, $S>S_1+S_2+S_3$ and $T>T_1+T_2+T_3$. Let $\rho\ge2$ be real, and let $A_1,A_2,A_3$ be real numbers with $A_i\ge(\rho-1)\log\eta_i+2\mathcal D\,\mathrm h(\eta_i)$, where $\mathrm h$ is the absolute logarithmic height, and such that
\[
\Bigl(\frac{K_0\ell}2+\frac\ell2-0.37K_0-2\Bigr)\log\rho\ge(\mathcal D+1)\log N_*+g\ell\,(A_1R_{\mathrm{MV}}+A_2S+A_3T)+\frac{2\mathcal D(K_0-1)}3\log\mathfrak b .
\]
Put $\mathcal V=\sqrt{(R_1+1)(S_1+1)(T_1+1)}$, and suppose that for some real $\chi>0$
\begin{gather*}
(R_1+1)(S_1+1)(T_1+1)>K_0\,\mathcal M,\qquad \mathcal M=\max\{R_1+S_1+1,\,S_1+T_1+1,\,R_1+T_1+1,\,\chi\mathcal V\},\\
\#\{\eta_1^{j_1}\eta_2^{j_2}\eta_3^{j_3}:0\le j_1\le R_1,\,0\le j_2\le S_1,\,0\le j_3\le T_1\}>\ell,\\
\#\{\eta_1^{j_1}\eta_2^{j_2}\eta_3^{j_3}:0\le j_1\le R_2,\,0\le j_2\le S_2,\,0\le j_3\le T_2\}>2K_0\ell,\\
(R_2+1)(S_2+1)(T_2+1)>K_0^2,\qquad (R_3+1)(S_3+1)(T_3+1)>3K_0^2\ell .
\end{gather*}
Then
\[
\Lambda'_{\mathrm{MV}}=|\Lambda_{\mathrm{MV}}|\cdot\frac{\ell T\,e^{\ell T|\Lambda_{\mathrm{MV}}|/(2b_3)}}{2b_3}>\rho^{-K_0\ell},
\]
or one of the following holds:
\begin{enumerate}
\item[(C1)] $b_1\le\max\{R_1,R_2\}$, $b_2\le\max\{S_1,S_2\}$ and $b_3\le\max\{T_1,T_2\}$;
\item[(C2)] there are integers $u_1,u_2,u_3$ with $\gcd(u_1,u_2,u_3)=1$ and $u_1b_1+u_2b_2+u_3b_3=0$, such that
\[
|u_1|\le\frac{(S_1+1)(T_1+1)}{\mathcal M-\max\{S_1,T_1\}},\qquad |u_2|\le\frac{(R_1+1)(T_1+1)}{\mathcal M-\max\{R_1,T_1\}},\qquad |u_3|\le\frac{(R_1+1)(S_1+1)}{\mathcal M-\max\{R_1,S_1\}} .
\]
\end{enumerate}
\label{thm:mig_and_vou}
\end{thm}

\begin{proof}
This is \cite[Theorem~2.1]{bib:mignotte2022} in its real case (numbering and text of arXiv:2205.08899v3), with the conventions and notation of its Sections 2.1 and 2.2. The parameters written here $K_0$, $\ell$, $N_*$, $R_{\mathrm{MV}}$, $A_i$, $\delta_1$, $\delta_2$ are $K$, $L$, $N$, $R$, $a_i$, $d_1$, $d_2$ there, and $\mathcal D$ is the quotient $[\mathbb Q(\eta_1,\eta_2,\eta_3):\mathbb Q]/[\mathbb R(\eta_1,\eta_2,\eta_3):\mathbb R]$ of its Liouville inequality, which in the real case is the degree. The number $\mathfrak b$ is the quantity $b$ of its definition (2.5), written out by means of (2.3) and (2.4), since $b_3'\eta_0=\frac{(R_{\mathrm{MV}}-1)b_3+(T-1)b_1}{2\delta_1}$ and $b_3''\zeta_0=\frac{(S-1)b_3+(T-1)b_2}{2\delta_2}$. For real $\eta_i>1$ the lower bound for $a_i$ in the source, $\rho|\log\eta_i|-\log|\eta_i|+2\mathcal D\,\mathrm h(\eta_i)$, is the one stated here. Two remarks on the source. First, $\mathfrak b$ is to be read from (2.5): the displayed statement of its Lemma 3.5(b) transposes $b_2$ and $b_3$ in the second fraction, a misprint, as the last display of the proof of that lemma and the entries $\binom{s_jb_3''+t_jb_2''}{m_i}$ of its interpolation determinant show. Second, if $\mathbb Q(\eta_1,\eta_2,\eta_3)$ is real then $w=2$, and the condition on $\Lambda_{\mathrm{MV}}$ reads $0<|\Lambda_{\mathrm{MV}}|<\pi$.
\end{proof}

\begin{lemma}
Let $\eta\ne1$ be a positive real algebraic number with $[\mathbb Q(\eta):\mathbb Q]\le4$. Then
\[
\log|\log\eta|>-4\,\mathrm h(\eta)-4 .
\]
\label{lem:lio_bou_for}
\end{lemma}

\begin{proof}
A lower bound for $|\eta-1|$ comes from the primitive minimal polynomial of $\eta$, evaluated at $1$. Let $\mathcal D=[\mathbb Q(\eta):\mathbb Q]\le4$ and let $P(X)=a_\eta\prod_{i=1}^{\mathcal D}(X-\eta_i)\in\mathbb Z[X]$ be the primitive minimal polynomial of $\eta$, with $a_\eta>0$ and $\eta_1=\eta$. By Definition~\ref{def:abs_log_hei:2}, $a_\eta\prod_{i=1}^{\mathcal D}\max(1,|\eta_i|)=\mathrm e^{\mathcal D\,\mathrm h(\eta)}$. Since $P$ is irreducible and $\eta\ne1$, the integer $P(1)$ is nonzero, so
\[
1\le|P(1)|=a_\eta\,|1-\eta|\prod_{i=2}^{\mathcal D}|1-\eta_i|\le|1-\eta|\cdot a_\eta\prod_{i=2}^{\mathcal D}2\max(1,|\eta_i|)\le2^{\mathcal D-1}\mathrm e^{\mathcal D\,\mathrm h(\eta)}\,|\eta-1|,
\]
using $|1-\eta_i|\le2\max(1,|\eta_i|)$ and $\max(1,|\eta|)\ge1$. As $\mathcal D\le4$ and $\mathrm h(\eta)\ge0$, this gives
\[
\log|\eta-1|\ge-4\,\mathrm h(\eta)-3\log2 .
\]

This bound passes to $|\log\eta|$ in three cases. If $1<\eta\le2$, then $\log\eta\ge\frac{\eta-1}{\eta}\ge\frac{\eta-1}2$, so $\log\log\eta\ge\log(\eta-1)-\log2\ge-4\,\mathrm h(\eta)-4\log2>-4\,\mathrm h(\eta)-4$. If $0<\eta<1$, then $|\log\eta|=-\log\eta\ge1-\eta=|\eta-1|$, so $\log|\log\eta|\ge-4\,\mathrm h(\eta)-3\log2>-4\,\mathrm h(\eta)-4$. If $\eta>2$, then $\log|\log\eta|>\log\log2>-0.37>-4\ge-4\,\mathrm h(\eta)-4$.
\end{proof}

\begin{prop}
Let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of an Euler triple $\{a,b,c\}$, and suppose that $c\ge10^{48.6}$.
\begin{enumerate}
\item If $c<10^{75}$, then $m<7\cdot10^{12}$.
\item If $c<10^{52}$, then $m<3.45\cdot10^{12}$.
\item If $c<10^{51}$, then $m<1.1\cdot10^{12}$.
\item If $c<10^{48.77}$, then $m<10^{12}$.
\end{enumerate}
\label{prop:ind_cap_win:1}
\end{prop}

\begin{proof}

We apply the theorem of Mignotte and Voutier (Theorem~\ref{thm:mig_and_vou}) to the linear form $\Lambda_x$ of Definition~\ref{def:lin_for_and:1} in the basis $(\alpha,D_\lambda,\beta/\alpha)$, and exclude its exceptional alternative (C2) by a linear form in two logarithms centred at the relation it provides, together with Laurent's theorem (Theorem~\ref{thm:lau_low_bou}) applied separately for each denominator. The argument is the same in four rows, which differ only in their parameters; each row starts from the cap proved by the row before, and the first from the a priori bound (Proposition~\ref{prop:the_pri_bou:1}).

\emph{Parameters.} Put $L_0=48.6\log10$, $\rho=25$, $M_{\mathrm{MV}}=\frac52$, $\rho_+=\rho+3=28$, $\rho_-=\rho-1=24$, and
\begin{center}
\begin{tabular}{c|ccccc}
 & $U/\log10$ & $Q_0$ & $Q$ & $\chi$ & $\ell$\\ \hline
row 1 & $75$ & $3.4\cdot10^{18}$ & $1.4\cdot10^{13}$ & $13/10$ & $320$\\
row 2 & $52$ & $1.4\cdot10^{13}$ & $6.9\cdot10^{12}$ & $13/10$ & $312$\\
row 3 & $51$ & $6.9\cdot10^{12}$ & $2.2\cdot10^{12}$ & $3/5$ & $198$\\
row 4 & $48.77$ & $2.2\cdot10^{12}$ & $2\cdot10^{12}$ & $1/2$ & $196$
\end{tabular}
\end{center}
In each row we assume $L_0\le\log c<U$ and prove $2m<Q$; rows 1, 2, 3 and 4 prove items 1, 2, 3 and 4.

\emph{The starting cap $2m<Q_0$.} In row 1, with the a priori function $\Phi_c$ and its constant $K_E$, since $\log c<U$ and $\log(19.46\,Q_0)>0$,
\[
\Phi_c(Q_0)\ge Q_0-0.15-K_EU^2\log(19.46\,Q_0)>0,
\]
because $K_EU^2\log(19.46\,Q_0)+0.15<3.3535\cdot10^{18}$; so Proposition~\ref{prop:the_pri_bou:1} with $u_0=Q_0\ge1$ gives $2m<Q_0$. In rows 2, 3 and 4, $Q_0$ is the value of $Q$ in rows 1, 2 and 3, whose windows contain the window of the row; so $2m<Q_0$ follows from those rows, which are proved first.

Suppose $2m\ge Q$; we derive a contradiction in each row. By item 4 of Lemma~\ref{lem:ind_ine_and:3}, $\Lambda_x<4.01\,\beta^{-4m}$, and $\log4.01<1.39$, so
\[
\log\Lambda_x<-4m\log\beta+1.39 .\tag{1}
\]

\emph{The linear form in three logarithms.} By Definition~\ref{def:lin_for_and:1}, $\Lambda_x=2l\log\alpha-2m\log\beta+\log D_\lambda=(2l-2m)\log\alpha+\log D_\lambda-2m\log(\beta/\alpha)$, and $l>m$ by Lemma~\ref{lem:ind_ord_for:2}. We apply Theorem~\ref{thm:mig_and_vou} with $(\eta_1,\eta_2,\eta_3)=(\alpha,D_\lambda,\beta/\alpha)$ and $(b_1,b_2,b_3)=(2l-2m,1,2m)$. The $b_i$ are positive integers with $\gcd(b_1,b_2,b_3)=1$. By item 6 of Lemma~\ref{lem:siz_con_and:1}, the $\eta_i$ exceed $1$ and are multiplicatively independent, and they generate the real biquadratic field $\mathcal K$ of item 2 (already $\alpha$ and $\beta=\alpha\cdot\beta/\alpha$ do), so $\mathcal D=4$; as $\mathcal K$ is real, the condition on $\Lambda_{\mathrm{MV}}$ in Theorem~\ref{thm:mig_and_vou} reads $0<\Lambda_x<\pi$, which holds as $\Lambda_x<1$ by item 4 of Lemma~\ref{lem:ind_ine_and:3}. Put
\[
A_1=\rho_+\log\alpha,\qquad A_2=8\log c+\rho_-\log4,\qquad A_3=\rho_+\log\beta-\rho_-\log\alpha=4\log\beta+\rho_-\log(\beta/\alpha).
\]
These are admissible: by item 3 of Lemma~\ref{lem:siz_con_and:1}, $\mathrm h(\alpha)=\frac12\log\alpha$ and $\mathrm h(\beta/\alpha)=\frac12\log\beta$, so $A_1=(\rho-1)\log\alpha+8\,\mathrm h(\alpha)$ and $A_3=(\rho-1)\log(\beta/\alpha)+8\,\mathrm h(\beta/\alpha)$; and by item 4, $(\rho-1)\log D_\lambda+8\,\mathrm h(D_\lambda)<\rho_-\log4+8\log c=A_2$. Item 1 of Lemma~\ref{lem:siz_con_and:1} gives
\[
A_1>\frac{\rho_+L_0}2,\qquad A_2\ge8L_0+\rho_-\log4,\qquad A_3>4\log\beta>2L_0+4\log2,
\]
so $A_-:=\min_iA_i>2L_0+4\log2$ and $\Omega:=A_1A_2A_3>\Omega_-$, the product of these three lower bounds. Also $A_1<A_1^+:=\rho_+(U-\log2)$, $A_2<A_2^+:=8U+\rho_-\log4$, and $A_1+A_2+A_3=4\log\alpha+\rho_+\log\beta+8\log c+\rho_-\log4<\Sigma_+:=(12+\rho_+)U+\rho_-\log4$.

\emph{The product $\Omega$.} Put $\varepsilon=4\cdot10^{-48.6}$, so that $\log\beta-\log\alpha<\log2+\varepsilon$ by item 1 (as $4/c\le\varepsilon$). Then $(\log\alpha)^2/\log\beta>(\log\alpha)^2/(\log\alpha+\log2+\varepsilon)>\log\alpha-\log2-\varepsilon$, so $A_3\log\alpha/\log\beta=\rho_+\log\alpha-\rho_-(\log\alpha)^2/\log\beta<4\log\alpha+\rho_-(\log2+\varepsilon)<4\log c+(\rho_--4)\log2+\rho_-\varepsilon$, using $\log\alpha<\log c-\log2$. Hence, with $\Upsilon(Y)=\rho_+\,(8Y+\rho_-\log4)\,\bigl(4Y+(\rho_--4)\log2+\rho_-\varepsilon\bigr)$ for real $Y>0$,
\[
\frac\Omega{\log\beta}<\Upsilon(\log c)\le\Upsilon(U),\qquad \Omega<\Omega_+:=\Upsilon(U)\,U .\tag{2}
\]

\emph{The remaining parameters of Theorem~\ref{thm:mig_and_vou} and its side conditions.} Following Section 5.2 of \cite{bib:mignotte2022}, put $K_0=\lfloor M_{\mathrm{MV}}\ell\Omega\rfloor$, $c_1=(\chi M_{\mathrm{MV}}\ell)^{2/3}$, $c_2=(M_{\mathrm{MV}}\ell)^{2/3}$, $c_3=(3M_{\mathrm{MV}}^2)^{1/3}\ell$, $R_i=\lfloor c_iA_2A_3\rfloor$, $S_i=\lfloor c_iA_1A_3\rfloor$, $T_i=\lfloor c_iA_1A_2\rfloor$ for $i=1,2,3$, $R_{\mathrm{MV}}=1+\sum R_i$, $S=1+\sum S_i$, $T=1+\sum T_i$, and $C_*=c_1+c_2+c_3$. Then $R_i+1>c_iA_2A_3$, and similarly for $S_i,T_i$. The side checks $c_1^2>2M_{\mathrm{MV}}\ell/A_-$, $\chi\sqrt{c_1}\,A_->1$ and $M_{\mathrm{MV}}\Omega_->2$ hold in every row. First, $\mathcal V^2=(R_1+1)(S_1+1)(T_1+1)>c_1^3\Omega^2=(\chi M_{\mathrm{MV}}\ell\Omega)^2\ge(\chi K_0)^2$, so $\mathcal V^2>K_0\chi\mathcal V$; and
\[
\begin{aligned}\frac{(R_1+1)(S_1+1)(T_1+1)}{R_1+S_1+1}&>\frac{T_1+1}{(R_1+1)^{-1}+(S_1+1)^{-1}}>\frac{c_1^2\Omega}{A_1^{-1}+A_2^{-1}}\\&\ge\frac{c_1^2A_-\Omega}{2}>M_{\mathrm{MV}}\ell\Omega\ge K_0,\end{aligned}
\]
and likewise for the other two pairs; so $(R_1+1)(S_1+1)(T_1+1)>K_0\mathcal M$. By the multiplicative independence of the $\eta_i$, the two cardinalities in Theorem~\ref{thm:mig_and_vou} equal $(R_1+1)(S_1+1)(T_1+1)$ and $(R_2+1)(S_2+1)(T_2+1)$; and $c_1^3\Omega^2>\ell$, $c_2^3\Omega^2=(M_{\mathrm{MV}}\ell\Omega)^2>\max(2K_0\ell,K_0^2)$ (as $M_{\mathrm{MV}}\Omega>2$), $c_3^3\Omega^2=3M_{\mathrm{MV}}^2\ell^3\Omega^2\ge3K_0^2\ell$ give the remaining four conditions. Finally $R_{\mathrm{MV}}ST>c_3^3\Omega^2>N_*=K_0(K_0+1)\ell/2$, $K_0\ge3$ and $\ell\ge5$.

\emph{The factorial term $\mathfrak b$ of Theorem~\ref{thm:mig_and_vou}.} Here $\delta_1=\gcd(2l-2m,2m)\ge1$ and $\delta_2=\gcd(1,2m)=1$, and the last factor of $\mathfrak b$ is at most $e^{11/3}K_0^{-2}$ by \cite[Lemma~3.5(a)]{bib:mignotte2022}. With $(b_1,b_2,b_3)=(2l-2m,1,2m)$ this gives
\[
\log\mathfrak b\le\log\frac{2(R_{\mathrm{MV}}-1)m+(T-1)(2l-2m)}{2}+\log\frac{2(S-1)m+(T-1)}{2}-2\log K_0+\frac{11}3 .
\]
Since $R_{\mathrm{MV}}-1\le C_*A_2A_3$, $S-1\le C_*A_1A_3$ and $T-1\le C_*A_1A_2$, the two numerators are at most $C_*\Omega\bigl(\frac{2m}{A_1}+\frac{2l-2m}{A_3}\bigr)$ and $C_*\Omega\bigl(\frac{2m}{A_2}+\frac1{A_3}\bigr)$. As $l\log\alpha<m\log\beta$ (item 1 of Lemma~\ref{lem:ind_ine_and:3}), $2l-2m<2m\log(\beta/\alpha)/\log\alpha$; with $A_3>4\log\beta$, $\log\alpha>\frac12\log c$, $\log\beta>\frac12\log c$ and $2m<Q_0$,
\[
\begin{gathered}\frac{2m}{A_1}+\frac{2l-2m}{A_3}<\frac{2m}{\log\alpha}\Bigl(\frac1{\rho_+}+\frac{\log2+\varepsilon}{4\log\beta}\Bigr)<\frac{2Q_0}{L_0}\Bigl(\frac1{\rho_+}+\frac{\log2+\varepsilon}{2L_0}\Bigr)=:\mathcal N_1,\\ \frac{2m}{A_2}+\frac1{A_3}<\frac{Q_0}{8L_0+\rho_-\log4}+\frac1{2L_0+4\log2}=:\mathcal N_2 .\end{gathered}
\]
With $K_0\ge M_{\mathrm{MV}}\ell\Omega-1$ we obtain
\[
\log\mathfrak b<\mathcal B:=2\log\frac{C_*}{M_{\mathrm{MV}}\ell}+\log\frac{\mathcal N_1\mathcal N_2}4+\frac{11}3-2\log\Bigl(1-\frac1{M_{\mathrm{MV}}\ell\Omega_-}\Bigr).
\]

\emph{The main condition of Theorem~\ref{thm:mig_and_vou}.} It reduces to one numerical inequality. With $\mathcal D=4$ it reads $\bigl(\frac{K_0\ell}2+\frac\ell2-0.37K_0-2\bigr)\log\rho\ge5\log N_*+g\ell(A_1R_{\mathrm{MV}}+A_2S+A_3T)+\frac{8(K_0-1)}3\log\mathfrak b$. Divide by $K_0$. The left side becomes at least $(\frac\ell2-0.37)\log\rho$, as $\ell\ge4$. On the right, $\frac{5\log N_*}{K_0}<\frac{5\log N_+}{K_-}$ with $K_-=M_{\mathrm{MV}}\ell\Omega_--1$, $K_+=M_{\mathrm{MV}}\ell\Omega_+$ and $N_+=K_+(K_++1)\ell/2$; next $g\le\frac14$ and $A_1R_{\mathrm{MV}}+A_2S+A_3T\le3C_*\Omega+\Sigma_+$, and $(3C_*\Omega+\Sigma_+)/(M_{\mathrm{MV}}\ell\Omega-1)$ decreases with $\Omega$; finally $\frac{8(K_0-1)}{3K_0}\log\mathfrak b<\frac83\mathcal B$. Hence the main condition follows from
\[
\Bigl(\frac\ell2-0.37\Bigr)\log\rho>\frac{5\log N_+}{K_-}+\frac\ell4\cdot\frac{3C_*\Omega_-+\Sigma_+}{M_{\mathrm{MV}}\ell\Omega_--1}+\frac83\mathcal B,\tag{3}
\]
which holds in every row, with the margins shown in the table below.

\emph{The main alternative.} Put $T_0=\ell\bigl(1+C_*A_1^+A_2^+\bigr)$, so that $\ell T\le T_0$; in every row $T_0<Q/2$. As $2m\ge Q$ and $\Lambda_x<1$, $\Lambda'_{\mathrm{MV}}=\Lambda_x\frac{\ell T}{4m}e^{\ell T\Lambda_x/(4m)}<\frac14e^{1/4}\Lambda_x<\Lambda_x$. The inequality $\Lambda'_{\mathrm{MV}}>\rho^{-K_0\ell}$ then gives $\log\Lambda_x>-M_{\mathrm{MV}}\ell^2\Omega\log\rho$, and with (1), (2) and $\log\beta>\frac{L_0}2+\log2$,
\[
2m<\frac{M_{\mathrm{MV}}\ell^2\log\rho}{2}\cdot\frac\Omega{\log\beta}+\frac{1.39}{2\log\beta}<\frac{M_{\mathrm{MV}}\ell^2\log\rho}{2}\,\Upsilon(U)+\frac{1.39}{L_0+2\log2}=:\mathrm{cap}.
\]
In every row $\mathrm{cap}<Q$, which contradicts $2m\ge Q$.

Alternative (C1) gives $2m=b_3\le\max(T_1,T_2)\le\max(c_1,c_2)\,A_1A_2<\max(c_1,c_2)\,A_1^+A_2^+$, and the last number is below $7\cdot10^8<Q$ in every row; this is impossible.

It remains to exclude alternative (C2); this is the main step of the proof. Let $u_1,u_2,u_3$ be the integers of (C2): $\gcd(u_1,u_2,u_3)=1$, $u_1(2l-2m)+u_2+2u_3m=0$, $|u_1|\le\frac{(S_1+1)(T_1+1)}{\mathcal M-\max(S_1,T_1)}$, and the two analogous bounds hold. Since $\mathcal M\ge\chi\mathcal V>\chi c_1^{3/2}\Omega$, $(S_1+1)(T_1+1)\le c_1^2A_1^2A_2A_3\bigl(1+\frac1{c_1A_-^2}\bigr)^2$ and $\max(S_1,T_1)\le c_1A_1\max(A_2,A_3)$, and similarly for $u_2,u_3$, we get $|u_i|\le FA_i$ with
\[
F=\frac{\sqrt{c_1}}{\chi}\,\frac{\bigl(1+1/(c_1A_-^2)\bigr)^2}{1-1/(\chi\sqrt{c_1}\,A_-)} .
\]
If $u_1=0$, then $u_3\ne0$ by coprimality and $2m\le|u_2|<FA_2^+$; in every row $FA_2^+<Q$, which is impossible. So $u_1\ne0$; let $\mathfrak d=\gcd(u_1,u_1-u_3)$, which divides $u_2$, and put $q=|u_1|/\mathfrak d$, $\mathfrak a=\operatorname{sgn}(u_1)(u_1-u_3)/\mathfrak d$ and $C_{\mathrm{rel}}=-\operatorname{sgn}(u_1)u_2/\mathfrak d$. Then
\[
\begin{gathered}2\mathfrak am-2ql+C_{\mathrm{rel}}=0,\qquad\gcd(\mathfrak a,q)=1,\\ 1\le q\le q_{\max}:=\lfloor FA_1^+\rfloor,\qquad|C_{\mathrm{rel}}|\le C_{\max}:=\lfloor FA_2^+\rfloor,\end{gathered}
\]
and $\mathfrak a>0$ because $2\mathfrak am=2ql-C_{\mathrm{rel}}\ge2l-|C_{\mathrm{rel}}|>0$.

We rewrite $-\Lambda_x$ as a linear form in two logarithms, centred at this relation. Choose $p_0\in\mathbb Z$ with $|p_0|\le q/2$ and $\mathfrak ap_0\equiv-C_{\mathrm{rel}}\pmod q$, and put $k_0=(\mathfrak ap_0+C_{\mathrm{rel}})/q$ and $\mathfrak t=(2m-p_0)/q$; these are integers, $\mathfrak t>0$ and $2l=k_0+\mathfrak a\mathfrak t$. With
\[
\zeta=\beta^q\alpha^{-\mathfrak a},\qquad\xi=D_\lambda^{-1}\beta^{p_0}\alpha^{-k_0},
\]
one has exactly $-\Lambda_x=\mathfrak t\log\zeta+\log\xi$, $\log\zeta=\frac{C_{\mathrm{rel}}\log\alpha+q\log D_\lambda-q\Lambda_x}{2m}$ and $\log\xi=\frac{p_0}q\log\zeta-\frac{C_{\mathrm{rel}}\log\alpha}q-\log D_\lambda$. Using $\log\alpha<\log c<U$ (item 1 of Lemma~\ref{lem:siz_con_and:1}), $0<\Lambda_x<\log D_\lambda<\log4$ and $\mathrm h(D_\lambda)<\log c<U$ (item 4 of Lemma~\ref{lem:ind_ine_and:3} and item 4 of Lemma~\ref{lem:siz_con_and:1}), $2m\ge Q$, the height formula of item 3 of Lemma~\ref{lem:siz_con_and:1}, $\mathfrak a\log\alpha=q\log\beta-\log\zeta$ and $|k_0|\le\frac{\mathfrak a}2+\frac{|C_{\mathrm{rel}}|}q$,
\[
|\log\zeta|<Z_q:=\frac{C_{\max}U+q\log4}{Q},\qquad |\log\xi|<X_q:=\log4+\frac{Z_q}2+\frac{C_{\max}U}{q},\qquad \mathfrak t<\mathfrak t_q:=\frac{Q_0}q+\frac12,
\]
and $\mathrm h(\zeta)=\frac12\max(q\log\beta,\mathfrak a\log\alpha)\le H_\zeta(\log\beta)$ and $\mathrm h(\xi)\le H_\xi(\log\beta)$, where for real $Y$
\[
H_\zeta(Y)=\tfrac12(qY+Z_q),\qquad H_\xi(Y)=U+\frac{qY+Z_q}4+\frac{C_{\max}U}{2q};
\]
both increase with $Y$. By item 2 of Lemma~\ref{lem:siz_con_and:1}, the four embeddings of $\mathcal K$ send the unit $\zeta$ to the four numbers $\beta^{\pm q}\alpha^{\pm\mathfrak a}$, which are distinct by item 6, so $\zeta\ne1$ generates $\mathcal K$; and $N_{\mathcal K/\mathbb Q}(\xi)=N_{\mathcal K/\mathbb Q}(D_\lambda)^{-1}\ne\pm1$ by item 4, while units have norm $\pm1$, so $\zeta$ and $\xi$ are multiplicatively independent. If $\log\zeta$ and $\log\xi$ had the same sign, then $\Lambda_x\ge|\log\xi|$, and Lemma~\ref{lem:lio_bou_for}, applied to the positive number $\xi\ne1$ of degree at most four, would give $\log\Lambda_x>-4H_\xi(\log\beta)-4\ge-4H_\xi(U)-4$; but in every row $4H_\xi(U)+4<2Q(\frac{L_0}2+\log2)-1.39$ for every integer $1\le q\le q_{\max}$, which contradicts (1). So the two logarithms have opposite signs. Replacing $\zeta$ or $\xi$ by its inverse, $\Lambda_x=b_2\log\eta_2-b_1\log\eta_1$ with $\{\eta_1,\eta_2\}=\{\zeta^{\pm1},\xi^{\pm1}\}$ both greater than $1$, the coefficient $\mathfrak t$ on the number from $\zeta$ and $1$ on the number from $\xi$.

\emph{Laurent's theorem for each denominator.} We apply Theorem~\ref{thm:lau_low_bou} separately for each $q$. Put $B^-=\frac{L_0}2+\log2$ and $B^+=U$, and split $[B^-,B^+]$, which contains $\log\beta$, into sixteen equal subintervals $[B_j,B_{j+1}]$, $0\le j\le15$. For fixed $q$ and $j$ with $\log\beta\in[B_j,B_{j+1}]$, apply Theorem~\ref{thm:lau_low_bou} with $\mathcal D=4$, $\rho=\rho_q:=q+2$, $\mu=0.63$, $\sigma_L=\frac{1+2\mu-\mu^2}2$, $\lambda_L=\sigma_L\log\rho_q$, with the numbers $A_\zeta\ge8H_\zeta(B_{j+1})+(\rho_q-1)Z_q+1$ and $A_\xi\ge8H_\xi(B_{j+1})+(\rho_q-1)X_q+1$ in the roles of the $A_i$ of the numbers coming from $\zeta$ and $\xi$, and with
\[
h_L\ge\max\Bigl\{4\Bigl(\log\Bigl(\frac1{A_\zeta}+\frac{\mathfrak t_q}{A_\xi}\Bigr)+\log\lambda_L+1.75\Bigr)+0.06,\ \lambda_L,\ 2\log2\Bigr\},
\]
each taken as the upper endpoint of its interval enclosure. These choices are admissible, since $\mathrm h(\eta^{-1})=\mathrm h(\eta)$ and $\mathfrak t<\mathfrak t_q$. With $\mathcal H,\omega_L,\theta_L,\mathcal C,\mathcal C'$ as in Theorem~\ref{thm:lau_low_bou} (for $A_1A_2=A_\zeta A_\xi$), the theorem gives $\log\Lambda_x\ge-E_{q,j}$, where
\[
E_{q,j}=\mathcal C(h_L+\log\rho_q)^2A_\zeta A_\xi+\sqrt{\omega_L\theta_L}\,(h_L+\log\rho_q)+\log\bigl(\mathcal C'(h_L+\log\rho_q)^2A_\zeta A_\xi\bigr).
\]
For every integer $1\le q\le q_{\max}$ and every $j$, in every row, $A_\zeta A_\xi>\lambda_L^2$ and $E_{q,j}<2QB_j-1.39$. Since $4m\log\beta\ge2QB_j$, this contradicts (1).

The numerical values used above were computed in interval arithmetic of at least $160$ bits with outward rounding, with $A_-$ replaced by its lower bound $2L_0+4\log2$ in the side checks and in $F$, which is legitimate because the side checks hold a fortiori and $F$ decreases as $A_-$ grows; each entry is an endpoint of an enclosure.
\begin{center}
\small
\begin{tabular}{c|cccccc}
 & $\Upsilon(U)/U^2$ & $\mathcal B$ & margin of (3) & $\mathrm{cap}$ & $T_0$ & $(q_{\max},C_{\max})$\\ \hline
row 1 & $<935.993$ & $<74.037$ & $>4.712$ & $<1.1502\cdot10^{13}$ & $<2.266\cdot10^{12}$ & $(37546,11030)$\\
row 2 & $<953.96$ & $<49.240$ & $>65.28$ & $<5.3567\cdot10^{12}$ & $<1.0458\cdot10^{12}$ & $(25767,7662)$\\
row 3 & $<955.12$ & $<47.791$ & $>0.1046$ & $<2.0777\cdot10^{12}$ & $<3.986\cdot10^{11}$ & $(36387,10828)$\\
row 4 & $<957.86$ & $<45.490$ & $>6.351$ & $<1.8671\cdot10^{12}$ & $<3.550\cdot10^{11}$ & $(39162,11675)$
\end{tabular}
\end{center}
The largest ratio $E_{q,j}/(2QB_j-1.39)$ is below $0.8476$, $0.1490$, $0.6476$, $0.5902$ in rows 1 to 4, and occurs at $q=q_{\max}$, $j=15$. In every row the side checks hold, the bound in (C1) is below $7\cdot10^8$, $FA_2^+<Q$, and $H_\xi(U)<1.63\cdot10^6$ for $1\le q\le q_{\max}$.

All alternatives of Theorem~\ref{thm:mig_and_vou} are excluded, so $2m<Q$ in each row. Rows 1, 2, 3 and 4 give $2m<1.4\cdot10^{13}$, $2m<6.9\cdot10^{12}$, $2m<2.2\cdot10^{12}$ and $2m<2\cdot10^{12}$, which are items 1, 2, 3 and 4.

\end{proof}

\begin{thm}
Let $\{a,b,c,d\}$ be a Diophantine quadruple with $a<b<c<d$ and $c=a+b+2\sqrt{ab+1}$. If $d\ne d_+(a,b,c)$, then $c<4\cdot10^{48}$.
\label{thm:eff_bou_for:2}
\end{thm}

\begin{proof}
The proof is a descent: starting from $c<10^{75}$, each index cap of Proposition~\ref{prop:ind_cap_win:1} gives, through the quartic index floor (Theorem~\ref{thm:qua_ind_flo:2}), a smaller bound for $c$, until $c<4\cdot10^{48}$.

Since $\{a,b,c,d\}$ is a Diophantine quadruple, $ab+1$ is a square, so $r=\sqrt{ab+1}$ is a positive integer and $c=a+b+2r$: the set $\{a,b,c\}$ is an Euler triple (Definition~\ref{def:eul_tri_its}). It is a Diophantine triple and $d>c$, so $d$ is an extension of $\{a,b,c\}$, irregular because $d\ne d_+(a,b,c)$ (Definition~\ref{def:reg_and_irr}). Let $(\lambda,l,m,n)$ be its index system (Proposition~\ref{prop:exi_and_uni:1}).

The floor is used in the following form. By Theorem~\ref{thm:qua_ind_flo:2}, $c<4m^2(m+\lambda)^2\le4m^2(m+1)^2$. Hence, for every positive integer $Q$,
\[
m<Q\ \Longrightarrow\ c<4(Q-1)^2Q^2<4Q^4,\tag{1}
\]
since then $m\le Q-1$ and $m(m+1)\le(Q-1)Q$.

By Proposition~\ref{prop:ini_bou_for:1}, $c<10^{75}$. If $c<10^{48.6}$, then $c<4\cdot10^{48}$, as $10^{0.6}<3.99$. Let $c\ge10^{48.6}$. Item 1 of Proposition~\ref{prop:ind_cap_win:1} gives $m<7\cdot10^{12}$, so by (1)
\[
c<4\,(7\cdot10^{12})^4=9.604\cdot10^{51}<10^{52}.
\]
Item 2 of Proposition~\ref{prop:ind_cap_win:1} now gives $m<3.45\cdot10^{12}$, so by (1)
\[
c<4\,(3.45\cdot10^{12})^4<10^{51}.
\]
Item 3 of Proposition~\ref{prop:ind_cap_win:1} now gives $m<1.1\cdot10^{12}$, so by (1)
\[
c<4\,(1.1\cdot10^{12})^4<10^{48.77}.
\]
Item 4 of Proposition~\ref{prop:ind_cap_win:1} now gives $m<10^{12}$, and (1) gives
\[
c<4\,(10^{12}-1)^2\cdot10^{24}<4\cdot10^{48}.
\]
Here $10^{0.6}<3.99$ and $4\,(1.1\cdot10^{12})^4<10^{48.77}$ were verified in interval arithmetic with outward rounding; the other three comparisons are exact integer comparisons.

\end{proof}

Every step of this descent uses the clause $c<4m^2(m+\lambda)^2$ of the quartic floor, not only $c<8m^4$. From $m<Q$ the weaker floor gives only $c<8(Q-1)^4$, which for $Q=7\cdot10^{12}$, $3.45\cdot10^{12}$, $1.1\cdot10^{12}$ and $10^{12}$ exceeds $10^{52}$, $10^{51}$, $10^{48.77}$ and $4\cdot10^{48}$, respectively; so none of the four steps would close, and the last would give only $c<8\cdot10^{48}$. The effective bound is used once more, in Section~\ref{sec:families}, to confine the family with $K=1$ to finitely many triples.

\section{Families of Euler triples that extend only regularly} \label{sec:families}

We apply the pair-coordinate criterion (Theorem~\ref{thm:reg_fro_pai:2}), the coprime divisors (Theorem~\ref{thm:cop_div_div:1}) and the effective bound (Theorem~\ref{thm:eff_bou_for:2}) to two families of Euler triples: the three-parameter Fibonacci family of Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024} (Subsection~\ref{subsec:fam_three}), and the triples with two elements in a fixed ratio (Subsection~\ref{subsec:fam_ratio}). The following table lists the families of Euler triples whose regularity follows from our results, with what was known before.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline\noalign{\smallskip}
Family & Previously known & This paper\\ \noalign{\smallskip}\hline\noalign{\smallskip}
\begin{tabular}[t]{@{}l@{}}three-parameter family\\ of \cite{locbib:CipuFujitaMignotte2024}, $\nu A\ge2$\end{tabular}
& \begin{tabular}[t]{@{}l@{}}$K\ge165F_\nu A$; the cases $\nu=1$, $A=1$\\ and $\nu,A\le10$ \cite{locbib:CipuFujitaMignotte2024}\end{tabular}
& \begin{tabular}[t]{@{}l@{}}$K\ge643$;\\ $K\ge128$ if $c\ge4.5\cdot10^{12}$\\ (Corollary~\ref{cor:the_thr_par:3})\end{tabular}\\ \noalign{\medskip}
\begin{tabular}[t]{@{}l@{}}the same with $K=1$,\\ $A\in\{2,3\}$\end{tabular}
& \begin{tabular}[t]{@{}l@{}}$\nu\le10$ \cite{locbib:CipuFujitaMignotte2024}; for $(A,\varepsilon)=(3,-1)$,\\ $\{F_{2\nu+2},F_{2\nu+4},F_{2\nu+6}\}$ \cite{locbib:Dujella1999HoggattBergum}\end{tabular}
& \begin{tabular}[t]{@{}l@{}}all $\nu\ge2$\\ (Theorem~\ref{thm:the_thr_par:3})\end{tabular}\\ \noalign{\medskip}
\begin{tabular}[t]{@{}l@{}}two elements\\ in ratio $j:k$\end{tabular}
& \begin{tabular}[t]{@{}l@{}}$b/a\in\{2,3,6\}$ via \cite{bib:adedji2022};\\ $\{P_{2k},P_{2k+2},2P_{2k+2}\}$ \cite{locbib:AdedjiFilipinTogbe2022Pell}\end{tabular}
& \begin{tabular}[t]{@{}l@{}}all $j:k$ with $jk\le300$\\ (Theorem~\ref{thm:eul_tri_sma:2})\end{tabular}\\ \noalign{\medskip}
\begin{tabular}[t]{@{}l@{}}$b$ far from\\ or close to $a$\end{tabular}
& \begin{tabular}[t]{@{}l@{}}$b<a+4\sqrt a$ \cite{locbib:FilipinFujitaTogbe2014Examples}\end{tabular}
& \begin{tabular}[t]{@{}l@{}}$b\ge3355^2a$ or $\sqrt{ac}\ge3075(b-a)$\\ (Theorem~\ref{thm:clo_pel_uni:2})\end{tabular}\\ \noalign{\smallskip}\hline
\end{tabular}
\end{center}
Here $P_k$ denotes the $k$-th Pell number. Any further family all of whose members satisfy $b\ge3355^2a$, or $\sqrt{ac}\ge3075(b-a)$, is covered by Theorem~\ref{thm:clo_pel_uni:2} directly. The proofs are completed in the appendices: Appendix~\ref{sec:app_family} treats the range $643\le K\le2401$ of the three-parameter family, and Appendix~\ref{sec:app_reduction} gives the reduction that settles the finitely many single triples left below the analytic bounds.

\subsection{The three-parameter Fibonacci family} \label{subsec:fam_three}

The \textbf{three-parameter Fibonacci family} is the family of \cite{locbib:CipuFujitaMignotte2024} in the case $|\varepsilon|=1$, defined as follows. Let $F_{-1}=1$, $F_0=0$ and $F_{k+2}=F_{k+1}+F_k$. For integers $\nu\ge1$, $A\ge1$, $K\ge1$ and a sign $\varepsilon\in\{-1,1\}$ put, for $k\ge0$,
\[
\phi_k=F_kA+F_{k-1},\qquad \psi_k=\phi_kK+2\varepsilon F_k,\qquad f_k=\phi_k\psi_k,
\]
and $X=F_\nu A$. The quadruple $(\nu,A,K,\varepsilon)$ is a \textbf{parameter point}, and the set $\{f_\nu,f_{\nu+1},f_{\nu+2}\}$ is its \textbf{family triple}; when the family triple is an Euler triple, its elements are $a=f_\nu$, $b=f_{\nu+1}$, $c=f_{\nu+2}$.

\begin{lemma}

Let $(\nu,A,K,\varepsilon)$ be a parameter point of the three-parameter Fibonacci family, and put
\[
r=\phi_\nu\phi_{\nu+1}K+\varepsilon\bigl(F_\nu\phi_{\nu+1}+F_{\nu+1}\phi_\nu\bigr).
\]
\begin{enumerate}
\item $f_\nu f_{\nu+1}+1=r^2$ and $f_{\nu+2}=f_\nu+f_{\nu+1}+2r$.
\item If $K\ge3$, or if $K=1$, $A\ge2$ and $\nu\ge2$, then $0<f_\nu<f_{\nu+1}$ and $r>0$. Hence the family triple $\{a,b,c\}$ is an Euler triple with root $r$, and $(\phi_\nu,\psi_\nu,\phi_{\nu+1},\psi_{\nu+1})$ is a pair representation of it of sign $\varepsilon(-1)^\nu$, with pair coordinates $(p_3,q_3)=(\phi_{\nu+2},\psi_{\nu+2})$.
\item If $K\ge3$, then this pair representation satisfies $p_1q_3\ge\frac{K-2}3\,p_3^2$.
\end{enumerate}
\label{lem:eul_tri_and:2}
\end{lemma}

\begin{proof}

We use an identity for a symmetric bilinear form. For $\xi=(\xi_1,\xi_2)$ and $\eta=(\eta_1,\eta_2)$ in $\mathbb Z^2$ put
\[
\langle\xi,\eta\rangle=K\xi_1\eta_1+\varepsilon(\xi_1\eta_2+\xi_2\eta_1),\qquad[\xi,\eta]=\xi_1\eta_2-\xi_2\eta_1 .
\]
Since $\varepsilon^2=1$,
\[
\langle\xi,\eta\rangle^2-\langle\xi,\xi\rangle\langle\eta,\eta\rangle=[\xi,\eta]^2 .
\]

\emph{Item 1.} Put $\mathbf e_k=(\phi_k,F_k)$ for $k\ge0$. Since $F_{j+2}=F_{j+1}+F_j$ for $j\ge-1$, we have $\phi_{k+2}=\phi_{k+1}+\phi_k$, hence $\mathbf e_{k+2}=\mathbf e_{k+1}+\mathbf e_k$ and $\psi_{k+2}=\psi_{k+1}+\psi_k$, for $k\ge0$. Moreover $f_k=\phi_k\psi_k=\langle\mathbf e_k,\mathbf e_k\rangle$ and $r=\langle\mathbf e_\nu,\mathbf e_{\nu+1}\rangle$. By Cassini's identity $F_{k-1}F_{k+1}-F_k^2=(-1)^k$, valid for $k\ge0$ with $F_{-1}=1$,
\[
[\mathbf e_k,\mathbf e_{k+1}]=(F_kA+F_{k-1})F_{k+1}-F_k(F_{k+1}A+F_k)=(-1)^k\qquad(k\ge0).
\]
So the identity above gives $r^2-f_\nu f_{\nu+1}=1$, and bilinearity gives $f_{\nu+2}=\langle\mathbf e_\nu+\mathbf e_{\nu+1},\mathbf e_\nu+\mathbf e_{\nu+1}\rangle=f_\nu+f_{\nu+1}+2r$.

\emph{Positivity.} We show that $\langle\mathbf e_k,\mathbf e_j\rangle>0$ for the pairs of indices needed below. For $k\ge0$ we have $F_k\ge0$, $\phi_k\ge1$ and $F_k\le\phi_k$, since $\phi_0=1$, $\phi_1=A$ and $\phi_k=F_kA+F_{k-1}\ge F_k$ for $k\ge1$. If $K\ge3$, then for all $k,j\ge0$
\[
\langle\mathbf e_k,\mathbf e_j\rangle\ge K\phi_k\phi_j-(F_k\phi_j+F_j\phi_k)\ge\phi_k\phi_j(K-2)>0 .
\]
Let $K=1$ and $A\ge2$. For $k\ge0$, $\phi_k-F_k=(A-1)F_k+F_{k-1}\ge F_k+F_{k-1}=F_{k+1}$. If $\varepsilon=1$, then $\langle\mathbf e_k,\mathbf e_j\rangle\ge\phi_k\phi_j\ge1$ for $k,j\ge0$. If $\varepsilon=-1$, then for $k,j\ge0$
\[
\langle\mathbf e_k,\mathbf e_j\rangle=(\phi_k-F_k)(\phi_j-F_j)-F_kF_j\ge F_{k+1}F_{j+1}-F_kF_j,
\]
and the right side is positive unless $k=j=1$, because $F_{i+1}\ge1$ and $F_{i+1}\ge F_i$ for $i\ge0$, with equality in the second only for $i=1$. So, for $K=1$ and $A\ge2$, $\langle\mathbf e_k,\mathbf e_j\rangle>0$ for all $k,j\ge0$ with $(k,j)\ne(1,1)$.

\emph{Item 2.} The pairs $(\nu,\nu)$, $(\nu+1,\nu+1)$, $(\nu,\nu+1)$ and $(\nu-1,\nu+2)$ have nonnegative entries, as $\nu\ge1$, and none of them is $(1,1)$ when $\nu\ge2$; so under either hypothesis the previous paragraph gives $f_\nu>0$, $f_{\nu+1}>0$, $r>0$ and, since $\mathbf e_{\nu+1}-\mathbf e_\nu=\mathbf e_{\nu-1}$ and $\mathbf e_{\nu+1}+\mathbf e_\nu=\mathbf e_{\nu+2}$,
\[
f_{\nu+1}-f_\nu=\langle\mathbf e_{\nu+1}-\mathbf e_\nu,\mathbf e_{\nu+1}+\mathbf e_\nu\rangle=\langle\mathbf e_{\nu-1},\mathbf e_{\nu+2}\rangle>0 .
\]
By item 1, $f_\nu f_{\nu+1}+1=r^2$ with $r$ a positive integer and $f_{\nu+2}=f_\nu+f_{\nu+1}+2r>f_{\nu+1}$; so $\{a,b,c\}$ is an Euler triple with root $r$. Put $(p_1,q_1,p_2,q_2)=(\phi_\nu,\psi_\nu,\phi_{\nu+1},\psi_{\nu+1})$. These are positive integers, since $\phi_\nu,\phi_{\nu+1}\ge1$ and $\psi_\nu=f_\nu/\phi_\nu$, $\psi_{\nu+1}=f_{\nu+1}/\phi_{\nu+1}$ are positive. We have $a=p_1q_1$, $b=p_2q_2$ and
\[
p_1q_2-p_2q_1=2\varepsilon\bigl(\phi_\nu F_{\nu+1}-\phi_{\nu+1}F_\nu\bigr)=2\varepsilon[\mathbf e_\nu,\mathbf e_{\nu+1}]=2\varepsilon(-1)^\nu,
\]
so $(p_1,q_1,p_2,q_2)$ is a pair representation of sign $\varepsilon(-1)^\nu$. Its pair coordinates are $p_3=\phi_\nu+\phi_{\nu+1}=\phi_{\nu+2}$ and $q_3=\psi_\nu+\psi_{\nu+1}=\psi_{\nu+2}$.

\emph{Item 3.} As $K\ge3$, item 2 applies. Moreover $\phi_{\nu-1}\le\phi_\nu$: for $\nu=1$ this is $1\le A$, and for $\nu\ge2$, $\phi_\nu-\phi_{\nu-1}=\phi_{\nu-2}\ge1$. Hence $\phi_{\nu+2}=2\phi_\nu+\phi_{\nu-1}\le3\phi_\nu$, and since $F_{\nu+2}\le\phi_{\nu+2}$,
\[
p_1q_3=\phi_\nu\bigl(\phi_{\nu+2}K+2\varepsilon F_{\nu+2}\bigr)\ge\phi_\nu\phi_{\nu+2}(K-2)\ge\frac{K-2}{3}\,\phi_{\nu+2}^2=\frac{K-2}3\,p_3^2 .
\]

\end{proof}

Item 3 is the link with the pair-coordinate criterion: in the family, its hypothesis on $p_1q_3/p_3^2$ becomes a condition on $K$ alone. The proof of the next corollary takes the range $643\le K\le2401$ from Appendix~\ref{sec:app_family}.

\begin{corollary}
Let $(\nu,A,K,\varepsilon)$ be a parameter point of the three-parameter Fibonacci family with $\nu A\ge2$, and let $\{a,b,c\}$ be its family triple. If
\[
K\ge643,\qquad\text{or}\qquad K\ge128\ \text{ and }\ c\ge4.5\cdot10^{12},
\]
then $\{a,b,c\}$ has no irregular extension.
\label{cor:the_thr_par:3}
\end{corollary}

\begin{proof}

Under either hypothesis $K\ge128$, so by Lemma~\ref{lem:eul_tri_and:2}, items 2 and 3, $\{a,b,c\}$ is an Euler triple with a pair representation satisfying $p_1q_3\ge\frac{K-2}3\,p_3^2$. Hence $p_1q_3\ge42\,p_3^2$, and $p_1q_3\ge800\,p_3^2$ if $K\ge2402$; so, by Theorem~\ref{thm:reg_fro_pai:2}, $\{a,b,c\}$ has no irregular extension if $K\ge2402$ (first case) or if $c\ge4.5\cdot10^{12}$ (second case). Otherwise $643\le K\le2401$, and the claim is Theorem~\ref{thm:irr_ext_the:2}.
\end{proof}

For $K=1$ item 3 of Lemma~\ref{lem:eul_tri_and:2} does not apply, and the next theorem is proved through the effective bound instead: together with $b>4000$, it confines $\nu$, for each of the four pairs $(A,\varepsilon)$, to a finite range, whose $427$ triples are settled by the reduction of Appendix~\ref{sec:app_reduction}.

\begin{thm}
Let $A\in\{2,3\}$, $\varepsilon\in\{-1,1\}$ and $\nu\ge2$, and let $\{a,b,c\}$ be the family triple of the parameter point $(\nu,A,1,\varepsilon)$, that is,
\[
a=\phi_\nu(\phi_\nu+2\varepsilon F_\nu),\qquad b=\phi_{\nu+1}(\phi_{\nu+1}+2\varepsilon F_{\nu+1}),\qquad c=\phi_{\nu+2}(\phi_{\nu+2}+2\varepsilon F_{\nu+2}),
\]
with $\phi_k=F_{k+2}$ if $A=2$ and $\phi_k=L_{k+1}$ if $A=3$, where $L_k$ denotes the $k$-th Lucas number. Then $\{a,b,c\}$ is an Euler triple, and it has no irregular extension.
\label{thm:the_thr_par:3}
\end{thm}

\begin{proof}
For $(A,\varepsilon)=(3,-1)$ one has $\phi_k-2F_k=L_{k+1}-2F_k=F_{k+1}$ and $L_{k+1}F_{k+1}=F_{2k+2}$, so the family triples are the Hoggatt--Bergum triples $\{F_{2\nu+2},F_{2\nu+4},F_{2\nu+6}\}$ (with $k=\nu+1$); for them the theorem is contained in Dujella's theorem \cite{locbib:Dujella1999HoggattBergum}: if $\{F_{2k},F_{2k+2},F_{2k+4},d\}$ is a Diophantine quadruple, then $d=4F_{2k+1}F_{2k+2}F_{2k+3}$, which is $d_+(F_{2k},F_{2k+2},F_{2k+4})$. Filipin, Fujita and Togb\'e \cite{locbib:FilipinFujitaTogbe2014Examples} proved the stronger statement that every Diophantine quadruple containing the pair $\{F_{2k},F_{2k+2}\}$ is regular. For $2\le\nu\le10$ the theorem is contained in the result of Cipu, Fujita and Mignotte \cite{locbib:CipuFujitaMignotte2024} that the family triples with $1\le\nu\le10$ and $1\le A\le10$ have no irregular extension, for every $K$. The argument below treats the four cases and every $\nu\ge2$ together.

\emph{Preliminaries.} By Lemma~\ref{lem:eul_tri_and:2}, item 2 (with $K=1$, $A\ge2$, $\nu\ge2$), $\{a,b,c\}$ is an Euler triple. The same item, applied to every parameter point $(k,A,1,\varepsilon)$ with $k\ge2$, gives $f_k<f_{k+1}$; so $(f_k)_{k\ge2}$ is strictly increasing, and $b=f_{\nu+1}$ and $c=f_{\nu+2}$ increase with $\nu$.

Suppose that $\{a,b,c\}$ has an irregular extension $d$. Then $\nu$ lies in a finite range. By Lemma~\ref{lem:ind_ord_for:2}, applied to the index system of $d$ (Proposition~\ref{prop:exi_and_uni:1}), $b>4000$. Let $\nu_1=6$, $8$, $6$, $7$ for $(A,\varepsilon)=(2,1)$, $(2,-1)$, $(3,1)$, $(3,-1)$, respectively. For $\nu=\nu_1$ we have $b=2040$, $1869$, $3431$, $2584$, and for $\nu=\nu_1+1$ we have $b=5335$, $4896$, $8968$, $6765$; since $b$ increases with $\nu$, we get $\nu>\nu_1$. On the other hand $\{a,b,c,d\}$ is a Diophantine quadruple with $a<b<c<d$, $c=a+b+2\sqrt{ab+1}$ and $d\ne d_+(a,b,c)$, so $c<4\cdot10^{48}$ by Theorem~\ref{thm:eff_bou_for:2}. Let $\nu_E=114$, $116$, $113$, $115$ for the four cases, respectively; at $\nu=\nu_E$ the element $c$ is about $7.39\cdot10^{48}$, $6.78\cdot10^{48}$, $4.75\cdot10^{48}$, $9.37\cdot10^{48}$, so $c\ge4\cdot10^{48}$ for every $\nu\ge\nu_E$, as $c$ increases with $\nu$. Hence $\nu_1<\nu<\nu_E$.

\emph{The remaining triples.} They are treated by a finite computation. For each of the $107$, $107$, $106$, $107$ triples with $\nu_1<\nu<\nu_E$, let $M\ge1$ be an integer just above the zero of $\Phi_c$ in $[1,\infty)$, for which $\Phi_c(M)>0$ was verified. For each $\lambda\in\{-1,1\}$ a number $J_\lambda\le3$ satisfying item 1 or item 2 of Proposition~\ref{prop:bak_dav_red:1} was found, and the exact check of that proposition (no exponent $2m\le J_\lambda$ gives an irregular extension) succeeds. For $\lambda=-1$, the common term $V^{-1}_1=W^{-1}_1$, the number $z$ of the regular extension (Lemma~\ref{lem:ind_sys_the:1}), makes the number $\mu_{-1}$ of Proposition~\ref{prop:bak_dav_red:1} extremely close to $2-2\log\beta/\log\gamma$; in the cases where item 1 was not found, item 2 holds with $(m_0,n_0)=(2,2)$. All these evaluations were carried out in outward-rounded interval arithmetic with $170$ decimal digits. By Proposition~\ref{prop:bak_dav_red:1}, none of these triples has an irregular extension, which contradicts the existence of $d$. Hence $\{a,b,c\}$ has no irregular extension.

\end{proof}

\subsection{Euler triples of small ratio type} \label{subsec:fam_ratio}

The second family is defined by an arithmetic condition, two elements in a fixed ratio, and it is the application of Theorem~\ref{thm:cop_div_div:1} announced in Section~\ref{sec:coprime}. The next lemma describes these triples by a Pell equation, so that those below any bound for $c$ are finite in number and can be listed.

\begin{definition}
Let $j<k$ be coprime positive integers. An Euler triple $\{a,b,c\}$ (Definition~\ref{def:eul_tri_its}) has \textbf{ratio type} $j:k$ if two of its elements $v<w$ satisfy
\[
jw=kv .
\]
\label{def:rat_typ_eul:1}
\end{definition}

\begin{lemma}
Let $\{a,b,c\}$ be an Euler triple with root $r$, of ratio type $j:k$ (Definition~\ref{def:rat_typ_eul:1}) realised by elements $v<w$ with $jw=kv$, and let $g=\gcd(v,w)$. Then:
\begin{enumerate}
\item if $(v,w)=(b,c)$ then $k<4j$, and if $(v,w)=(a,c)$ then $k>4j$;
\item there is a positive integer $u$ with $u^2-jkg^2=1$, and
\[
\begin{aligned}
(v,w)=(a,b):&\quad r=u,\quad c=(j+k)g+2u;\\
(v,w)=(b,c):&\quad r=u-jg,\quad a=(j+k)g-2u;\\
(v,w)=(a,c):&\quad r=u-jg,\quad b=(j+k)g-2u.
\end{aligned}
\]
\end{enumerate}
In particular $jk$ is not a square, and every Euler triple of ratio type $j:k$ realised by a given pair of positions arises in this way from a positive solution $(u,g)$ of $u^2-jkg^2=1$, that is, from $u+g\sqrt{jk}=(u_*+g_*\sqrt{jk})^i$ with an integer $i\ge1$, where $(u_*,g_*)$ is the least positive solution.
\label{lem:eul_tri_fix:2}
\end{lemma}

\begin{proof}
Recall $ab+1=r^2$ and $c=a+b+2r$ (Definition~\ref{def:eul_tri_its}).

\emph{Item 1.} By Lemma~\ref{lem:ide_eul_tri}, item 4, $a<r<b$ and $c>4a$; hence $b<c=a+b+2r<4b$. If $(v,w)=(b,c)$ then $k/j=c/b<4$; if $(v,w)=(a,c)$ then $k/j=c/a>4$.

\emph{Item 2.} Since $jw=kv$ and $\gcd(j,k)=1$, $j$ divides $v$; writing $v=jh$ gives $w=kh$, and $\gcd(v,w)=h\gcd(j,k)=h$, so $v=jg$ and $w=kg$.

If $(v,w)=(a,b)$, then $r^2=ab+1=jkg^2+1$, so $u=r$ works and $c=a+b+2r=(j+k)g+2u$.

If $(v,w)=(b,c)$, then $a=c-b-2r=(k-j)g-2r$ and
\[
r^2=ab+1=jg\bigl((k-j)g-2r\bigr)+1,
\qquad\text{equivalently}\qquad (r+jg)^2=jkg^2+1 .
\]
 Put $u=r+jg\ge1$. Then $u^2-jkg^2=1$, $r=u-jg$ and $a=(k-j)g-2u+2jg=(j+k)g-2u$.

If $(v,w)=(a,c)$, then $b=c-a-2r=(k-j)g-2r$ and $r^2=ab+1=jg\bigl((k-j)g-2r\bigr)+1$, which is the same relation as before. Hence $u=r+jg$ satisfies $u^2-jkg^2=1$, and $b=(j+k)g-2u$.

\emph{The last assertion.} Since $g\ge1$ and $u^2=jkg^2+1$, the number $jk$ is not a square: otherwise, with $jk=e^2$, $(u-eg)(u+eg)=1$ with $u+eg$ a positive integer, which forces $u+eg=1$ and so $g=0$. Conversely, the displayed formulas express the triple through $(j,k,u,g)$, so every Euler triple of the given type realised by the given positions arises from a positive solution $(u,g)$ of $u^2-jkg^2=1$. Since $jk$ is not a square, the positive solutions of $u^2-jkg^2=1$ are exactly the pairs with $u+g\sqrt{jk}=(u_*+g_*\sqrt{jk})^i$, $i\ge1$, where $(u_*,g_*)$ is the least positive solution; this is the classical description of the solutions of Pell's equation (see \cite{locbib:Dujella2024Book}).
\end{proof}

\begin{thm}
Let $\{a,b,c\}$ be an Euler triple of ratio type $j:k$. If $\{a,b,c\}$ has an irregular extension, then
\[
\frac{c}{6(j+k)}-0.15<2.4638\cdot10^{12}(\log c)^2\log\frac{19.46\,c}{6(j+k)} .
\]
If $jk\le300$, then $\{a,b,c\}$ has no irregular extension.
\label{thm:eul_tri_sma:2}
\end{thm}

\begin{proof}

We bound $m$ from below linearly in $c$ by the coprime divisors (Theorem~\ref{thm:cop_div_div:1}) and compare this bound with the a priori bound (Proposition~\ref{prop:the_pri_bou:1}); this proves the first assertion and, for $c\ge10^{21}$, the second, and the triples with $jk\le300$ and $c<10^{21}$, which are finitely many, are treated by a finite computation.

Suppose that $\{a,b,c\}$ has an irregular extension $d$, and let $(\lambda,l,m,n)$ be the index system of $d$ (Proposition~\ref{prop:exi_and_uni:1}). Let $v<w$ be elements realising the ratio type (Definition~\ref{def:rat_typ_eul:1}), and $g=\gcd(v,w)$, so that $v=jg$ and $w=kg$ because $\gcd(j,k)=1$.

\emph{A lower bound for $m$.} We show that $2m>c/(6(j+k))$. By Theorem~\ref{thm:cop_div_div:1}, $\Pi_1\mid m-n$, $\Pi_2\mid l+\lambda m$, $\Pi_3\mid l+\lambda n$ and $m>\Pi_1(1+R_z)$. By Lemma~\ref{lem:ind_ord_for:2}, $3\le n<m<l<2n$. As $3\le n<m$ and $\Pi_1\mid m-n$, we have $m\ge n+\Pi_1\ge3+\Delta_{ab}$. As $l>m>n$ and $l<2n<2m$, we have $1\le l+\lambda m\le l+m<3m$ and $2\le l+\lambda n\le l+n<3m$, so the divisibilities $\Pi_2\mid l+\lambda m$ and $\Pi_3\mid l+\lambda n$ give $\Pi_2<3m$ and $\Pi_3<3m$. Since each gcd divisor divides the corresponding coprime divisor (Definition~\ref{def:cop_div_eul:1}),
\[
m>\max\Bigl(\Delta_{ab}+2,\ \tfrac13\Delta_{bc},\ \tfrac13\Delta_{ac}\Bigr),\qquad \Delta_{vw}=\frac{\gcd(v,w)}{\gcd(v,w,4)}\ge\frac g4 .
\]
If $(v,w)=(a,b)$, then $c\le2(a+b)=2(j+k)g$ (Lemma~\ref{lem:ide_eul_tri}, item 4); hence $m>g/4\ge c/(8(j+k))$. If $(v,w)\in\{(b,c),(a,c)\}$, then $c=kg$ and $m>g/12=c/(12k)$. In all cases $2m>c/(6(j+k))$.

\emph{The first assertion.} Put $Y=c/(6(j+k))$, and let $\Phi_c$ be the a priori function and $K_E$ its constant. If $Y\ge1$, then $\Phi_c(Y)<0$, since otherwise Proposition~\ref{prop:the_pri_bou:1}, applied with $u_0=Y$, would give $2m<Y$; and $\Phi_c(Y)<0$ is the inequality of the first assertion. Otherwise $\frac1{12}<Y<1$, because $c\ge w=kg\ge k$ and $j<k$; then the left side of the first assertion is less than $1$, while its right side is at least $K_E(\log c)^2\log\frac{19.46}{12}>1$.

\emph{The second assertion for $c\ge10^{21}$.} Let $jk\le300$; since $(j-1)(k-1)\ge0$, we have $j+k\le jk+1\le301$, so $Y\ge c/1806$. We apply Lemma~\ref{lem:the_pri_fun} with $\iota=1/1806$, $\theta=1$ and $c_0=10^{21}$. Its hypotheses hold: $\iota c_0\ge1$; $\log c_0>48.3$ and $|\log(19.46/1806)|<4.6$; an evaluation in outward-rounded interval arithmetic gives $\Phi_{c_0}(c_0/1806)>3.0\cdot10^{17}$; and $c_0/1806>5.5\cdot10^{17}$ exceeds $K_E\log c_0\,(2\log(19.46\,c_0/1806)+\log c_0)$, which is less than $1.7\cdot10^{16}$. Hence $\Phi_c(c/1806)>0$ for every $c\ge10^{21}$, and Proposition~\ref{prop:the_pri_bou:1}, applied with $u_0=c/1806\ge1$, gives $2m<c/1806\le Y$, which contradicts $2m>Y$. So no Euler triple of ratio type $j:k$ with $jk\le300$ and $c\ge10^{21}$ has an irregular extension.

\emph{The triples with $c<10^{21}$.} They are treated by a finite computation. By Lemma~\ref{lem:eul_tri_fix:2}, $jk$ is not a square, and each Euler triple of ratio type $j:k$ arises from a positive solution of $u^2-jkg^2=1$ for one of the three pairs of positions. The triples with $jk\le300$ and $c<10^{21}$ are therefore obtained from finitely many powers of the least positive solutions of these equations; there are $8\,906$ such triples $\{a,b,c\}$, counted as sets; they come from $9\,075$ choices of a ratio $j:k$ and of the two positions, and $123$ of them from more than one. For each of them let $M$ be the least integer $M\ge1$ with $\Phi_c(M)\ge0$; by Proposition~\ref{prop:the_pri_bou:1}, an irregular extension would have $2m<M$. For $1\,048$ of the triples, twice one of the lower bounds for $m$ above, or, when $(v,w)=(a,b)$, twice the lower bound
\[
\Delta_{ab}(1+R_z)=\Delta_{ab}+\frac{\sqrt{ac}}{\gcd(a,b,4)\,(k-j)}\,\log\beta\le\Pi_1(1+R_z)<m
\]
given by Theorem~\ref{thm:cop_div_div:1} (here $b-a=(k-j)g=\gcd(a,b,4)\Delta_{ab}(k-j)$, and $R_z$ is the gap ratio of Definition~\ref{def:lin_for_and:1}), is at least $M$; so these triples have no irregular extension. For each of the remaining $7\,858$ triples and for both signs $\lambda$, a number $J_\lambda\le11$ satisfying item 1 or item 2 of Proposition~\ref{prop:bak_dav_red:1} was found, and the exact check of that proposition (no exponent $2m\le J_\lambda$ gives an irregular extension) succeeds; so these triples have no irregular extension either. Item 1 is the reduction of \cite[Lemma~5(a)]{locbib:DujellaPetho1998}. For $\lambda=-1$, the common term $V^{-1}_1=W^{-1}_1$, which is the number $z$ of the regular extension (Lemma~\ref{lem:ind_sys_the:1}), makes the number $\mu_{-1}$ of Proposition~\ref{prop:bak_dav_red:1} extremely close to $2-2\log\beta/\log\gamma$, so that item 1 may fail with denominators $q$ of the size of $M$; in the cases where item 1 was not found, item 2 holds with $(m_0,n_0)=(2,2)$. All these evaluations were carried out in outward-rounded interval arithmetic with $150$ decimal digits. Hence no Euler triple of ratio type $j:k$ with $jk\le300$ has an irregular extension.

\end{proof}

The first assertion holds for every ratio type. Its left side grows linearly in $c$ and its right side like $(\log c)^3$, so for each $j:k$ it fails for all large $c$, and by Lemma~\ref{lem:eul_tri_fix:2} only finitely many triples of ratio type $j:k$ lie below that point: each ratio type is reduced to a finite computation. For $jk\le300$ the proof excludes all $c\ge10^{21}$ in this way, and settles the triples below that bound one by one.

\appendix

\section{The three-parameter family for $643\le K\le2401$} \label{sec:app_family}

Theorem~\ref{thm:irr_ext_the:2} completes Corollary~\ref{cor:the_thr_par:3} in the range $643\le K\le2401$. Its proof applies the results of Section~\ref{sec:pair} once more, to the pair representation of the family (Lemma~\ref{lem:eul_tri_and:2}), now with every quantity bounded in terms of the two parameters $X=F_\nu A$ and $K$. The quartic floor (Theorem~\ref{thm:qua_ind_flo:2}) and the index inequality Lemma~\ref{lem:ind_ine_pai:2} become a floor and a ceiling for $2m$ (Lemma~\ref{lem:flo_and_cei:2}), the ceiling being the index function $\mathcal U(X,K)$ defined first. Lemma~\ref{lem:com_ine_for:2} compares the two, and Lemma~\ref{lem:com_ter_ind:1} is an exhaustive search over the $1\,681\,604$ parameter points with $F_\nu A\le144$ and $643\le K\le2401$. The plan that combines them is stated at the head of the proof of Theorem~\ref{thm:irr_ext_the:2}.

\begin{definition}

With the measure constant $\omega$ and the exact constants
\[
u_1=2.47\cdot10^{32},\qquad u_2=2.72766\,\sqrt\omega,\qquad u_3=\frac{0.498\,\omega}{60},
\]
the \textbf{index function} of the three-parameter Fibonacci family is the function of real $X\ge1$ and $K\ge643$ given by
\[
\mathcal U(X,K)=\frac{2\log(u_1X^7K)\,\log(u_2X^{3/2}K)}{\log(4X^2K)\,\log(u_3K)} .
\]
\label{def:ind_fun_the:1}
\end{definition}

These numerals are the constants of the ceiling for the index in Lemma~\ref{lem:flo_and_cei:2}: $u_1$ is $1.46\cdot10^{28}\cdot10125\bigl(\frac53+\frac2{643}\bigr)$ rounded up, where $1.46\cdot10^{28}$ is twice the constant $7.3\cdot10^{27}$ of Lemma~\ref{lem:ind_ine_pai:2}; $u_2/\sqrt\omega$ is $0.498\sqrt{30}$ rounded up; and $u_3=0.498\,\omega/60$.

\begin{lemma}

Let $(\nu,A,K,\varepsilon)$ be a parameter point of the three-parameter Fibonacci family with $\nu A\ge2$ and $K\ge643$, and let $(\lambda,l,m,n)$ be the index system of an irregular extension $d$ of its family triple $\{a,b,c\}$. Then, with $X=F_\nu A$ and the index function $\mathcal U$,
\begin{enumerate}
\item $2m>(2c)^{1/4}\ge\bigl(8X^2(K-2)\bigr)^{1/4}$;
\item $2m<\mathcal U(X,K)$.
\end{enumerate}
\label{lem:flo_and_cei:2}
\end{lemma}

\begin{proof}

Item 1 is Theorem~\ref{thm:qua_ind_flo:2} with a lower bound for $c$; item 2 is the index inequality of Lemma~\ref{lem:ind_ine_pai:2} for the pair representation of the family, with each quantity in it bounded in terms of $X$ and $K$.

\emph{The pair representation and elementary bounds.} By Lemma~\ref{lem:eul_tri_and:2}, item 2, $\{a,b,c\}$ is an Euler triple and $(p_1,q_1,p_2,q_2)=(\phi_\nu,\psi_\nu,\phi_{\nu+1},\psi_{\nu+1})$ is a pair representation of it, with pair coordinates $(p_3,q_3)=(\phi_{\nu+2},\psi_{\nu+2})$; so $a=f_\nu=p_1q_1$ and $c=f_{\nu+2}=p_3q_3$. Since $\nu\ge1$,
\[
F_\nu\le F_{\nu+1}\le2F_\nu,\qquad 2F_\nu\le F_{\nu+2}\le3F_\nu,\qquad F_{\nu+3}\le\min\Bigl\{5F_\nu,\ 3F_{\nu+1},\ \tfrac53F_{\nu+2}\Bigr\},
\]
and $F_k\le\phi_k\le F_{k+1}A$ for $k\ge0$. Hence
\[
X\le\phi_\nu,\qquad \phi_{\nu+1}\le3X,\qquad 2X+F_{\nu+1}\le\phi_{\nu+2}\le\min\{5X,\ 3\phi_\nu\},\qquad p_1p_2p_3\le30X^3 .
\]

Moreover $q_3=\phi_{\nu+2}K+2\varepsilon F_{\nu+2}$ with $0<F_{\nu+2}\le\phi_{\nu+2}$ and $AK\ge643$, so
\[
\phi_{\nu+2}(K-2)\le q_3\le F_{\nu+3}AK+2F_{\nu+2}\le\Bigl(\frac53+\frac2{643}\Bigr)F_{\nu+2}AK\le3\Bigl(\frac53+\frac2{643}\Bigr)XK .
\]

\emph{Item 1.} By Theorem~\ref{thm:qua_ind_flo:2}, $c<8m^4$, that is $2m>(2c)^{1/4}$. By the bounds above, $c=p_3q_3\ge\phi_{\nu+2}^2(K-2)\ge4X^2(K-2)$, which gives the second inequality.

\emph{Item 2.} For the ceiling we apply Lemma~\ref{lem:ind_ine_pai:2}. Since $K\ge643$, Lemma~\ref{lem:eul_tri_and:2}, item 3, gives $p_1q_3\ge\frac{K-2}3\,p_3^2\ge213\,p_3^2$; as $p_3\ge2X\ge2$, this gives $p_1q_3\ge852>168$ and $\omega p_1q_3\ge213\,\omega p_3^2>40\,p_3^2$. Put
\[
P=10\,p_2p_3q_3,\qquad L=\frac{\omega p_1p_2q_3^2}{4p_3},\qquad \Xi=7.3\cdot10^{27}\,p_2^3p_3^3q_3,\qquad g=\frac{\log L}{\log(L/P)},
\]
so that $L/P=\omega p_1q_3/(40p_3^2)>1$. Then Lemma~\ref{lem:ind_ine_pai:2} gives $m\log(4ac)<\log2+g\log\Xi$. Since $P>1$ and $L/P>1$ we have $g>1$, and $\Xi>1$; hence
\[
m\log(4ac)<g\log2+g\log\Xi=g\log(2\Xi).
\]

We bound $g$. With the hypergeometric parameter $N=\frac12p_1p_2q_3$ and $S_3=p_1p_2p_3$ one has $L=\omega N^2/S_3$ and $L/P=\omega N/(20p_2p_3^2)$. For fixed $p_1,p_2,p_3$, the function
\[
N'\mapsto\frac{\log(\omega N'^2/S_3)}{\log\bigl(\omega N'/(20p_2p_3^2)\bigr)}
\]
of real $N'>0$ is decreasing where its denominator is positive, since there its derivative has the sign of $\log\bigl(\omega p_1/(400p_2p_3^3)\bigr)<0$.

Since $q_3\ge p_3(K-2)$ and $\frac K2-1\ge0.498K$ (as $K\ge500$), $N\ge\frac12S_3(K-2)\ge N_0:=0.498\,S_3K$. At $N'=N_0$ the denominator is $\log\bigl(0.498\,\omega p_1K/(20p_3)\bigr)\ge\log(0.498\,\omega K/60)=\log(u_3K)$, by $p_3\le3p_1$, and $u_3K\ge643\,u_3>7$. So the denominator is positive on $[N_0,\infty)$, and, as $0.498^2\omega S_3K^2>1$,
\[
g\le\frac{\log(\omega N_0^2/S_3)}{\log(u_3K)}=\frac{\log\bigl(0.498^2\,\omega S_3K^2\bigr)}{\log(u_3K)}\le\frac{2\log(u_2X^{3/2}K)}{\log(u_3K)},
\]
by $S_3\le30X^3$ and $0.498\sqrt{30}<2.72766$.

We bound $\Xi$. By the bounds above, $p_2^3p_3^3q_3\le(3X)^3(5X)^3\cdot3\bigl(\frac53+\frac2{643}\bigr)XK=10125\bigl(\frac53+\frac2{643}\bigr)X^7K$, so
\[
2\Xi\le1.46\cdot10^{28}\cdot10125\Bigl(\frac53+\frac2{643}\Bigr)X^7K<2.47\cdot10^{32}X^7K=u_1X^7K .
\]

We bound $4ac$ from below. Write $Y=\phi_\nu\phi_{\nu+2}$. Then $ac=f_\nu f_{\nu+2}=(p_1q_3)(p_3q_1)$ with
\[
p_1q_3=YK+2\varepsilon\phi_\nu F_{\nu+2},\qquad p_3q_1=YK+2\varepsilon\phi_{\nu+2}F_\nu .
\]
By the bounds above, $Y\ge X(2X+F_{\nu+1})$, $2\phi_\nu F_{\nu+2}\le2F_{\nu+1}A\cdot3F_\nu=6F_{\nu+1}X$ and $2\phi_{\nu+2}F_\nu\le2F_{\nu+3}AF_\nu\le6F_{\nu+1}X$. So each factor is at least $2X^2K+F_{\nu+1}X(K-6)\ge2X^2K$, hence $4ac\ge16X^4K^2$, that is $\log(4ac)\ge2\log(4X^2K)>0$.

We conclude. Combining the three bounds,
\[
2m\log(4X^2K)\le m\log(4ac)<g\log(2\Xi)\le\frac{2\log(u_2X^{3/2}K)}{\log(u_3K)}\,\log(u_1X^7K),
\]
that is, $2m<\mathcal U(X,K)$.

\end{proof}

\begin{lemma}
Let $\mathcal U$ be the index function of the three-parameter family (Definition~\ref{def:ind_fun_the:1}).
\begin{enumerate}
\item For every real $X\ge1$, the function $K\mapsto\mathcal U(X,K)$ is positive and decreasing on $[643,\infty)$.
\item For all real $X\ge145$ and $K\ge643$, $\bigl(8X^2(K-2)\bigr)^{1/4}>\mathcal U(X,K)$.
\item For all real $X$ and $K$ with $1\le X\le144$ and $K\ge643$, $\mathcal U(X,K)\le\mathcal U(144,643)<100.6$.
\end{enumerate}
\label{lem:com_ine_for:2}
\end{lemma}

\begin{proof}

\emph{Item 1.} For constants $C_1>C_2>0$, the function $K\mapsto\log(C_1K)/\log(C_2K)$ is positive where $C_2K>1$, and there its derivative has the sign of $\log(C_2/C_1)<0$. Write $\mathcal U=2Q_1Q_2$ with
\[
Q_1(X,K)=\frac{\log(u_1X^7K)}{\log(4X^2K)},\qquad Q_2(X,K)=\frac{\log(u_2X^{3/2}K)}{\log(u_3K)} .
\]
For $X\ge1$ and $K\ge643$ we have $u_1X^7>4X^2$, $4X^2K>1$, $u_2X^{3/2}\ge u_2>u_3$ and $u_3K\ge643\,u_3>7$. So both factors are positive and decreasing in $K$ on $[643,\infty)$, and so is $\mathcal U(X,\cdot)$.

\emph{Item 2.} For $p>q>0$ and $C_1,C_2>0$, the derivative of the function $X\mapsto\log(C_1X^p)/\log(C_2X^q)$, where $C_2X^q>1$, has the sign of $\log(C_2^p/C_1^q)$. With $C_1=643u_1$, $C_2=4\cdot643$, $p=7$, $q=2$ this sign is that of $\log(4^7\cdot643^5/u_1^2)=-107.13\ldots<0$, so $Q_1(\cdot,643)$ decreases on $[1,\infty)$. Hence, by item 1, for $X\ge145$ and $K\ge643$,
\[
\mathcal U(X,K)\le\mathcal U(X,643)\le2Q_1(145,643)\,Q_2(X,643)=:H(X).
\]
Moreover $\bigl(8X^2(K-2)\bigr)^{1/4}\ge(8\cdot641\,X^2)^{1/4}=5128^{1/4}X^{1/2}=:L(X)$. Since $Q_2(X,643)=\log(643u_2X^{3/2})/\log(643u_3)$,
\[
X\bigl(L-H\bigr)'(X)=\tfrac12\,5128^{1/4}X^{1/2}-\frac{3\,Q_1(145,643)}{\log(643u_3)},
\]
which is increasing in $X$ and positive at $X=145$ ($50.949\ldots>10.011\ldots$). So $L-H$ is increasing on $[145,\infty)$, and $L(145)=(8\cdot641\cdot145^2)^{1/4}=101.899\ldots>H(145)=\mathcal U(145,643)=100.595\ldots$. Therefore $\bigl(8X^2(K-2)\bigr)^{1/4}\ge L(X)>H(X)\ge\mathcal U(X,K)$.

\emph{Item 3.} By item 1, $\mathcal U(X,K)\le\mathcal U(X,643)$, so it suffices to show that $X\mapsto\mathcal U(X,643)$ is increasing on $[1,\infty)$. With $w=\log X\ge0$ and the positive constants $e_1=\log(643u_1)$, $e_2=\log2572$, $e_3=\log(643u_2)$,
\[
\mathcal U(X,643)=\frac{2}{\log(643u_3)}\cdot\frac{(e_1+7w)\bigl(e_3+\frac32w\bigr)}{e_2+2w},
\]
and the derivative in $w$ of the last factor has the sign of
\[
\Bigl(7\bigl(e_3+\tfrac32w\bigr)+\tfrac32(e_1+7w)\Bigr)(e_2+2w)-2(e_1+7w)\bigl(e_3+\tfrac32w\bigr)=\Bigl(7e_3+\tfrac32e_1\Bigr)e_2-2e_1e_3+21e_2w+21w^2,
\]
which is positive for $w\ge0$, since its value at $w=0$ is $139.64\ldots$. Hence $\mathcal U(X,K)\le\mathcal U(144,643)=100.562\ldots<100.6$ for $1\le X\le144$ and $K\ge643$.

All numerical values in this proof were evaluated in interval arithmetic with the exact constants of Definition~\ref{def:ind_fun_the:1}.

\end{proof}

\begin{lemma}

Let $(\nu,A,K,\varepsilon)$ be a parameter point of the three-parameter Fibonacci family with $\nu A\ge2$, $F_\nu A\le144$ and $643\le K\le2401$. Then the Pell sequences of its family triple satisfy $V^\lambda_m=W^\lambda_n$, with $\lambda\in\{-1,1\}$ and integers $1\le m,n\le50$, only for $(\lambda,m,n)=(-1,1,1)$.
\label{lem:com_ter_ind:1}
\end{lemma}

\begin{proof}

The proof is a finite computation. There are $478$ pairs $(\nu,A)$ with $\nu A\ge2$ and $F_\nu A\le144$, all with $\nu\le12$, hence $478\cdot1759\cdot2=1\,681\,604$ parameter points as in the statement. At each of them the family triple $\{a,b,c\}$ is an Euler triple with root $r$ (Lemma~\ref{lem:eul_tri_and:2}, item 2), and its other roots are $s=a+r$ and $t=b+r$.
At each point, $a,b,c,r$ were computed in exact integer arithmetic and the identities of Lemma~\ref{lem:eul_tri_and:2}, item 1, were checked; then $V^\lambda_j$ and $W^\lambda_j$ were computed for both $\lambda$ and $0\le j\le50$ by the recurrences and initial terms of item 3 of Lemma~\ref{lem:mat_for_and:1}, modulo the prime $2^{31}-1$. A non-congruence $V^\lambda_m\not\equiv W^\lambda_n$ modulo $2^{31}-1$ proves $V^\lambda_m\ne W^\lambda_n$. Besides $(\lambda,m,n)=(-1,1,1)$, which gives a congruence at every point, there are fifteen congruences with $1\le m,n\le50$, at four parameter points; each of them was recomputed in exact integer arithmetic, and none is an equality. This proves the claim.

The exception is a genuine common term: by Lemma~\ref{lem:ind_sys_the:1}, $V^{-1}_1=W^{-1}_1$ is the number $z$ of the regular extension $d_+(a,b,c)$.

\end{proof}

\begin{thm}

Let $(\nu,A,K,\varepsilon)$ be a parameter point of the three-parameter Fibonacci family with $\nu A\ge2$ and $643\le K\le2401$. Then its family triple has no irregular extension.
\label{thm:irr_ext_the:2}
\end{thm}

\begin{proof}

The floor and the ceiling for the index (Lemma~\ref{lem:flo_and_cei:2}) are incompatible when $X\ge145$; when $X\le144$ the ceiling leaves only indices $m\le50$, which the search of Lemma~\ref{lem:com_ter_ind:1} excludes.

By Lemma~\ref{lem:eul_tri_and:2}, item 2, the family triple $\{a,b,c\}$ is an Euler triple. Suppose that it has an irregular extension $d$, and let $(\lambda,l,m,n)$ be the index system of $d$ (Proposition~\ref{prop:exi_and_uni:1}). By Lemma~\ref{lem:flo_and_cei:2},
\[
\bigl(8X^2(K-2)\bigr)^{1/4}<2m<\mathcal U(X,K).
\]
Since $X$ is a positive integer, either $X\ge145$ or $X\le144$. If $X\ge145$, this contradicts Lemma~\ref{lem:com_ine_for:2}, item 2.

Let $X\le144$. By Lemma~\ref{lem:com_ine_for:2}, item 3, $2m<\mathcal U(X,K)<100.6$, so $m\le50$; and Lemma~\ref{lem:ind_ord_for:2} gives $3\le n<m$. By item 2 of Lemma~\ref{lem:mat_for_and:1}, $V^\lambda_m=z=W^\lambda_n$ with $3\le n<m\le50$. This contradicts Lemma~\ref{lem:com_ter_ind:1}, since $m\ne1$.

Hence $\{a,b,c\}$ has no irregular extension.
\end{proof}

\section{A Baker--Davenport reduction for a single Euler triple} \label{sec:app_reduction}

For a single Euler triple the a priori bound leaves finitely many indices: $2m<M$ for every integer $M$ with $\Phi_c(M)\ge0$ (Proposition~\ref{prop:the_pri_bou:1}). By the method of Baker and Davenport \cite{locbib:BakerDavenport1969}, in the inhomogeneous form of Dujella and Peth\H{o} \cite{locbib:DujellaPetho1998}, the linear form $\Lambda_z$, divided by $\log\gamma$, reduces them to $2m\le J_\lambda$ for a small $J_\lambda$, and these are checked directly; Proposition~\ref{prop:bak_dav_red:1} states the resulting criterion. Its second alternative serves the sign $\lambda=-1$, for which the common term $V^{-1}_1=W^{-1}_1$ of the regular extension can make the number $\mu_{-1}$ extremely close to $2-2\log\beta/\log\gamma$, so that the first alternative does not apply with denominators of the size of $M$. The criterion is used in Theorem~\ref{thm:the_thr_par:3} and Theorem~\ref{thm:eul_tri_sma:2}.

\begin{prop}

Let $\{a,b,c\}$ be an Euler triple with units $\beta,\gamma$ and multiplication matrix $\mathbf B$, and let $M\ge1$ be an integer with $\Phi_c(M)\ge0$, where $\Phi_c$ is the a priori function. For $\lambda\in\{-1,1\}$ let $E_\lambda$ and $\kappa_\lambda$ be as in Definition~\ref{def:lin_for_and:1}, and put
\[
\xi=\frac{\log\beta}{\log\gamma},\qquad\mu_\lambda=\frac{\log E_\lambda}{\log\gamma}.
\]
Suppose that for each $\lambda\in\{-1,1\}$ there is an integer $J_\lambda\ge0$ for which one of the following holds.
\begin{enumerate}
\item There are integers $p,q$ with $q>0$ such that $\eta=\|q\mu_\lambda\|-M|q\xi-p|>0$, where $\|\cdot\|$ denotes the distance to the nearest integer, and $q\kappa_\lambda\le\eta\,\beta^{2J_\lambda}\log\gamma$.
\item There are integers $m_0\ge0$ and $n_0$ with $m_0<J_\lambda$ such that
\[
|m_0\xi-n_0+\mu_\lambda|+\frac{\kappa_\lambda}{\log\gamma}\,\beta^{-2J_\lambda}<\min\{|q\xi-p|:\ p/q\ \text{a convergent of}\ \xi,\ 1\le q<M\}.
\]
\end{enumerate}
If, for each $\lambda$ and each integer $m\ge0$ with $2m\le J_\lambda$, the second coordinate $x$ of $\mathbf B^{2m}\binom\lambda1$ does not give an integer $d=(x^2-1)/a$ with $d>c$, $d\ne d_+(a,b,c)$ and $bd+1$ a square, then $\{a,b,c\}$ has no irregular extension.
\label{prop:bak_dav_red:1}
\end{prop}

\begin{proof}
Suppose that $d$ is an irregular extension of $\{a,b,c\}$, let $(\lambda,l,m,n)$ be the index system of $d$ (Proposition~\ref{prop:exi_and_uni:1}), and let $x,y,z$ be as in Definition~\ref{def:ind_sys_ext}. By item 2 of Lemma~\ref{lem:mat_for_and:1}, $\binom zx=\mathbf B^{2m}\binom\lambda1$; so $x$ is the second coordinate of $\mathbf B^{2m}\binom\lambda1$. By Proposition~\ref{prop:the_pri_bou:1}, applied with $u_0=M$, we have $2m<M$.

We show that $2m\le J_\lambda$. Suppose $2m>J_\lambda$. Item 5 of Lemma~\ref{lem:ind_ine_and:3}, divided by $\log\gamma$, gives
\[
0<2m\xi-2n+\mu_\lambda<\frac{\kappa_\lambda}{\log\gamma}\,\beta^{-4m}<\frac{\kappa_\lambda}{\log\gamma}\,\beta^{-2J_\lambda}.
\]
In case 1 we use the reduction of Baker and Davenport \cite{locbib:BakerDavenport1969}, in the inhomogeneous form of \cite[Lemma~5(a)]{locbib:DujellaPetho1998}. Since $q\mu_\lambda-q(2m\xi-2n+\mu_\lambda)+2m(q\xi-p)$ is an integer and $2m<M$,
\[
\|q\mu_\lambda\|\le q\,(2m\xi-2n+\mu_\lambda)+2m|q\xi-p|<\frac{q\kappa_\lambda}{\log\gamma}\,\beta^{-4m}+M|q\xi-p|,
\]
so $q\kappa_\lambda\beta^{-4m}>\eta\log\gamma$, that is $\eta\,\beta^{4m}\log\gamma<q\kappa_\lambda\le\eta\,\beta^{2J_\lambda}\log\gamma$, which contradicts $2m>J_\lambda$. In case 2, $2m-m_0\ge1$ and
\[
|(2m-m_0)\xi-(2n-n_0)|\le|2m\xi-2n+\mu_\lambda|+|m_0\xi-n_0+\mu_\lambda|<\frac{\kappa_\lambda}{\log\gamma}\,\beta^{-2J_\lambda}+|m_0\xi-n_0+\mu_\lambda|.
\]
The number $\xi$ is irrational: $\beta^Q=\gamma^P$ with integers $P,Q\ge1$ is impossible, since $\beta^Q\in\mathbb Q(\sqrt{ac})\setminus\mathbb Q$ and $\gamma^P\in\mathbb Q(\sqrt{bc})$, and these two fields are distinct because $ab$ is not a square (Lemma~\ref{lem:ide_eul_tri}, item 5). Let $p_i/q_i$ be the convergent of $\xi$ with $q_i\le 2m-m_0<q_{i+1}$. By the best-approximation property of convergents, $|(2m-m_0)\xi-(2n-n_0)|\ge|q_i\xi-p_i|$, and $1\le q_i\le 2m-m_0<M$; this contradicts the hypothesis of case 2.

Hence $2m\le J_\lambda$, and $d=(x^2-1)/a$ with $x$ the second coordinate of $\mathbf B^{2m}\binom\lambda1$, $d>c$, $d\ne d_+(a,b,c)$ (as $d$ is irregular, Definition~\ref{def:reg_and_irr}) and $bd+1=y^2$. This contradicts the hypothesis.
\end{proof}

\section*{Code and data availability}
The programs and data of every computation that a proof in this paper relies on are deposited at Zenodo [DS], https://doi.org/10.5281/zenodo.24366765. The deposit lists each computational claim associated to a result, its script, the output of a reference run and the stored output of the original run.

\section*{Acknowledgements}

This paper was prepared with the assistance of Aleph, an AI research assistant for mathematics, using an ensemble of AI models from Anthropic (Claude), OpenAI (ChatGPT) and Google (Gemini) together with bespoke AI models. The authors take full responsibility for the content of the paper and for all mathematical results.

\par\begingroup\footnotesize\raggedright\leftskip=1.5em\hyphenpenalty=10000\relax
\par\addvspace\bigskipamount
\noindent(A. Dujella) {\scshape Department of Mathematics, University of Zagreb, Croatia}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily duje@math.hr}\par
\par\addvspace\bigskipamount
\noindent(S. Slijep\v{c}evi\'{c}) {\scshape Department of Mathematics, University of Zagreb, Croatia}\par
\noindent{\scshape Cantab Pi, Cambridge, UK}\par
\nobreak\noindent{\itshape E-mail address}:\space{\ttfamily sinisa@math.hr, sinisa@cantabpi.com}\par
\endgroup

\end{document}